\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.0in,headheight=14pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,enumitem,booktabs,xcolor,colortbl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{result}{RGB}{0,89,92}
\definecolor{wash}{RGB}{232,245,243}
\definecolor{rulegray}{RGB}{154,176,182}
\newcommand{\keyheading}[2]{\par\medskip\noindent{\bfseries Key Result #1: #2.}\enspace\ignorespaces}
\definecolor{link}{RGB}{20,53,97}
\usepackage[colorlinks=true,citecolor=link,linkcolor=link,urlcolor=link,pdfauthor={Mingxun Zhou},pdftitle={Sub-N log N Oblivious Sorting and Permutation: Breaking the Balls-and-Bins Lower Bound}]{hyperref}
\usepackage[nameinlink,noabbrev,capitalize]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{fact}[lemma]{Fact}
\crefname{fact}{Fact}{Facts}
\Crefname{fact}{Fact}{Facts}

\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newcommand{\eps}{\varepsilon}
\newcommand{\W}{\textup{Weak~\#ETH}}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\bits}{\{0,1\}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\cost}{\mathsf P}
\newcommand{\ent}{\mathsf H}

\newcommand{\TV}{\operatorname{TV}}
\newcommand{\para}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=1.8em}
\begin{document}
\pagenumbering{roman}
\thispagestyle{empty}
\vspace*{0.48in}
\begin{center}
{\LARGE\bfseries\boldmath Sub-$N\log N$ Oblivious Sorting and Permutation:\\[4pt] Breaking the Balls-and-Bins Lower Bound\par}
\vspace{22pt}
{\Large Mingxun Zhou\par}
\vspace{5pt}
The Hong Kong University of Science and Technology (HKUST)\par
\vspace{2pt}
{\small\href{mailto:mingxunz@ust.hk}{\texttt{mingxunz@ust.hk}}\par}
\end{center}
\vspace{8pt}
\begin{abstract}
We study stable oblivious sorting and oblivious permutation. An untrusted server stores $N$ records, each consisting of an $O(\log N)$-bit key (or destination) and a full $w$-bit payload. A client with $O(1)$ private words wishes to sort or permute the records without revealing any information about the keys or destinations through its access pattern.

For three decades, $\Theta(N\log N)$ has stood as the canonical complexity for both tasks. In the standard \emph{balls-and-bins} model introduced by Goldreich and Ostrovsky (JACM 1996), where payloads are treated as indivisible objects, both tasks require $\Omega(N\log N)$ probes. This bound is tightly matched by classical sorting networks and optimal ORAM constructions under their respective security guarantees.

\textbf{We show that indivisibility fundamentally affects the asymptotic complexity of oblivious algorithms.} By dividing payloads into smaller pieces and coding across records, we obtain deterministic, zero-error constructions with fixed access patterns that achieve $o(N\log N)$ complexity for every word size $w\ge\lceil\log N\rceil$. To the best of our knowledge, this is the first explicit asymptotic separation between the divisible and indivisible models for oblivious sorting and permutation.

In the standard probe model with free private computation, for any fixed $0<\varepsilon<1/2$, we obtain the following bounds for both tasks.
\begin{itemize}
\item \textbf{Polynomial words} ($w\ge N^\gamma$, fixed $\gamma>0$):
\[
 O_{\gamma,\varepsilon}\!\left(N(\log N)^{1/2+\varepsilon}\right).
\]
\item \textbf{Polylogarithmic words} ($w=\lceil(\log N)^c\rceil$, $1\le c\le\log N/\log\log N$):
\[
 O_\varepsilon\!\left(\frac{N\log N}{(c\log\log N)^{1/2-\varepsilon}}\right).
\]
\end{itemize}

Furthermore, even when counting all local word operations and program generation, we obtain a uniform deterministic $o(N\log N)$-time Word-RAM algorithm for every $w\ge\lceil\log N\rceil$.

Finally, under \textup{Weak~\#ETH}, we prove an $\Omega(N\sqrt{\log N})$ probe lower bound for $w=\Omega(\log^2 N)$, even against adaptive, statistically oblivious algorithms with constant error. This establishes the near-optimality of our polynomial-word construction.

\para{AI contributions}
GPT-6.3 Astra and Gemini-Neon contributed substantially to this work.

\para{Reading note}
The introduction and the algorithm-construction part of the technical overview are carefully polished and should be very approachable even to non-experts.
\end{abstract}
\clearpage
\thispagestyle{empty}
{\vspace*{-14pt}\renewcommand{\baselinestretch}{0.86}\small\tableofcontents\par}
\clearpage
\pagenumbering{arabic}
\section{Introduction}\label{sec:intro}

When a client outsources sensitive data to an untrusted cloud server, the sequence of memory addresses can reveal the underlying data even if the client encrypts every record. The same problem arises when a trusted hardware enclave uses untrusted external memory. Early work on \emph{Oblivious RAM (ORAM)}~\cite{Goldreich87,Ostrovsky,GO} addressed this leakage by hiding the access pattern.

Among all oblivious primitives, \emph{oblivious permutation} and \emph{stable oblivious sorting} are the two most fundamental building blocks, underpinning ORAM compilers, oblivious databases, oblivious graph algorithms, and secure multiparty computation. Consider a client with $O(1)$ private words of local memory storing $N$ records on an untrusted server, where each record consists of an $O(\log N)$-bit key (or destination $\pi(i)$) and a full $w$-bit payload. Without privacy, a direct permutation into a separate array takes $3N$ probes when each destination occupies one cell. For each record we read the destination and payload and write the payload to its destination. The write addresses reveal $\pi$ even if every record is freshly re-encrypted.

How much overhead is inherently required to hide the access pattern? For three decades, $\Theta(N\log N)$ probes has stood as the canonical answer:
\begin{itemize}
\item The AKS sorting network~\cite{AKS} (with later refinements by Paterson~\cite{Paterson} and Chv\'atal~\cite{Chvatal}) and Goodrich's Zig-zag sort~\cite{Goodrich} achieve $O(N\log N)$ probes with a completely fixed, data-independent schedule. Under computational obliviousness, optimal ORAM constructions, including OptORAMa~\cite{OptORAMa} (amortized) and Asharov, Komargodski, Lin, and Shi~\cite{AKLS} (worst-case), also give $O(N\log N)$ probes for both tasks.
\item Goldreich and Ostrovsky~\cite[Theorem~6.1]{GO} proved a logarithmic overhead lower bound for ORAM simulation in the \emph{balls-and-bins model}. The client can move and copy opaque payloads. For permutation and stable sorting, counting permutations on a fixed trace gives an $\Omega(N\log N)$ probe bound even for statistical obliviousness (\cref{sec:bench}). Lin, Shi, and Xie~\cite[Theorem~1.3]{LSX} proved the bound even for stable sorting of one-bit keys under perfect obliviousness.
\end{itemize}

\para{Breaking the balls-and-bins premise}
A crucial modeling assumption underlies all of these $\Omega(N\log N)$ lower bounds: \emph{indivisibility}. To see how restrictive indivisibility is, suppose $w=N\lceil\log N\rceil$ and the client is handed the entire permutation $\pi$ in a single private word. Even then, if payloads cannot be split or combined, fixing a trace of length $T$ leaves only $O(1)$ choices per probe for which record to write or evict; hence $T$ probes realize at most $2^{O(T)}$ permutations, forcing $T=\Omega(N\log N)$ since there are $N!$ permutations. Notice the tension: we allowed a word to describe the destinations of \emph{all} $N$ records, yet forbade it from carrying data from more than \emph{one} record.

Boyle and Naor~\cite{BN} related offline ORAM lower bounds with coding to circuit lower bounds. Lin, Shi, and Xie~\cite{LSX} studied indivisible records, and Farhadi, Hajiaghayi, Larsen, and Shi~\cite{FHLS} obtained conditional bounds via network coding. These results raise a common question.
\begin{quote}
\emph{Can coding across records reduce the cost of oblivious permutation and stable oblivious sorting below $N\log N$ even when each payload fills an entire word?}
\end{quote}
\emph{Yes.} For every $w\ge\lceil\log N\rceil$, we solve both tasks in $o(N\log N)$ worst-case probes and $o(N\log N)$ worst-case uniform Word-RAM time with $O(1)$ private words. To the best of our knowledge, this is the first separation from the balls-and-bins bound for both tasks that holds across all these word sizes even when we charge for every local word operation and for program generation. The algorithms use fixed access schedules and have zero error.

The saving persists even for independent, uniformly random payloads. Two such payloads cannot be packed losslessly into one word. A transpose instead brings \emph{one piece from each of several payloads} into a word. The client privately reorders those pieces, and a second transpose reassembles the payloads in their new order.

\begin{table}[ht]
\centering
\caption{\textbf{Probes and uniform Word-RAM time for stable sorting and permutation with $O(1)$ private data words.}
Each payload fills one $w$-bit word. Cell contents are hidden in the access-pattern model (\cref{sec:model}; see \cref{sec:enc} for encrypted storage). All upper bounds are deterministic with fixed schedules and zero error. Probe upper bounds assume free private computation; Word-RAM time (\cref{thm:wordram}) charges all local word operations and uniform circuit generation, using $O(N)$ server words. Only the coded lower bounds assume variable-count \W.}
\label{tab:bounds}
\smallskip
\begingroup
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.35}
\arrayrulecolor{rulegray}
\begin{tabular}{@{}p{\dimexpr.185\linewidth-3.5pt\relax}>{\centering\arraybackslash}p{\dimexpr.155\linewidth-7pt\relax}>{\centering\arraybackslash}p{\dimexpr.245\linewidth-7pt\relax}>{\centering\arraybackslash}p{\dimexpr.23\linewidth-7pt\relax}>{\centering\arraybackslash}p{\dimexpr.185\linewidth-3.5pt\relax}@{}}
\toprule
\textbf{Word size $w$} & \textbf{Indivisible probes} & \textbf{\color{result}Our probes} & \textbf{\color{result}Our Word-RAM time} & \textbf{\color{result}Probe lower bound}\\
\midrule
\multicolumn{5}{@{}l@{}}{\color{result}\bfseries Polynomial words (\cref{thm:main,thm:wordram})}\\[2pt]
$w\ge N^\gamma$ & $\Theta(N\log N)$ & $O_{\gamma,\eps}\!\big(N(\log N)^{1/2+\eps}\big)$ & $\displaystyle O_{\gamma,\eps}\!\left(\frac{N\log N}{L_3(N)^{1/2-\eps}}\right)$ & $\Omega(N\sqrt{\log N})$\\[8pt]
\midrule
\multicolumn{5}{@{}l@{}}{\color{result}\bfseries Polylogarithmic words (\cref{thm:polylog,thm:wordram,cor:fixed-lb})}\\[2pt]
$w=(\log N)^c$, $c>1$ & $\Theta(N\log N)$ & $\displaystyle O_\eps\!\left(\frac{N\log N}{(c\log\log N)^{1/2-\eps}}\right)$ & $\displaystyle O_{c,\eps}\!\left(\frac{N\log N}{L_4(N)^{1/2-\eps}}\right)$ & $\Omega(N\sqrt{\log N})^{\dagger}$\\[9pt]
\rowcolor{wash}
\rule[-15pt]{0pt}{36pt}$\boldsymbol{w=\lceil\log N\rceil}$, $c=1$ & $\Theta(N\log N)$ & $\displaystyle \color{result}O_\eps\!\left(\frac{N\log N}{(\log\log N)^{1/2-\eps}}\right)$ & $\displaystyle \color{result}O_\eps\!\left(\frac{N\log N}{L_4(N)^{1/2-\eps}}\right)$ & $\Omega(N\sqrt{\log N})^{\dagger}$\\
\bottomrule
\end{tabular}
\endgroup
\par\smallskip
\begin{minipage}{.98\linewidth}
\footnotesize
Here $\gamma>0$ and $c$ are fixed, $0<\eps<1/2$, we round word sizes up, and $L_j(x)$ is the $j$-fold binary logarithm truncated below at~$1$. The AKS network~\cite{AKS} attains the indivisible bound. For all $w\ge\lceil\log N\rceil$, \cref{thm:wordram} gives the uniform bound $O_\eps(N\log N/L_3(\min\{w,N\})^{1/2-\eps})$, which also yields offline ORAM (\cref{cor:offline-oram}). $^{\dagger}$The $\Omega(N\sqrt{\log N})$ probe lower bound holds for fixed schedules with zero error in every row (\cref{cor:fixed-lb}); for $w=\Omega(\log^2 N)$ (including $w\ge N^\gamma$ and $c\ge 2$), it also holds for adaptive, statistically oblivious algorithms with constant error (\cref{thm:main} and \cref{sec:finish}).
\end{minipage}
\end{table}

\subsection{Our Contributions}\label{sec:contrib}

We work in the standard client--server probe model (\cref{sec:model}): we count worst-case probes to $w$-bit server cells (including all probes for keys, destinations, and scratch space), private computation is free, and the server observes only addresses and operation types while cell contents are hidden (standard counter-mode PRF/PRP encryption hides cell contents from a passive server; see \cref{sec:enc}). \Cref{tab:bounds} summarizes our upper and lower bounds.

\keyheading{1}{Polynomial words}
For polynomial word sizes $w\ge N^\gamma$ (even $w=N^{0.01}$), we shave a factor of nearly $\sqrt{\log N}$ off the $N\log N$ barrier. Given the fast Walsh--Hadamard transform as a black box, the construction is simple enough to present in a graduate algorithms course. Under variable-count \W{}, we also prove a matching conditional lower bound that pins down the exact overhead exponent.

\begin{theorem}[Polynomial words]\label{thm:main}
Fix any constant $\gamma>0$. Let $w\ge N^\gamma$, let $1\le S\le N$, and let
\[
 R=1+\frac{\log N}{\log(2S)}.
\]
Each of the $N$ records has a $w$-bit payload and an $O(\log N)$-bit key or destination. The client has $O(S)$ private words and the server sees only addresses and operation types. The following hold for both stable sorting and permutation:
\begin{enumerate}
\item \textbf{Unconditional upper bound.} For every fixed $\eps>0$, a deterministic algorithm with a fixed access pattern and zero error uses $O_{\gamma,\eps}(NR^{1/2+\eps})$ probes.
\item \textbf{Conditional lower bound.} Assume variable-count \W{} (Definition~\ref{def:weak-eth}): for every fixed $0<\eta<1$, no deterministic algorithm counts the satisfying assignments of a 3-CNF formula with $v$ variables and length $s$ in time $2^{O(v^{1-\eta})}\operatorname{poly}(s)$. Then every algorithm that succeeds with probability at least $2/3$ on every input and whose access pattern on every input is within statistical distance $1/10$ of a common distribution makes $\Omega(N\sqrt R)$ probes in the worst case. This holds even with adaptive probes and undetected errors.
\end{enumerate}
\end{theorem}

As is standard, hiding cell contents from a passive server via counter-mode PRF/PRP encryption preserves the probe bound using $O(Sw+\lambda)$ private bits (\cref{sec:enc}). The lower bound holds even with free read-only access to the permutation, and extends to stable sorting since sorting by destination implements permutation. As shown in \cref{sec:finish}, the same adaptive, constant-error lower bound proof holds whenever $w=\Omega(\log^2 N)$ (with implicit constant depending on the ratio $w/\log^2 N$). For deterministic fixed schedules with zero error, the lower bound reaches $w\ge\lceil\log N\rceil$ (\cref{cor:fixed-lb}).

\para{The role of client memory}
At $S=2^{\sqrt{\log N}}$, the indivisible bound is $\Omega(N\sqrt{\log N})$ and our overhead exponent drops to $1/4$. For polynomial client memory both bounds are linear.

\keyheading{2}{Polylogarithmic words}
Even when $w=\lceil\log N\rceil$ (so a single key already fills a word), we can store all $\binom q2=O(w)$ pairwise comparison outcomes for $q=\Theta(\sqrt{\log N})$ records in $O(1)$ private words, allowing us to break the $N\log N$ barrier all the way down to logarithmic word size.

\begin{theorem}[Polylogarithmic words]\label{thm:polylog}
Let $N\ge4$, $w=\lceil(\log N)^c\rceil$ and $0<\eps<1/2$. With $O(1)$ private words, stable oblivious sorting and oblivious permutation admit a deterministic, perfectly oblivious algorithm with zero error and probe complexity
\[
 O_\eps\!\left(\frac{N\log N}{(c\log\log N)^{1/2-\eps}}\right).
\]
The bound holds uniformly for $1\le c\le \log N/\log\log N$. In particular, for $c=1$ and $w=\lceil\log N\rceil$ it gives
\[
 \boxed{\displaystyle O_\eps\!\left(\frac{N\log N}{(\log\log N)^{1/2-\eps}}\right)=o(N\log N).}
\]
\end{theorem}

Setting $c=\gamma\log N/\log\log N$ for $0<\gamma\le1$ recovers the polynomial-word bound for constant client memory. Encrypted storage (\cref{sec:enc}) preserves the probe bound using $O(w)$ data bits plus $O(\lambda)$ bits in the dedicated PRF/PRP key register. For fixed $c$ and $N=\operatorname{poly}(\lambda)$, the $\lambda$-bit key itself exceeds $O(1)$ words, so keeping total private storage at $O(1)$ words requires $w=\Omega(\lambda)$ (whereas the data memory remains $O(1)$ words throughout).

\keyheading{3}{Sub-$N\log N$ uniform Word-RAM time}
In the probe model of Key Results~1 and~2, local computation on private words is free and schedules may be nonuniform. A natural and fundamental question is whether the client can afford \emph{all} of its local computations, including uniform program generation, and still beat $N\log N$ time. We answer this affirmatively across all word sizes $w\ge\lceil\log N\rceil$. Let $L_j(x)$ denote the $j$-fold binary logarithm, truncated below at~$1$ at each step ($L_0(x)=\max\{1,x\}$, $L_{j+1}(x)=\max\{1,\log_2 L_j(x)\}$).

\begin{theorem}[Uniform Word-RAM time]\label{thm:wordram}
Let $k=\lceil\log_2 N\rceil$ and $w\ge k$. Each record consists of an $O(k)$-bit key and a full $w$-bit payload. Fix $0<\eps<1/2$ and set $\alpha=1/2-\eps$. A uniform deterministic Word-RAM algorithm stably sorts the records with zero error, a fixed address and operation schedule, $O(1)$ private words, and $O(N)$ server words. Its worst-case running time, including program generation, is
\[
 \boxed{\displaystyle O_\eps\!\left(\frac{N\log N}{L_3(\min\{w,N\})^\alpha}\right)=o(N\log N).}
\]
The same bound holds for oblivious permutation from a list of distinct destinations in source order.
\end{theorem}

The algorithm charges all standard unit-cost word operations (reads, writes, bitwise operations, shifts, addition, subtraction, and public loop control), requires no multiplication, no secret-address table lookup, no unit-cost bit permutation, and no cryptographic assumption; we give the self-contained model specification and proof in \cref{sec:wordram}. At $w=\lceil\log N\rceil$ it gives $O_\eps(N\log N/L_4(N)^\alpha)$ time (and $O_{c,\eps}(N\log N/L_4(N)^\alpha)$ for any fixed polylogarithmic $w=\lceil(\log N)^c\rceil$); for polynomial words $w\ge N^\gamma$ (and arbitrarily larger words), it gives $O_{\gamma,\eps}(N\log N/L_3(N)^\alpha)$ time. By adapting Boyle and Naor's two-sort reduction~\cite[Figure~4]{BN}, we also obtain sub-$N\log N$ uniform Word-RAM time for offline memory accesses (\cref{sec:wordram-oram}).

\begin{corollary}[Offline Oblivious RAM in sub-$N\log N$ time]\label{cor:offline-oram}
Under the hypotheses of \cref{thm:wordram}, a uniform deterministic Word-RAM algorithm answers any sequence of $N$ offline reads and writes to $N$ initial $w$-bit cells with zero error, a fixed schedule, $O(1)$ private words, $O(N)$ server words, and worst-case time $O_\eps\!\big(N\log N / L_3(\min\{w,N\})^{1/2-\eps}\big)=o(N\log N)$.
\end{corollary}

We emphasize the scope and complementarity of our upper bounds. \Cref{thm:wordram} is a uniform reduction built on Boyle and Naor's parallel Boolean circuit simulation~\cite{BN} and Tal's polynomially constructible sorting circuits~\cite{Tal}; its iterated-logarithm saving is asymptotic and does not establish a matching time bound for the Walsh construction. Conversely, the Walsh algorithms in \cref{thm:main,thm:polylog} bypass Boolean sorting circuits to achieve dramatically stronger \emph{probe} bounds: tight up to $(\log N)^\eps$ for polynomial words, and saving $(\log\log N)^{1/2-\eps}$ at $w=\lceil\log N\rceil$.

\subsection{Related Work}\label{sec:prior}

\para{Oblivious RAM and oblivious sorting}
Goldreich and Ostrovsky's lower bound concerns the simulation of a sequence of memory requests, even when the client knows the requests in advance~\cite[Section~6]{GO}. Lin, Shi, and Xie~\cite[Definition~3.1 and Theorem~B.3]{LSX} prove an $\Omega(N\log N)$ expected-time bound for stable one-bit sorting with identically distributed traces, allowing constant error. This implies a permutation lower bound in the same model. Count zeros in one scan, assign each record its stable destination in a second scan, and permute.

Batcher's bitonic sort~\cite{Batcher} takes $O(N\log^2 N)$ probes. The AKS network~\cite{AKS} and Goodrich's Zig-zag sort~\cite{Goodrich} achieve $O(N\log N)$ with fixed schedules. Under one-way functions, OptORAMa (Asharov, Komargodski, Lin, Nayak, Peserico, and Shi~\cite{OptORAMa}) achieves computationally secure ORAM with $O(\log N)$ amortized overhead, and Asharov, Komargodski, Lin, and Shi~\cite[Theorem~1.1]{AKLS} strengthen this to $O(\log N)$ worst-case overhead. Their model charges one step per word-length PRF evaluation. Permutation by direct writes and stable radix sort with $O(1)$ counting-sort passes each use $O(N)$ logical accesses, hence $O(N\log N)$ probes. For $\Theta(\log N)$-bit blocks, Jafargholi, Larsen, and Simkin~\cite[Corollary~1]{JLS} give statistically secure offline ORAM with $O(\log N)$ amortized bandwidth per access and $O(\log N)$ private blocks.

\para{Comparison with Boyle and Naor's bit-slicing}
Boyle and Naor~\cite[Proposition~3.5 and Appendix~B.1]{BN} give a randomized reduction for distinct items. They pack one bit from each of $w$ subproblems into one word and evaluate the same Boolean sorting circuit on all $w$ instances in parallel. Each gate costs $O(1)$ probes, and converting to and from this layout costs $O(N\log w)$ probes. Their reductions relate logarithmic overhead lower bounds for offline ORAM with coding to superlinear Boolean circuit lower bounds. For \emph{online} ORAM, Larsen and Nielsen~\cite[Theorem~2]{LN} proved an unconditional $\Omega(\log N)$ expected amortized bandwidth lower bound even with coding and constant private memory in words.

Tal~\cite[Theorem~1.3]{Tal} gives Boolean sorting circuits of size $s(n,b)=O_\eps(nb\log n/L_4(n)^{1/2-\eps})$ for $n$ items of $b$ bits each. For polylogarithmic $w$, substituting this size into Boyle and Naor's bound $O(N\log w+s(2N/w,w))$ already gives a randomized $o(N\log N)$-probe sorter for distinct items.

The distinction matters for the running-time claim. Counting probes allows the circuit to be supplied in advance. Our uniform algorithm generates it within the time bound, uses a fixed schedule, and handles word sizes from logarithmic to arbitrarily large. Our Walsh construction gives stronger probe bounds independently of Tal's circuits.
\begin{itemize}
\item \emph{Uniform $o(N\log N)$ Word-RAM time across all word sizes.} Generating the circuit for $n\approx N/w$ items takes polynomial time in the parameters, which need not fit our time budget. Moreover, bit-slicing $w$ columns makes the elementary transpose alone cost $\Theta(N\log w)=\Theta(N\log N)$ for $N^\gamma\le w\le N$. In \cref{thm:wordram} (\cref{sec:wordram}), we overcome both obstacles via constant-depth Columnsort (shrinking terminal columns to $n=N^{\delta+o(1)}$ so circuit generation costs $o(N)$) and a capped batch width $B\le 2^{\lfloor\sqrt k\rfloor}$ that packs $h=\lfloor w/B\rfloor$ key-sharing payload slices per column into each word. Together with Tal's width refinement~\cite[Proposition~6.4 and p.~24]{Tal}, this yields uniform $o(N\log N)$ Word-RAM time for \emph{every} $w\ge\lceil\log N\rceil$, as well as offline ORAM (\cref{cor:offline-oram}).
\item \emph{Dramatically stronger probe bounds via the Walsh transform.} Our simulation of Tal's circuits~\cite{Tal} saves an iterated logarithm ($L_3(\min\{w,N\})^{1/2-\eps}$). By replacing the elementary transpose with our coded $\F_3$-Walsh transpose and avoiding Boolean sorting circuits altogether, \cref{thm:main} achieves $O_{\gamma,\eps}(N(\log N)^{1/2+\eps})$ probes for polynomial words and \cref{thm:polylog} improves the polylogarithmic saving from $L_4(N)^{1/2-\eps}$ to $(c\log\log N)^{1/2-\eps}$ even at $w=\lceil\log N\rceil$.
\item \emph{Conditional lower bounds.} Boyle and Naor's reductions explain why unconditional lower bounds are difficult. Under variable-count \W, \cref{thm:main,cor:fixed-lb} limit the saving from coding to a factor of $O(\sqrt{\log N})$ with constant private memory in the respective models.
\end{itemize}

\para{Network coding, external-memory sorting, and algebraic ingredients}
Farhadi, Hajiaghayi, Larsen, and Shi~\cite[Theorems~2, 4, and~5]{FHLS} proved conditional lower bounds for sorting and transposition assuming the undirected multiple-unicast conjecture, which Li, Li, and Liu~\cite[Theorem~3.2]{LLL} refuted. Li, Li, and Liu~\cite[Corollary~E.1]{LLL} also obtained a square-root exponent for external-memory integer sorting in the large-block regime, where a single block holds polynomially many independently keyed records; in our setting a single payload fills an entire word, and we make every step oblivious for full-word payloads. Our upper bound imports the prime-radix Fourier recursion of \mbox{OpenAI}~\cite{FFT}, while our lower bound (which allows arbitrary nonlinear word operations) builds on tensor prices~\cite{Prices,Copy} and the simultaneous placement argument of Dong and Fan~\cite{DF}, extended to growing client memory and adaptive executions with constant error.

\section{Technical Overview}\label{sec:overview}

\subsection{Starting point: permuting a small group}

Consider a group of $q$ records, each with a $w$-bit payload. Suppose the group is small enough that the client can remember the desired order in $O(1)$ private words. Writing each record directly to its destination would reveal this order. How can we permute the group in a public sequence of probes?

Split each payload into $q$ equal pieces, assuming for now that $q$ divides $w$. Then \emph{one piece from every record in the group} fits in a single word, since $q\cdot(w/q)=w$. Arrange the pieces in a $q\times q$ matrix, one payload per row. Transposing it puts the $j$th piece of every payload in row $j$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt, font=\sffamily\small, >={Stealth[length=4pt,width=4pt]}]
  \definecolor{pieceA}{RGB}{215,232,250}
  \definecolor{pieceB}{RGB}{205,237,227}
  \definecolor{pieceC}{RGB}{253,225,187}
  \definecolor{pieceD}{RGB}{232,224,244}
  \definecolor{focuspiece}{RGB}{157,65,12}
  \foreach \x/\stage/\titletext in {0/0/Input,127/1/By piece,254/2/In target order,381/3/Output}{
    \node[font=\sffamily\bfseries\small,text=link] at (\x+40,14) {\titletext};
    \foreach \i/\id/\dest in {0/A/1,1/B/3,2/C/0,3/D/2}{
      \foreach \j in {0,1,2,3}{
        \ifcase\stage \def\row{\i}\def\col{\j}\or
          \def\row{\j}\def\col{\i}\or
          \def\row{\j}\def\col{\dest}\or
          \def\row{\dest}\def\col{\j}\fi
        \pgfmathtruncatemacro{\n}{\j+1}
        \begin{scope}[shift={(\x+20*\col,-17*\row)}]
          \fill[piece\id] (0,0) rectangle (19,-15.5);
          \ifnum\i=2\ifnum\j=1
             \draw[focuspiece,line width=1.15pt] (.5,-.5) rectangle (18.5,-15);
          \fi\fi
          \node[inner sep=0pt] at (9.5,-7.75) {$\id_{\n}$};
        \end{scope}
      }
    }
  }
  \foreach \x/\action/\method/\kind/\shade in {79/Transpose/via FWT/public/link,206/Reorder/locally/private/result,333/Transpose/via FWT/public/link}{
     \draw[->,\shade,line width=.9pt] (\x+5,-36) -- (\x+43,-36);
     \node[font=\sffamily\bfseries\footnotesize,text=\shade,inner sep=0pt] at (\x+24,-15) {\action};
     \node[font=\sffamily\footnotesize,text=\shade,inner sep=0pt] at (\x+24,-25.5) {\method};
     \node[font=\sffamily\footnotesize,text=\shade,inner sep=0pt] at (\x+24,-47) {\kind};
  }
\end{tikzpicture}
\caption{\textbf{Permuting four records into the order $C,A,D,B$.} Each row holds $w$ bits and each piece $w/4$ bits. Both public transposes use the fast Walsh transform~(FWT) and its inverse.}\label{fig:pieces}
\end{figure}

After the first transpose in \cref{fig:pieces}, one probe reads $(A_2,B_2,C_2,D_2)$. The client rearranges these pieces to $(C_2,A_2,D_2,B_2)$ and writes back to the \emph{same address}. Doing this for every row costs $O(q)$ probes. Transposing back reassembles the payloads in the desired order.

\para{The indivisible bottleneck for transposition}
How much does a transpose cost? Moving indivisible pieces packed $q$ per word with $O(1)$ private words (for instance, exchanging one index bit per pass) takes $\Theta(q\log q)$ probes, and Aggarwal and Vitter~\cite[Theorem~3.3]{AV} show this bound is tight. At $\Theta(q\log q)$ probes per group, transposing indivisible pieces cannot beat the $\Theta(N\log N)$ barrier. To go faster, our transpose allows cells to store coded combinations of pieces.

\subsection{A Faster Transpose via the Walsh Transform}

Take $q$ to be a power of two so XOR acts on $[q]$. Store the matrix in $q$ words, one per row. We transpose it in three steps. Each piece originally at $(i,j)$ follows the path
\[
 (i,j)
 \xrightarrow[\text{one scan}]{\text{permute within rows}} (i,i\oplus j)
 \xrightarrow[\text{the tricky part}]{\text{shift columns}} (j,i\oplus j)
 \xrightarrow[\text{one scan}]{\text{permute within rows}} (j,i).
\]
In the first and last steps, the client reads each row into private memory, permutes its pieces locally, and writes it back to the same cell. Each step takes just $q$ probes.

The middle step requires more care. We XOR each piece's row index with its current column index, moving it from row $i$ to row $i\oplus(i\oplus j)=j$. The $q$ pieces in one word now have $q$ different destinations (\cref{fig:column-shift}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,inner sep=0pt,>={Stealth[length=4pt,width=4pt]},
    heading/.style={font=\sffamily\bfseries\small,text=link},
    idx/.style={font=\sffamily\footnotesize,text=link}]
  \definecolor{shift0}{RGB}{215,232,250}
  \definecolor{shift1}{RGB}{205,237,227}
  \definecolor{shift2}{RGB}{253,225,187}
  \definecolor{shift3}{RGB}{232,224,244}
  \node[heading] at (54,25) {After the first scan};
  \node[heading] at (216,25) {Destination row};
  \node[heading] at (388,25) {After the column shifts};
  \foreach \stage in {0,1}{
    \begin{scope}[shift={(334*\stage,0)}]
      \foreach \r in {0,...,3}{
        \node[idx] at (-9,-9-18*\r) {\r};
        \node[idx] at (13.5+27*\r,9) {\r};
        \foreach \c in {0,...,3}{
          \pgfmathtruncatemacro{\other}{mod(\r+\c,2)+2*mod(int(\r/2)+int(\c/2),2)}
          \ifnum\stage=0 \def\i{\r}\def\j{\other}\else \def\i{\other}\def\j{\r}\fi
          \begin{scope}[shift={(27*\c,-18*\r)}]
            \ifnum\i=1
              \filldraw[fill=shift\j,draw=link,line width=.7pt] (1,-1) rectangle (26,-17);
              \node at (13.5,-9) {$\boldsymbol{p_{\i\j}}$};
            \else
              \fill[link!5] (1,-1) rectangle (26,-17);
              \node[text=black!65] at (13.5,-9) {$p_{\i\j}$};
            \fi
          \end{scope}
        }
      }
    \end{scope}
  }
  \foreach \j/\c in {0/1,1/0,2/3,3/2}{
    \begin{scope}[shift={(0,-9-18*\j)}]
      \draw[link!75,line width=.8pt] (112,18*\j-18) -- (161,0) -- (171,0);
      \fill[shift\j] (171,-7.75) rectangle (261,7.75);
      \node[font=\small] at (216,0) {$p_{1\j}\quad 1\oplus\c=\j$};
      \draw[->,link!75,line width=.8pt] (261,0) -- (316,0);
    \end{scope}
  }
\end{tikzpicture}
\caption{\textbf{One word splits across four rows.} Piece $p_{ij}$ starts at $(i,j)$. During the middle step, $p_{12}$ stays in column $3$ and moves from row $1$ to row $1\oplus3=2$.}\label{fig:column-shift}
\end{figure}

\para{Shifting columns via XOR convolution and FWT}
How can row-by-row operations perform different vertical shifts in different columns? In column $c$, moving each bit $v_x$ at row $x$ to row $x\oplus c$ produces $v'_x=v_{x\oplus c}$, which is the \emph{XOR convolution} $v*e_c$ of $v$ with the basis vector $e_c$ ($1$ at row $c$, $0$ elsewhere), where $(v*g)_x=\sum_{y\oplus z=x}v_y g_z$.

Just as the FFT turns cyclic convolution into pointwise multiplication, the \emph{Walsh--Hadamard transform}~\cite{Walsh,Shanks}~$\widehat v=\operatorname{FWT}(v)$ turns XOR convolution into pointwise multiplication: $\widehat{v*g}=\widehat v\odot\widehat g$. Over the integers (with division by~$2$ in the inverse), splitting a column $v=(v_{\mathrm{top}},v_{\mathrm{bot}})$ into its top and bottom halves gives
\begin{align*}
 \operatorname{FWT}(v_{\mathrm{top}},v_{\mathrm{bot}})&=\big(\operatorname{FWT}(v_{\mathrm{top}}+v_{\mathrm{bot}}),\,\operatorname{FWT}(v_{\mathrm{top}}-v_{\mathrm{bot}})\big),\\
 \operatorname{IFWT}(h_{\mathrm{top}},h_{\mathrm{bot}})&=\Big(\operatorname{IFWT}\!\big(\tfrac{h_{\mathrm{top}}+h_{\mathrm{bot}}}{2}\big),\,\operatorname{IFWT}\!\big(\tfrac{h_{\mathrm{top}}-h_{\mathrm{bot}}}{2}\big)\Big),
\end{align*}
with base case $\operatorname{FWT}(v)=v$ at length~$1$. For $q=2$, applying FWT down each column of the target matrix and the shift basis $(e_0,e_1)$ turns the column shifts into a single sign flip in row~$u=1$:
\[
 \begin{aligned}
  \underbrace{\begin{pmatrix} a_0 & b_0 \\ a_1 & b_1 \end{pmatrix}}_{\text{target}}
  &\xrightarrow{\text{FWT}}
  \begin{pmatrix} a_0+a_1 & b_0+b_1 \\ a_0-a_1 & b_0-b_1 \end{pmatrix}\\[4pt]
  \underbrace{\begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix}}_{\text{shift basis}}
  &\xrightarrow{\text{FWT}}
  \begin{pmatrix} +1 & +1 \\ +1 & -1 \end{pmatrix}
 \end{aligned}
 \quad\xrightarrow{\ \odot\ }\quad
 \begin{pmatrix} a_0+a_1 & b_0+b_1 \\ a_0-a_1 & {\color{result}b_1-b_0} \end{pmatrix}
 \quad\xrightarrow{\text{IFWT}}\quad
 \underbrace{\begin{pmatrix} a_0 & {\color{result}b_1} \\ a_1 & {\color{result}b_0} \end{pmatrix}}_{\text{shifted}}.
\]
In general, $\widehat v_u=\sum_x(-1)^{\langle u,x\rangle}v_x$, where $\langle u,x\rangle$ is the parity of the bit positions where $u$ and $x$ both have a one~\cite[Section~5, radix~$2$]{FFT}. Applying FWT to $e_c$ gives $(\widehat{e_c})_u=(-1)^{\langle u,c\rangle}$, so the column-wise FWT of the shift basis $(e_0,\ldots,e_{q-1})$ is a public $\pm1$ sign matrix (\cref{fig:walsh-shifts}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,inner sep=0pt,
    heading/.style={font=\sffamily\bfseries\small,text=link},
    sub/.style={font=\sffamily\scriptsize,text=black!65},
    idx/.style={font=\sffamily\scriptsize,text=link},
    >={Stealth[length=4pt,width=4pt]}]
  \foreach \mx/\my/\titletext/\axis/\kind/\entries in {
    0/0/{Target matrix}/{x/c}/0/{1,1,1,0, 0,0,1,1, 0,1,0,0, 0,1,1,1},
    0/-100/{Shift basis ($e_c$)}/{x/c}/1/{1,0,0,0, 0,1,0,0, 0,0,1,0, 0,0,0,1},
    114/0/{After FWT}/{u/c}/2/{1,3,3,2, 1,1,-1,-2, 1,-1,1,0, 1,1,1,0},
    114/-100/{FWT of basis}/{u/c}/3/{+1,+1,+1,+1, +1,-1,+1,-1, +1,+1,-1,-1, +1,-1,-1,+1},
    238/-50/{Pointwise product}/{u/c}/4/{1,3,3,2, 1,-1,-1,2, 1,-1,-1,0, 1,-1,-1,0},
    356/-50/{Shifted matrix}/{x/c}/5/{1,0,0,1, 0,1,1,0, 0,1,1,1, 0,1,1,0}}{
    \begin{scope}[shift={(\mx,\my)}]
      \node[heading] at (34,22) {\titletext};
      \node[idx] at (-7,8) {$\axis$};
      \foreach \i in {0,...,3}{
        \node[idx] at (8.5+17*\i,8) {\i};
        \node[idx] at (-7,-7.5-15*\i) {\i};
      }
      \foreach \entry [count=\n from 0] in \entries{
        \pgfmathtruncatemacro{\i}{int(\n/4)}
        \pgfmathtruncatemacro{\j}{mod(\n,4)}
        \begin{scope}[shift={(17*\j,-15*\i)}]
          \fill[link!6] (.5,-.5) rectangle (16.5,-14.5);
          \ifnum\kind=1
            \ifnum\i=\j
              \fill[wash] (.5,-.5) rectangle (16.5,-14.5);
            \fi
          \fi
          \ifnum\kind=3
            \def\minusone{-1}\ifx\entry\minusone
              \fill[orange!22] (.5,-.5) rectangle (16.5,-14.5);
            \fi
          \fi
          \node[font=\footnotesize] at (8.5,-7.5) {$\entry$};
        \end{scope}
      }
      \ifnum\kind=0
        \draw[result,line width=1pt] (17,0) rectangle (34,-60);
      \fi
      \ifnum\kind=5
        \draw[result,line width=1pt] (17,0) rectangle (34,-60);
      \fi
      \ifnum\kind=2
        \draw[result,line width=1pt] (0,-15) rectangle (68,-30);
      \fi
      \ifnum\kind=3
        \draw[result,line width=1pt] (0,-15) rectangle (68,-30);
      \fi
      \ifnum\kind=4
        \draw[result,line width=1pt] (0,-15) rectangle (68,-30);
      \fi
    \end{scope}
  }
  \draw[->,link,line width=.9pt] (72,-30) -- (102,-30);
  \node[sub,text=link] at (87,-22) {FWT};
  \draw[->,link,line width=.9pt] (72,-130) -- (102,-130);
  \node[sub,text=link] at (87,-122) {FWT};
  \draw[link,line width=.9pt,rounded corners=3pt] (186,-30) -| (206,-72);
  \draw[link,line width=.9pt,rounded corners=3pt] (186,-130) -| (206,-88);
  \node[font=\normalsize,text=link] at (206,-80) {$\odot$};
  \draw[->,link,line width=.9pt] (214,-80) -- (226,-80);
  \draw[->,link,line width=.9pt] (310,-80) -- (344,-80);
  \node[sub,text=link] at (327,-72) {IFWT};
\end{tikzpicture}
\caption{\textbf{Column shifts via integer FWT.} Applying FWT down each column of the target matrix and the shift basis matrix turns each column shift $v*e_c$ into entrywise multiplication~($\odot$) by public $\pm1$ signs, one row at a time; IFWT recovers the shifted columns. Column~$1$ is outlined before and after shifting (swapping rows $0\leftrightarrow 1$ and $2\leftrightarrow 3$), and row~$u=1$ is outlined during the sign scan.}\label{fig:walsh-shifts}
\end{figure}

Multiplying by these signs is a single row-by-row scan: for row $u=1$ in \cref{fig:walsh-shifts}, the client reads $(1,1,-1,-2)$, negates columns $1$ and $3$, and writes $(1,-1,-1,2)$ back to the same address. The inverse FWT recovers the shifted columns, and the final within-row XOR completes the transpose.

\para{Why we compute modulo three}
Over the integers, summing $q$ bits produces values up to $\pm q$ (already reaching $3$ and $-2$ in \cref{fig:walsh-shifts}). Storing each entry would take $\Theta(\log q)$ bits and break our word packing. Because FWT and IFWT use only additions, subtractions, and divisions by~$2$, and every final shifted entry is a bit in $\{0,1\}$, we can instead run the entire transform modulo a small constant where $1\ne-1$ and $2$ is invertible:
\begin{itemize}
\item Modulo two fails: $+1\equiv -1\pmod 2$, so $(1,0)$ and $(0,1)$ collide, and we cannot divide by~$2$ to invert.
\item Modulo three ($\F_3=\{-1,0,1\}$) works: $1\ne-1$ and $2\cdot 2\equiv 1\pmod 3$. Every entry stays in $\{-1,0,1\}$ regardless of $q$, using just two bits, so a $w$-bit row occupies at most two words throughout the transform.
\end{itemize}

\para{Where the saving comes from}
We process all bit positions in parallel. At two bits per ternary symbol, each row still fits in $O(1)$ words. The sign changes cost $O(q)$ probes, but the usual FWT takes one pass per index bit and costs $\Theta(q\log q)$ probes.

OpenAI's finite Fourier transform~\cite[Theorem~5.1]{FFT} computes the same signed sums with an exact linear circuit of size $O_\eps(q(\log q)^{1/2+\eps})$ for every fixed $\eps>0$. The circuit uses integers and division by powers of two, so it works over $\F_3$. The inverse is the same transform scaled by $1/q$.

To see the saving, split the $a$ index bits into $A$ equal groups for a suitable constant $A$, ignoring rounding. The usual recursion makes $A$ passes of smaller transforms on $a/A$ bits. The recursion in~\cite[Section~5.4]{FFT} batches independent arrays and uses fewer than $A^{1/2+\eps}$ such passes per array on average, plus linear work. Repeating this saving at every level gives the exponent above.

Each scalar wire now carries a packed row. A gate acts on all its coordinates with $O(1)$ probes at fixed addresses. Both transforms and the three scans together cost $O_\eps(q(\log q)^{1/2+\eps})$ probes. With more private memory we stop when a subproblem fits (\cref{lem:fft,lem:transpose}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1pt,y=1pt, >={Stealth[length=4pt,width=4pt]},
  head/.style={font=\sffamily\bfseries\small,anchor=west,inner sep=0pt},
  roadtitle/.style={font=\sffamily\bfseries\small,align=center,inner sep=1pt},
  desc/.style={font=\sffamily\footnotesize,align=center,inner sep=1pt},
  flow/.style={line width=.9pt,rounded corners=3pt,->}]
  \node[head,text=result] at (0,0) {Upper bounds (probes)};
  \draw[rulegray!65] (118,0) -- (460,0);
  \fill[wash] (0,-20) rectangle (113,-60);
  \node[roadtitle] at (56.5,-32) {Fast Walsh transform};
  \node[desc] at (56.5,-48) {OpenAI~\cite{FFT}\quad\S\ref{sec:transform}};
  \draw[flow,result] (115,-40) -- (134,-40);
  \fill[wash] (136,-20) rectangle (240,-60);
  \node[roadtitle] at (188,-32) {Fast transpose};
  \node[desc] at (188,-48) {\S\ref{sec:transpose}};
  \draw[flow,result] (242,-40) -- (258,-40) |- (274,-21);
  \draw[flow,result] (242,-40) -- (258,-40) |- (274,-59);
  \fill[wash] (276,-5) rectangle (460,-37);
  \node[roadtitle,text=result] at (368,-15) {Polynomial words};
  \node[desc] at (368,-28) {Columnsort~\cite{Lei,LLL}\quad\S\ref{sec:column}};
  \fill[wash] (276,-43) rectangle (460,-75);
  \node[roadtitle,text=result] at (368,-53) {Polylogarithmic words};
  \node[desc] at (368,-66) {Large sorters~\cite{Chvatal}\quad\S\ref{sec:smallwords}};

  \node[head,text=link] at (0,-91) {Lower bound (probes)};
  \draw[rulegray!65] (115,-91) -- (460,-91);
  \foreach \x/\task/\detail/\where in {0/Fix one trace/Build a network/sec:trace,161/Choose distances/Tensor geometry~\cite{Prices,DF}/sec:price,322/Account for errors/Copying lemma~\cite{Copy}/sec:errors}{
    \fill[link!6] (\x,-101) rectangle (\x+138,-137);
    \node[roadtitle] at (\x+69,-112) {\task\quad\S\ref{\where}};
    \node[desc] at (\x+69,-126) {\detail};
  }
  \draw[flow,link] (140,-119) -- (159,-119);
  \draw[flow,link] (301,-119) -- (320,-119);

  \node[head,text=result] at (0,-153) {Uniform Word-RAM time (self-contained, \S\ref{sec:wordram})};
  \draw[rulegray!65] (242,-153) -- (460,-153);
  \foreach \x/\task/\detail in {
    0/{Columnsort to $N^\delta$}/{Amortize compiler\quad\S\ref{sec:wordram-compile}},
    161/{Pack $B\times h$ lanes}/{$O(B\log B)$ transpose\quad\S\ref{sec:wordram-pack}},
    322/{Bitwise circuit}/{Tal's sorter~\cite{Tal}\quad\S\ref{sec:wordram-proof}}}{
    \fill[wash] (\x,-163) rectangle (\x+138,-199);
    \node[roadtitle,text=result] at (\x+69,-174) {\task};
    \node[desc] at (\x+69,-188) {\detail};
  }
  \draw[flow,result] (140,-181) -- (159,-181);
  \draw[flow,result] (301,-181) -- (320,-181);
\end{tikzpicture}
\caption{\textbf{Roadmap.} Both probe upper bounds share the same FWT transpose (\S\ref{sec:upper}); the probe lower bound (\S\S\ref{sec:trace}--\ref{sec:errors}) holds under arbitrary coding; and the self-contained \S\ref{sec:wordram} establishes uniform $o(N\log N)$ Word-RAM time.}\label{fig:roadmap}
\end{figure}

\subsection{From Small Groups to All \texorpdfstring{$N$}{N} Records}

We focus on \emph{stable oblivious sorting}. \emph{Oblivious permutation} is an immediate special case: tag each record with its destination~$\pi(i)$, sort by tag, and discard the tags. For stable sorting, we append each record's original index to its key once at the start so that all extended keys are distinct.

Sections~\ref{sec:transform} and~\ref{sec:transpose} give us a fast oblivious \emph{$q$-sorter}. Whenever the client can determine the sorted order of $q$ records in $O(1)$ private words, two transposes and one local reorder (\cref{fig:pieces}) sort both keys and payloads on a fixed schedule in $O_\eps(q(\log q)^{1/2+\eps})$ probes. To sort all $N$ records, we compose disjoint $q$-sorters using a public schedule whose inter-round shuffles cost $O(N)$ probes (\cref{fig:roadmap}). The schedule depends on how many keys fit in a word.

\para{Polynomial words: Columnsort}
When $w\ge N^\gamma$, we can fit $q=\Theta(\min\{N,w/\log N\})$ extended keys in one word. To sort a group of $q$ records, the client reads all $q$ keys into private memory, computes their ranks locally, and runs \cref{fig:pieces} (\cref{lem:leaf}).

To bridge the gap from $N$ records down to groups of size~$q$, we use Leighton's Columnsort~\cite{Lei,LLL} (\cref{lem:column}). Columnsort is an \emph{oblivious recursive reduction}: given $m$ unsorted records (starting at $m=N$, padded to a fourth power of a power of two), it outputs the \emph{fully sorted} array of all $m$ records by making four rounds of black-box calls to a smaller sorter on disjoint columns of size $m^{3/4}$ (at most $m^{1/4}+1$ columns per round), interleaved with fixed, data-independent shuffles costing $O(m)$ probes. Its probe complexity therefore satisfies
\[
 T(m) \le 4(m^{1/4}+1)\,T(m^{3/4}) + O(m),
 \qquad\text{or per record,}\qquad
 \frac{T(m)}{m} \le O(1)\cdot\frac{T(m^{3/4})}{m^{3/4}} + O(1).
\]
Each smaller column sort is solved recursively by Columnsort again ($m\to m^{3/4}\to m^{9/16}\to\cdots$) until the column size drops to at most~$q$, where our coded $q$-sorter (\cref{lem:leaf}) finishes each leaf in $O_\eps((\log N)^{1/2+\eps})$ probes per record. Because $q\ge N^{\Omega_\gamma(1)}$, only a \emph{constant} number of recursive levels is needed to reach size~$q$; thus the per-level $O(1)$ factor stays constant, giving $O_{\gamma,\eps}(N(\log N)^{1/2+\eps})$ probes in total (\cref{thm:main}; general private memory $O(S)$ is handled in \cref{sec:column}). By contrast, recursing Columnsort all the way down to $O(1)$-size columns would take $\Theta(\log\log N)$ levels and multiply total work by $4^{\Theta(\log\log N)}=(\log N)^{\Theta(1)}$, exceeding $N\log N$.

\emph{How one level of Columnsort works.} Set $s=m^{1/4}$ and $r=m^{3/4}$, arrange the $m$ records in column-major order into $s$ columns of height $r$, and run four rounds of column sorts. For simplicity of exposition, we trace a binary ($0/1$) input (\cref{fig:columnsort}); by the $0$--$1$ principle~\cite[Section~5.3.4, Theorem~Z]{Knuth3}, any schedule of column sorts and fixed shuffles that sorts every $0/1$ input automatically sorts arbitrary integer keys as well:
\begin{enumerate}
\item \textbf{Sort each column.} Every column now consists of $0$'s above $1$'s, though different columns may have very different numbers of $0$'s.
\item \textbf{Read column-by-column, write row-by-row, then sort.} Walk down the $s$ sorted columns one by one and fill a fresh $r\times s$ grid row by row (so every $s$ consecutive entries from an old column fill one row, dealing one entry to each new column). An old column with $z$ zeros sends either $\lfloor z/s\rfloor$ or $\lceil z/s\rceil$ zeros to each new column, so across all $s$ old columns, the new zero-counts differ by at most~$s$. Sorting each new column makes the top $u$ rows all~$0$, the bottom $r-v$ rows all~$1$, and leaves only a thin mixed band of $v-u\le s$ rows in between.
\item \textbf{Read row-by-row, write column-by-column, then sort.} Reversing the previous step reads the grid row by row and writes it back column by column. This places the $u$ all-$0$ rows into the first $su$ positions and the $r-v$ all-$1$ rows into the positions from $sv$ onward, packing the entire mixed band into a single contiguous ``dirty'' interval of length at most $s(v-u)\le s^2\le r/2$. Sorting each column immediately clears any dirty interval that already lies inside a single column (before the next shift could push it across a boundary), leaving at most one inverted column boundary.
\item \textbf{Shift by $r/2$, sort, and unshift.} Prepend $r/2$ copies of $-\infty$ and append $r/2$ copies of $+\infty$, shifting every old column boundary to the middle of a new column. Any dirty interval of length $\le r/2$ that straddled an old boundary now lies strictly inside a single column, so sorting each of the $s+1$ columns finishes the sort. Discarding the first and last $r/2$ sentinel positions shifts the sorted array back to its original $m$ positions.
\end{enumerate}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,inner sep=0pt,>={Stealth[length=4pt,width=4pt]},
    heading/.style={font=\sffamily\bfseries\footnotesize,text=link},
    sub/.style={font=\sffamily\scriptsize,text=black!70},
    lbl/.style={font=\sffamily\tiny,text=link}]
  \definecolor{zeroC}{RGB}{200,224,246}
  \definecolor{oneC}{RGB}{235,238,242}
  \definecolor{dirtyC}{RGB}{250,206,154}
  \definecolor{sentC}{RGB}{218,225,232}

  \begin{scope}[shift={(0,0)}]
    \node[heading] at (38,13) {1.\ Sort columns};
    \foreach \c/\h in {0/8.75,1/43.75,2/22.75,3/36.75}{
      \fill[zeroC] (20*\c,0) rectangle (20*\c+16,-\h);
      \fill[oneC]  (20*\c,-\h) rectangle (20*\c+16,-56);
      \draw[link!50,line width=.5pt] (20*\c,0) rectangle (20*\c+16,-56);
    }
    \node[lbl] at (8,-5) {$0$};
    \node[lbl] at (8,-48) {$1$};
    \node[sub] at (38,-65) {uneven $0$-counts};
  \end{scope}

  \draw[->,link,line width=.85pt] (80,-28) -- (112,-28);
  \node[sub] at (96,-20) {col$\to$row};

  \begin{scope}[shift={(116,0)}]
    \node[heading] at (38,13) {2a.\ After col$\to$row};
    \foreach \c/\a/\b/\d/\e in {0/2.625/25.375/34.125/51.625,1/2.625/25.375/34.125/51.625,2/1.75/24.5/33.25/50.75,3/1.75/24.5/33.25/50.75}{
      \fill[oneC]  (20*\c,0) rectangle (20*\c+16,-56);
      \fill[zeroC] (20*\c,0) rectangle (20*\c+16,-\a);
      \fill[zeroC] (20*\c,-14) rectangle (20*\c+16,-\b);
      \fill[zeroC] (20*\c,-28) rectangle (20*\c+16,-\d);
      \fill[zeroC] (20*\c,-42) rectangle (20*\c+16,-\e);
      \draw[link!50,line width=.5pt] (20*\c,0) rectangle (20*\c+16,-56);
    }
    \foreach \y in {-14,-28,-42}{
      \draw[link!35,densely dotted,line width=.5pt] (-1,\y) -- (77,\y);
    }
    \node[sub] at (38,-65) {nearly equal $0$'s};
  \end{scope}

  \draw[->,link,line width=.85pt] (196,-28) -- (228,-28);
  \node[sub] at (212,-20) {sort cols};

  \begin{scope}[shift={(232,0)}]
    \node[heading] at (38,13) {2b.\ Sort columns};
    \foreach \c/\h in {0/29.75,1/29.75,2/26.25,3/26.25}{
      \fill[zeroC] (20*\c,0) rectangle (20*\c+16,-\h);
      \fill[oneC]  (20*\c,-\h) rectangle (20*\c+16,-56);
    }
    \foreach \c in {0,1,2,3}{
      \fill[dirtyC,opacity=.18] (20*\c,-26.25) rectangle (20*\c+16,-29.75);
      \draw[link!50,line width=.5pt] (20*\c,0) rectangle (20*\c+16,-56);
    }
    \draw[orange!80!black,densely dashed,line width=.75pt] (-2,-26.25) -- (78,-26.25);
    \draw[orange!80!black,densely dashed,line width=.75pt] (-2,-29.75) -- (78,-29.75);
    \node[sub,text=orange!70!black] at (38,-65) {mixed band $\le s$ rows};
  \end{scope}

  \draw[->,link,line width=.85pt] (312,-28) -- (344,-28);
  \node[sub] at (328,-20) {row$\to$col};

  \begin{scope}[shift={(348,0)}]
    \node[heading] at (38,13) {3a.\ After row$\to$col};
    \fill[zeroC] (0,0) rectangle (16,-56);
    \fill[zeroC] (20,0) rectangle (36,-50.75);
    \fill[oneC] (20,-50.75) rectangle (36,-52.5);
    \fill[zeroC] (20,-52.5) rectangle (36,-54.25);
    \fill[oneC] (20,-54.25) rectangle (36,-56);
    \fill[zeroC] (40,0) rectangle (56,-1.75);
    \fill[oneC] (40,-1.75) rectangle (56,-3.5);
    \fill[zeroC] (40,-3.5) rectangle (56,-5.25);
    \fill[oneC] (40,-5.25) rectangle (56,-56);
    \fill[oneC] (60,0) rectangle (76,-56);
    \foreach \c in {0,1,2,3}{
      \draw[link!50,line width=.5pt] (20*\c,0) rectangle (20*\c+16,-56);
    }
    \draw[orange!80!black,densely dashed,line width=.75pt] (20,-49) rectangle (36,-56);
    \draw[orange!80!black,densely dashed,line width=.75pt] (40,0)   rectangle (56,-7);
    \node[sub,text=orange!70!black] at (38,-65) {dirty span $\le s^2 \le r/2$};
  \end{scope}

  \draw[->,link,line width=.85pt] (8,-132) -- (36,-132);
  \node[sub] at (22,-124) {sort cols};

  \begin{scope}[shift={(40,-104)}]
    \node[heading] at (38,13) {3b.\ Sort columns};
    \fill[zeroC] (0,0) rectangle (16,-56);
    \fill[zeroC] (20,0) rectangle (36,-52.5);
    \fill[oneC] (20,-52.5) rectangle (36,-56);
    \fill[zeroC] (40,0) rectangle (56,-3.5);
    \fill[oneC] (40,-3.5) rectangle (56,-56);
    \fill[oneC] (60,0) rectangle (76,-56);
    \foreach \c in {0,1,2,3}{
      \draw[link!50,line width=.5pt] (20*\c,0) rectangle (20*\c+16,-56);
    }
    \draw[orange!80!black,densely dashed,line width=.75pt] (20,-52.5) rectangle (36,-56);
    \draw[orange!80!black,densely dashed,line width=.75pt] (40,0)   rectangle (56,-3.5);
    \node[sub,text=orange!70!black] at (38,-65) {only $1$ boundary inverted};
  \end{scope}

  \draw[->,link,line width=.85pt] (120,-132) -- (158,-132);
  \node[sub] at (139,-124) {shift $r/2$};

  \begin{scope}[shift={(162,-104)}]
    \node[heading] at (43,13) {4a.\ After shift $r/2$};
    \fill[sentC] (0,0) rectangle (14,-28);
    \fill[zeroC] (0,-28) rectangle (14,-56);
    \fill[zeroC] (18,0) rectangle (32,-56);
    \fill[zeroC] (36,0) rectangle (50,-24.5);
    \fill[oneC] (36,-24.5) rectangle (50,-28);
    \fill[zeroC] (36,-28) rectangle (50,-31.5);
    \fill[oneC] (36,-31.5) rectangle (50,-56);
    \fill[oneC] (54,0) rectangle (68,-56);
    \fill[oneC] (72,0) rectangle (86,-28);
    \fill[sentC] (72,-28) rectangle (86,-56);
    \node[lbl] at (7,-14) {$-\infty$};
    \node[lbl] at (79,-42) {$+\infty$};
    \foreach \c in {0,1,2,3,4}{
      \draw[link!50,line width=.5pt] (18*\c,0) rectangle (18*\c+14,-56);
    }
    \draw[orange!80!black,densely dashed,line width=.75pt] (36,-24.5) rectangle (50,-31.5);
    \node[sub,text=orange!70!black] at (43,-65) {trapped in one col};
  \end{scope}

  \draw[->,link,line width=.85pt] (252,-132) -- (290,-132);
  \node[sub] at (271,-124) {sort cols};

  \begin{scope}[shift={(294,-104)}]
    \node[heading,text=result] at (43,13) {4b.\ Sorted!};
    \fill[sentC] (0,0) rectangle (14,-28);
    \fill[zeroC] (0,-28) rectangle (14,-56);
    \fill[zeroC] (18,0) rectangle (32,-56);
    \fill[zeroC] (36,0) rectangle (50,-28);
    \fill[oneC] (36,-28) rectangle (50,-56);
    \fill[oneC] (54,0) rectangle (68,-56);
    \fill[oneC] (72,0) rectangle (86,-28);
    \fill[sentC] (72,-28) rectangle (86,-56);
    \node[lbl] at (7,-14) {$-\infty$};
    \node[lbl] at (79,-42) {$+\infty$};
    \foreach \c in {0,1,2,3,4}{
      \draw[link!50,line width=.5pt] (18*\c,0) rectangle (18*\c+14,-56);
    }
    \draw[result,line width=1pt] (36,0) rectangle (50,-56);
    \node[sub,text=result] at (43,-65) {all $0$'s before all $1$'s};
  \end{scope}
\end{tikzpicture}
\caption{\textbf{Step-by-step view of Columnsort on a $0$--$1$ input (and hence arbitrary keys by the $0$--$1$ principle~\cite{Knuth3}).} Here $s=4$, $r=64$, and the first round leaves $(10,50,26,42)$ zeros per column. Blue cells are~$0$, gray cells are~$1$, and dashed orange outlines mark the unsorted region. Separating each shuffle from each column sort shows how \textsf{col$\to$row} balances every column's $0$-count across four horizontal strips~(2a), leaving a mixed band of $\le s$ rows~(2b) that \textsf{row$\to$col} packs into a single mixed span of length $\le r/2$~(3a). Sorting each column leaves at most one inverted boundary of $1$'s before $0$'s~(3b), which shifting by $r/2$ traps inside a single column~(4a) for the final sort~(4b).}\label{fig:columnsort}
\end{figure}

\para{Polylogarithmic words: comparing pieces in a large-arity network}
For $w=\lceil(\log N)^c\rceil$ and $q\approx\sqrt w$, storing $q$ extended keys takes $\Theta(\sqrt w\log N)$ bits. This exceeds $O(w)$ for fixed $1\le c<2$. The $\binom q2=O(w)$ \emph{pairwise comparison results} fit in $O(1)$ words throughout the range.

We therefore transpose the keys together with the payloads and scan the transposed key rows from least to most significant piece (\cref{fig:piece-compare}). Whenever two records' pieces differ, the client updates their comparison bit; when they tie, the earlier bit breaks the tie. After one scan, the table holds the exact order of all $q$ keys, and the client reorders every transposed row and transposes back (\cref{lem:pieces}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,inner sep=0pt,>={Stealth[length=4pt,width=4pt]},
    heading/.style={font=\sffamily\bfseries\small,text=link},
    sub/.style={font=\sffamily\scriptsize,text=black!65},
    idx/.style={font=\sffamily\scriptsize,text=link}]
  \node[heading] at (34,20) {Transposed key pieces};
  \foreach \c/\lbl in {0/A,1/B,2/C,3/D}{
    \node[idx] at (8.5+17*\c,7) {$\lbl$};
  }
  \foreach \r/\rlbl/\entries in {
    0/MSB/{1,1,0,1},
    1//{0,0,1,0},
    2//{1,0,1,1},
    3/LSB/{0,1,1,1}}{
    \node[sub,anchor=east] at (-4,-7.5-15*\r) {\rlbl};
    \foreach \val [count=\c from 0] in \entries{
      \begin{scope}[shift={(17*\c,-15*\r)}]
        \fill[link!6] (.5,-.5) rectangle (16.5,-14.5);
        \node[font=\footnotesize] at (8.5,-7.5) {$\val$};
      \end{scope}
    }
  }
  \draw[->,result,line width=1pt] (76,-56) -- (76,-4);
  \node[sub,text=result,rotate=90,anchor=north] at (80,-30) {scan LSB $\to$ MSB};

  \draw[->,link,line width=.9pt] (94,-30) -- (116,-30);

  \fill[wash,rounded corners=3pt] (120,4) rectangle (300,-64);
  \node[heading,text=result] at (210,-7) {Private comparison table ($\binom{q}{2}\le w$ bits)};
  \node[font=\footnotesize,align=left,anchor=west] at (128,-27)
    {On row $j$, for each pair $(i,i')$:};
  \node[font=\footnotesize,align=left,anchor=west] at (134,-41)
    {$\bullet$ pieces differ $\Rightarrow$ overwrite bit};
  \node[font=\footnotesize,align=left,anchor=west] at (134,-54)
    {$\bullet$ pieces tie $\Rightarrow$ keep earlier bit};

  \draw[->,link,line width=.9pt] (304,-30) -- (326,-30);

  \fill[link!6,rounded corners=3pt] (330,4) rectangle (444,-64);
  \node[heading] at (387,-7) {Exact key order};
  \node[font=\footnotesize,text=result] at (387,-25) {$C < B < A < D$};
  \node[font=\footnotesize,align=center] at (387,-47) {Reorder every row\\[-1pt]and transpose back};
\end{tikzpicture}
\caption{\textbf{Sorting $q\approx\sqrt w$ records without storing their keys.} Scanning transposed key rows from LSB to MSB builds the full $\binom q2$-bit comparison table in $O(1)$ private words, here sorting $A=1010$, $B=1001$, $C=0111$, $D=1011$.}\label{fig:piece-compare}
\end{figure}

With $q=\Theta(\sqrt w)$ polylogarithmic, Columnsort would need superconstant depth, and its fourfold volume blowup per level would be too costly. Instead, we use Chv\'atal's large-arity AKS sorting network~\cite[Theorem~1.2]{Chvatal} (Fact~\ref{fact:aks}). Just as the classic AKS network~\cite{AKS} sorts $N$ wires in $O(\log N)$ layers of disjoint $2$-element comparators, Chv\'atal's network sorts $N$ wires in $O(\log N/\log q)$ layers of fixed public wiring, where each layer partitions the wires into disjoint groups of at most $q$ records and sorts each group independently.

Because the gates in a layer act on disjoint wires, their sizes sum to at most $N$ (at most $2N$ after padding each gate to a power of two). Executing our $q$-sorter (\cref{lem:pieces}) sequentially on each gate with the same $O(1)$ private words costs $O_\eps((\log q)^{1/2+\eps})$ probes per record, plus $O(N)$ probes to route records along the public wires between layers, for $O_\eps(N(\log q)^{1/2+\eps})$ probes per layer. Compressing the depth by $\log q$ while paying only $(\log q)^{1/2+\eps}$ per record per layer saves a factor of $(\log q)^{1/2-\eps}$ over $N\log N$:
\[
 \underbrace{O\!\left(\frac{\log N}{\log q}\right)}_{\text{layers}}
 \times
 \underbrace{O_\eps\!\left(N(\log q)^{1/2+\eps}\right)}_{\text{probes per layer}}
 =O_\eps\!\left(\frac{N\log N}{(\log q)^{1/2-\eps}}\right)
 =O_\eps\!\left(\frac{N\log N}{(c\log\log N)^{1/2-\eps}}\right)
\]
probes (\cref{thm:polylog}), since $q=\Theta(\sqrt w)$ gives $\log q=\Theta(\log w)=\Theta(c\log\log N)$.

\subsection{How Much Can Coding Save?}

Once a word mixes pieces of several records, the balls-and-bins counting argument breaks down completely. Why can coding save at most a $\sqrt{\log N}$ factor? To build intuition, first consider a deterministic algorithm with a \emph{fixed} probe sequence, zero error, and $O(1)$ private words.

\para{Step 1: Charging a coded network via tensor prices}
Compile the fixed schedule of $T$ probes into a wiring diagram $G$: create one vertex per probe (plus $N$ input terminals $u_i$ and $N$ output terminals $v_j$), connect consecutive probes by wires carrying the private state, and connect consecutive accesses to each server cell by a wire carrying its $w$-bit contents. This gives a \emph{single} fixed graph $G$ with $O(T+N)$ word wires and $O(1)$ degree that must realize \emph{every} permutation $\pi$.

Now place the vertices of $G$ in a metric space with distance $d$. If records moved as indivisible balls along paths, the triangle inequality would immediately force
\[
 \underbrace{w\sum_{i\in[N]} d(u_i,v_{\pi(i)})}_{\text{distance moved by records}}
 \ \le\
 \underbrace{w\sum_{xy\in E}d(x,y)}_{\text{total wire capacity}}.
\]
Remarkably, this exact inequality still holds for \emph{arbitrary nonlinear coding} under special metric placements called \emph{spectral placements}~\cite[Section~2, Lemma~2.1]{Prices}. View the execution as a $0/1$ \emph{tensor} recording all valid input--output pairs $(x,y)$, obtained by placing a local truth table $\ind[y=g(x)]$ at each vertex (even when $g$ is nonlinear) and summing over internal wire values. Spectral placements assign every tensor a \emph{tensor price} measured in bits. Two rules govern these prices. Prices add over independent wires, bounding the network's price by the right-hand side. Applying local tables never increases the price. Meanwhile, an exact permutation $\pi$ is a product of $N$ independent equality checks $y_{\pi(i)}=x_i$, whose price is \emph{exactly} the left-hand side.

\para{Step 2: Where the square root comes from}
How can the average distance per matched pair exceed the average wire length by a factor of $\Omega(\sqrt{\log N})$? Compare the conditional entropy of a random edge of $G$ against a random input--output pair:
\begin{itemize}
\item \emph{Wire entropy is $O(1)$:} Because $G$ has $O(1)$ degree, knowing one endpoint of a random edge leaves only $O(1)$ choices for its neighbor ($O(1)$ bits of conditional entropy).
\item \emph{Terminal entropy is $\approx\log N$:} Pick a uniform pair $(u_i,v_j)$ from any dense set $B\subseteq[N]\times[N]$ of at least $N^2/32$ pairs. The pair has at least $2\log N-5$ bits of entropy and the input endpoint has at most $\log N$, leaving at least $\log N-5$ bits of conditional entropy on average.
\end{itemize}
Under \W, Dong and Fan~\cite[Proposition~2.2]{DF} rule out a geometric obstruction called \emph{ports} (our only use of the complexity assumption). OpenAI's entropy--energy theorem~\cite[Theorem~6.1 and Corollary~5.2]{Prices} then converts this $\log N$-fold entropy gap into a $\log N$-fold gap in \emph{mean squared distance}. Adapting Dong and Fan's minimax argument~\cite[Lemma~2.3]{DF} yields \emph{one} simultaneous placement where:
\begin{enumerate}
\item the average \emph{squared} wire length is $O(1)$, so Cauchy--Schwarz bounds the total wire length by $\sum_{xy\in E} d(x,y) = O(T+N)$; and
\item fewer than $N^2/32$ input--output pairs have distance below $\Omega(\sqrt{\log N})$ (taking the square root of the squared distance!).
\end{enumerate}
By averaging, some permutation $\pi$ routes at least $N/2$ records across distance $\Omega(\sqrt{\log N})$ (\cref{lem:geom}). Plugging both bounds into the price inequality cancels $w$ and gives $T=\Omega(N\sqrt{\log N})$. (With $O(S)$ private words, we group $S$ probes per vertex, raising the degree to $O(S)$ and wire entropy to $O(\log(2S))$, which replaces $\log N$ by $R=1+\frac{\log N}{\log(2S)}$ and gives $T=\Omega(N\sqrt R)$.)

\para{Step 3: Handling adaptive probes and constant error}
For an adaptive, statistically oblivious algorithm with constant error, statistical obliviousness still yields one common trace $\tau$ shared by at least $N!/2$ permutations (\cref{lem:trace}), giving the same fixed network $G$ (\cref{lem:network}) and far-pair placement (\cref{lem:geom}). The catch is that on this single trace $\tau$ and a fixed random tape $r_\pi$, the algorithm may succeed on only a tiny $2^{-h}$ fraction of payload arrays (where $h=O((T+N)\log N)$) and output arbitrary errors on the rest. \Cref{sec:errors} turns this noisy partial function back into a full matching price in three finite steps (\cref{fig:lb-pipeline}):
\begin{enumerate}
\item \emph{Kill high-error inputs (\cref{lem:restrict}).} Restrict both endpoints of each pair to the same random subset of values. A correct coordinate needs one value to survive (probability $p$), whereas a mismatched coordinate needs two (probability $\le p^2$). Because fixing the random tape makes the execution a \emph{partial function} (at most $Q^n$ input--output pairs rather than $Q^{2n}$), under the size condition in \cref{lem:restrict} some restriction eliminates every input with more than $\lfloor n/2\rfloor$ mismatches and retains correct density at least $2^{-h-1}$.
\item \emph{Cancel remaining errors (\cref{lem:filter}).} Inclusion--exclusion over subsets of size $\le\lfloor n/2\rfloor$ cancels all remaining errors, isolating the diagonal indicator $M_U$ on the surviving correct inputs~$U$.
\item \emph{Cover missing inputs (\cref{lem:cover}).} Coordinatewise XOR shifts of $U$ cover the entire domain, but overlapping translates would overcount tuples. Using OpenAI's copying lemma~\cite[Proposition~5.2]{Copy}, we gather all matched labels at a single site $z$ so each translate keeps only tuples it covers first. The charge $\delta(\{a_i,b_i,z\})-d(a_i,b_i)$ per label bit cancels against the full copied matching.
\end{enumerate}
Collecting these losses gives $T=\Omega(N\sqrt R)$ whenever $w=\Omega(\log^2 N)$ (\cref{sec:finish}), while exact fixed schedules bypass Step~3 entirely and reach $w\ge\lceil\log N\rceil$ (\cref{cor:fixed-lb}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,inner sep=0pt,>={Stealth[length=4pt,width=4pt]},
    boxtitle/.style={font=\sffamily\bfseries\footnotesize,text=link},
    boxdesc/.style={font=\sffamily\scriptsize,text=black!80,align=center},
    steparrow/.style={draw=link,line width=.9pt,->}]
  \fill[link!6,rounded corners=3pt] (0,0) rectangle (205,-48);
  \node[boxtitle] at (102.5,-13) {1.\ Fix one trace $\tau$ \ (\S\ref{sec:trace})};
  \node[boxdesc]  at (102.5,-33) {Compile $\tau$ into one graph $G$ with $O(T+N)$\\[-1pt]word edges; $0/1$ tables compute partial function $f_\pi$};

  \draw[steparrow] (209,-24) -- (237,-24);

  \fill[link!6,rounded corners=3pt] (241,0) rectangle (446,-48);
  \node[boxtitle] at (343.5,-13) {2.\ Simultaneous placement \ (\S\ref{sec:price})};
  \node[boxdesc]  at (343.5,-33) {Under \W{} (no ports) + minimax: wire length\\[-1pt]$O(T+N)$, while $\ge N/2$ pairs sit $\Omega(\sqrt R)$ apart};

  \draw[steparrow,rounded corners=4pt] (343.5,-48) -- (343.5,-59) -- (102.5,-59) -- (102.5,-70);

  \fill[wash,rounded corners=3pt] (0,-70) rectangle (205,-118);
  \node[boxtitle,text=result] at (102.5,-83) {3.\ Eliminate errors \ (\S\ref{sec:errors}.1--\S\ref{sec:errors}.2)};
  \node[boxdesc] at (102.5,-103) {Random sub-alphabet kills $>n/2$ mismatches;\\[-1pt]inclusion--exclusion isolates diagonal $M_U$};

  \draw[steparrow,result] (209,-94) -- (237,-94);

  \fill[wash,rounded corners=3pt] (241,-70) rectangle (446,-118);
  \node[boxtitle,text=result] at (343.5,-83) {4.\ Cover \& cancel \ (\S\ref{sec:errors}.3--\S\ref{sec:finish})};
  \node[boxdesc] at (343.5,-103) {XOR shifts + label copying lower-bound $\cost(M_U)$;\\[-1pt]balancing wire budget gives $T=\Omega(N\sqrt R)$};
\end{tikzpicture}
\caption{\textbf{Overview of the conditional lower bound.} Steps~1--2 are purely geometric and already yield $\Omega(N\sqrt R)$ for exact fixed schedules down to $w\ge\lceil\log N\rceil$ (\cref{cor:fixed-lb}). Steps~3--4 handle adaptive traces with constant error for $w=\Omega(\log^2 N)$ (\cref{thm:main}).}\label{fig:lb-pipeline}
\end{figure}

\subsection{Beyond Free Local Computation: Uniform Word-RAM Time}

Because our main Walsh construction leaves private computation free, a natural question is whether a \emph{uniform} deterministic client that pays for every local word operation and circuit-generation step can also beat $N\log N$. We prove this in the self-contained \cref{sec:wordram} (\cref{thm:wordram}) by combining Boyle and Naor's parallel Boolean circuit simulation~\cite{BN} with Tal's polynomially constructible stable sorting circuits~\cite{Tal} via three ideas: (i) constant-depth Columnsort shrinks every terminal column to identical height $n=N^{\delta+o(1)}$ so compiling the circuit once costs $o(N)$ time; (ii) capping the batch width at $B\le 2^{\lfloor\sqrt{\lceil\log N\rceil}\rfloor}$ and running $h=\lfloor w/B\rfloor$ key-sharing payload slices per column keeps both the elementary transpose ($O(N\log B)$) and the circuit width ($\beta=\Theta(B)$) independent of large $w$; and (iii) $O(1)$ stable radix passes on $\log n$-bit digits reuse a single compiled circuit. Adapting Boyle and Naor's two-sort reduction~\cite[Figure~4]{BN} then yields $o(N\log N)$ uniform Word-RAM time for sorting, permutation, and offline ORAM (\cref{cor:offline-oram}) across all $w\ge\lceil\log N\rceil$.

\section{Preliminaries}\label{sec:model}

This section fixes notation, defines our client--server memory model and the two tasks, and recalls the classic balls-and-bins lower bound to highlight what changes once coding is allowed.

\para{Notation}
All logarithms are base~$2$, and $[n]=\{0,\ldots,n-1\}$. We write $L_j(x)$ for the $j$-fold binary logarithm truncated below at~$1$ at each step: $L_0(x)=\max\{1,x\}$ and $L_{j+1}(x)=\max\{1,\log_2 L_j(x)\}$. We consider $N\ge 2$ records, each consisting of a $w$-bit payload in $\bits^w$ and a tag of at most $C\lceil\log N\rceil$ bits for a fixed constant $C\ge1$. Throughout the paper we write
\[
 k=\lceil\log N\rceil,\qquad
 \ell=\log(2S),\qquad
 R=1+\frac{\log N}{\ell},
\]
where $O(S)$ is the client's private word capacity ($1\le S\le N$). We assume $w\ge k$ and round nonintegral word lengths up. Implicit constants in asymptotic notation may depend on $C$ and on the fixed constants of the memory model.

\subsection{The Model and the Two Tasks}

We work in the standard external-memory / oblivious-RAM probe model, where the client interacts with an untrusted server storing $w$-bit cells:
\begin{itemize}
\item \textbf{Server memory and probes.} The server holds $N^{O(1)}$ cells of $w$ bits each. Input payloads occupy $N$ public cells (one payload per cell), and their tags are stored separately in public cells. Output locations are also public and may either coincide with the input array (in-place) or be disjoint. Unused scratch cells start with fixed public values. Each \emph{probe} reads one server cell and may overwrite it; all accesses to inputs, tags, outputs, and scratch cells count toward the worst-case probe complexity.
\item \textbf{Private memory and free local computation.} The client maintains a private state of $O(Sw)$ bits (i.e., $O(S)$ words), which holds all retained coins, registers, and data-dependent control information. Computation on this private state is free.
\item \textbf{Nonuniformity and randomness.} An algorithm may depend nonuniformly on public parameters $(N,w,S)$ (in particular, a fixed probe schedule can be hardwired into its program), but the program is independent of the input. The client may draw fresh independent fair bits and must store any bits it retains in its private state. There is no other mutable storage. (Our upper bounds also run in polynomial client computation time, and nonuniformity in \cref{lem:fft} is only a convenience to avoid storing an $O(\log\log N)$-word recursion stack on the server.)
\end{itemize}

\begin{definition}[Obliviousness]\label{def:priv}
The \emph{trace} $\mathsf{Trace}(z)$ on an input $z$ is the sequence of accessed addresses and operation types, including its length. An algorithm is \emph{$\eta$-statistically oblivious} if there exists a distribution $\mathcal D$ depending only on public parameters such that for every valid input~$z$,
\[
 \TV(\mathsf{Trace}(z),\mathcal D)\le\eta,
 \qquad\text{where}\quad
 \TV(P,Q)=\max_E |P(E)-Q(E)|.
\]
When $\eta=0$, we call the algorithm \emph{perfectly oblivious}.
\end{definition}

\Cref{def:priv} captures access-pattern privacy, treating cell contents as hidden. In \cref{sec:enc} we show how counter-mode encryption hides cell contents from a passive server that also observes ciphertexts. Any deterministic algorithm with a fixed probe schedule is perfectly oblivious ($\eta=0$). Correctness is required on the entire output for every fixed input (with probability at least $2/3$ over private coins for randomized algorithms, or probability~$1$ for zero-error algorithms), and we measure the worst-case number of probes over all inputs and coins.

\begin{definition}[Permutation and stable sorting]
In \emph{oblivious permutation}, the tags specify a bijection $\pi:[N]\to[N]$ and the output payloads must satisfy $y_{\pi(i)}=x_i$ for every $i\in[N]$. In \emph{stable oblivious sorting}, the tags are keys (with repetitions allowed) and the output is the list of records ordered lexicographically by $(\text{key}, \text{original index})$.
\end{definition}

Sorting by destination $\pi(i)$ and discarding the tags reduces permutation to stable sorting at the cost of one linear scan. Conversely, in our lower bound for permutation we may grant the client free read-only access to $\pi$: this only strengthens the client (it can simulate reading tags and introduces no dependence on the payloads; equivalently, once $\pi$ is fixed, its tags in server memory are constants). (The uniform Word-RAM model and offline ORAM formulation used for \cref{thm:wordram,cor:offline-oram} are stated self-containedly in \cref{sec:wordram}.)

\subsection{Existing Results in the Indivisible (Balls-and-Bins) Model}\label{sec:bench}

To see exactly what changes when coding is permitted, we recall the balls-and-bins counting bound. In the \emph{indivisible} model, each payload is an opaque object: the client may copy, move, or discard objects and compute freely on tags, but it can only write an object to a cell if it currently holds a copy of it. Let $M=O(S)$ be the maximum number of objects held in private memory.

\para{Step 1: Bounding permutations per trace}
Fix distinct input objects and any trace of length at most~$T$. We claim that at most $(M+2)^{2T}$ output permutations can be produced along this trace. Maintain a canonically ordered list of at most $M$ distinct objects containing everything currently held by the client (keeping obsolete entries until space is needed). Each probe brings in at most one new object. The client then has at most $M+2$ choices for what to write to the probed cell (including an empty value) and at most $M+2$ choices for which object, if any, to evict from the augmented list. Copying an object internally creates no new distinct object. Thus at most $(M+2)^{2T}$ sequences of choices, and hence at most $(M+2)^{2T}$ output permutations, can arise on this trace.

\para{Step 2: Averaging over traces}
Consider any $1/10$-statistically oblivious algorithm that succeeds with probability at least $2/3$ on every input. For each permutation~$\pi$, the set of traces admitting a correct execution has probability at least $2/3$ on input~$\pi$, and therefore mass at least $2/3-1/10>1/2$ under the common distribution~$\mathcal D$. By averaging, some single trace realizes at least $N!/2$ permutations. Hence
\[
 (M+2)^{2T} \ge \frac{N!}{2}
 \implies T = \Omega\!\left(\frac{N\log N}{\log(2M)}\right) = \Omega\!\left(\frac{N\log N}{\ell}\right).
\]
Since overwriting all $N$ output cells also requires $\Omega(N)$ probes, we obtain $T=\Omega(NR)$ for permutation, and by the reduction above, for stable sorting as well. When $S=O(1)$, both tasks require $\Omega(N\log N)$ probes.

\section{The Oblivious Sorting Algorithm}\label{sec:upper}

We now prove the upper bounds in \cref{thm:main,thm:polylog}. Throughout this section, fix $\eps>0$ and set $\theta=1/2+\eps$. We build the algorithms in four modular steps:
\begin{enumerate}
\item a packed Walsh--Hadamard transform over $\F_3$ that tracks client memory (\cref{sec:transform});
\item a fast matrix transpose and a small-group sorter when keys fit in one word (\cref{sec:transpose});
\item the polynomial-word algorithm via Columnsort (\cref{sec:column}); and
\item the polylogarithmic-word algorithm via piece-by-piece comparison and Chv\'atal's large-arity sorting network (\cref{sec:smallwords}).
\end{enumerate}

\subsection{A Packed Walsh Transform}\label{sec:transform}

For $a\ge0$, let $H_a$ denote the $2^a\times 2^a$ Walsh--Hadamard matrix over $\F_3$ with entries
\[
 H_a[u,x]=(-1)^{\langle u,x\rangle},
 \qquad u,x\in\bits^a,
\]
where $\langle u,x\rangle$ is the inner product over $\F_2$. For $u\ne v$, pairing strings $x$ that differ on a coordinate where $u_j\ne v_j$ shows that rows $u$ and $v$ are orthogonal, while each row has squared norm $2^a$ in $\F_3$. Since $2$ is invertible modulo~$3$, we have $H_a^{-1}=2^{-a}H_a$.

In a \emph{packed transform}, each of the $2^a$ entries is a vector of $p=O(w)$ ternary symbols in $\F_3$, and $H_a$ acts independently on each of the $p$ coordinates. Encoding each ternary symbol in two bits stores each vector in $O(1)$ server words, so any fixed linear combination of $O(1)$ vectors costs $O(1)$ probes. Throughout this section all transform lengths and sorting group sizes are $O(N)$.

\para{The Fourier recursion we import}
We use the finite prime-radix recursion from~\cite[Section~5.4, equation~(5.3), and Proposition~5.2(1)]{FFT}, before it is unrolled into a circuit-size bound.

\begin{fact}[Prime-radix recursion, specialized to radix two]\label{fact:fft}
For any $\theta>1/2$, there exist constants $A\ge2$, $W\ge1$, and $\sigma\ge1$ with $\sigma/W<A^\theta$ such that for every integer $f\ge1$, a fixed linear program computes $W$ independent copies of $H_{Af}$ using:
\begin{enumerate}
\item a bounded number of passes totaling $O_\theta(2^{Af})$ linear operations and fixed data movements; and
\item $\sigma$ recursive calls, each applying $H_f$ independently to $2^{(A-1)f}$ disjoint groups of $2^f$ entries of a work array.
\end{enumerate}
All constants and wiring depend only on the parameters.
\end{fact}

To see why this specializes to $\F_3$, note that the radix-two program in~\cite[Section~5]{FFT} operates over the base ring $\mathbb Z[1/2]$ with root of unity~$-1$ (no denominators divisible by~$3$ appear). Because the source construction expands any auxiliary finite free extension into coordinates over $\mathbb Z[1/2]$ before counting $W$ and $\sigma$, reduction modulo~$3$ is a well-defined ring homomorphism $\mathbb Z[1/2]\to\F_3$ on every gate, and the expanded linear program applies coordinatewise to packed vectors.

\begin{lemma}\label{lem:fft}
Either direction of the packed transform $H_a$ on $2^a$ entries can be evaluated with a fixed access pattern, $O(S)$ private words, and
\[
 O_\eps\!\left(2^a(1+a/\ell)^\theta\right)
\]
probes.
\end{lemma}
\begin{proof}
Because $H_a^{-1}=2^{-a}H_a$, scaling by $2^{-a}$ in one linear scan reduces the inverse to the forward transform. Choose a constant integer $r$ large enough that
\[
 b=\frac{\sigma}{W}\!\left(1+\frac{W}{2^r}\right)<A^\theta.
\]

\emph{Base cases.} If $a\le\lceil\ell\rceil$, then $2^a\le 4S$: the client reads all $2^a$ packed vectors into private memory, evaluates $H_a$ locally, and writes the result back in $O(2^a)$ probes. If $a<r+A$, a direct fixed butterfly circuit costs $O(a)=O_\eps(1)$ probes per entry.

\emph{Recursive step and probe complexity.} Otherwise, set $f=\lfloor(a-r)/A\rfloor$ and split the $a$-bit index into $Af$ active bits and $a-Af$ remaining bits. Because $H_a=H_{Af}\otimes H_{a-Af}$, we first apply $H_{Af}$ along the active bits for each of the $B=2^{a-Af}\ge 2^r$ fixings of the remaining bits, and then apply $H_{a-Af}$ along the remaining bits. The second stage has dimension $a-Af<r+A$ and takes $O_\eps(1)$ probes per entry.

For the first stage, group the $B$ independent arrays into $\lceil B/W\rceil$ batches of $W$, padding the last batch with zero arrays, and apply Fact~\ref{fact:fft} to each batch. Let $U(a)$ denote the number of probes per packed entry. Each of the $\sigma$ calls in Fact~\ref{fact:fft} costs at most $2^{Af}U(f)$ probes, while all linear operations and fixed gathers/scatters cost $O_\eps(1)$ probes per entry. Hence
\[
 U(a)\le C+\frac{\lceil B/W\rceil\sigma}{B}\,U(f)
     \le C+b\,U(f)
\]
for a constant $C=C(\eps)$. Each level divides the index length by at least~$A$, so after at most $d=\lceil\log_A(\max\{1,a/\ell\})\rceil$ levels we reach $a\le\lceil\ell\rceil$. Bounding $b<A^\theta$ (with $A^\theta>1$) gives a geometric sum bounded by $U(a)=O_\eps(A^{d\theta})=O_\eps((1+a/\ell)^\theta)$.

\emph{Private memory and fixed schedule.} Because the recursion tree depends only on $(a,S,\eps)$, we expand the entire call sequence in advance into a flat program of length polynomial in $N$, keeping intermediate arrays on the server. Outside the base case, the client holds only $O(1)$ packed vectors plus an $O(\log N)$-bit program counter in $O(1)$ words (avoiding any recursion stack), and every probe address is fixed.
\end{proof}

\subsection{Transposition and Small-Group Sorting}\label{sec:transpose}

We now turn the packed transform into a fast oblivious matrix transpose, and from there into an oblivious sorter for any group whose keys fit in one word.

\begin{lemma}\label{lem:transpose}
Let $q=2^a$ and suppose a $q\times q$ matrix has $b$-bit entries with $qb=O(w)$, stored one row per $O(1)$ words. There is a deterministic, perfectly oblivious algorithm that transposes the matrix using $O(S)$ private words and $O_\eps(q(1+a/\ell)^\theta)$ probes.
\end{lemma}
\begin{proof}
Identify $[q]$ with $\bits^a$, and define two permutations of matrix positions:
\[
 L(x,c)=(x,c\oplus x),\qquad D(x,c)=(x\oplus c,c).
\]
Composing $L$, $D$, and $L$ transposes the matrix, since
\[
 (x,c)\xrightarrow{L}(x,c\oplus x)
       \xrightarrow{D}(c,c\oplus x)
       \xrightarrow{L}(c,x).
\]
We execute the three steps in order:
\begin{enumerate}
\item \textbf{Apply $L$:} Scan each row $x$, locally permute its entries via $c\mapsto c\oplus x$, and write it back ($O(q)$ probes).
\item \textbf{Apply $D$ via FWT:} View each row as a vector of $p=qb=O(w)$ bits embedded in $\F_3^p$. Apply the forward packed transform of \cref{lem:fft} down the columns. Next, scan each transformed row $u$ and multiply all $b$ coordinates of column $c$ by the public sign $(-1)^{\langle u,c\rangle}$ ($O(q)$ probes). Finally, apply the inverse packed transform of \cref{lem:fft}.
\item \textbf{Apply $L$ again:} Scan each row once more and permute its entries via $c\mapsto c\oplus x$ ($O(q)$ probes).
\end{enumerate}

\emph{Correctness and cost.} Fix any column $c$ and any bit position within that column, and let $v\in\F_3^q$ be the column of bits before Step~2. The shifted column $v'_x=v_{x\oplus c}$ satisfies
\[
 (H_a v')_u
 =\sum_{x\in\bits^a}(-1)^{\langle u,x\rangle}v_{x\oplus c}
 =(-1)^{\langle u,c\rangle}\sum_{y\in\bits^a}(-1)^{\langle u,y\rangle}v_y
 =(-1)^{\langle u,c\rangle}(H_a v)_u,
\]
substituting $y=x\oplus c$. Thus multiplying row $u$ of $H_a v$ by $(-1)^{\langle u,c\rangle}$ and applying $H_a^{-1}$ recovers $v'$ exactly (so every output entry is again in $\bits$). All three steps use fixed public addresses and $O(S)$ private words, and the two calls to \cref{lem:fft} dominate the probe count at $O_\eps(q(1+a/\ell)^\theta)$.
\end{proof}

\para{Remark (Alternative proof for $S=O(1)$)}
OpenAI's tape algorithm~\cite[Theorem~2.1 and Section~2.5]{Tape} exchanges the two $a$-bit fields in each address $(x,c,t)$ in $O_\eps(qw(\log q)^{1/2+\eps})$ steps for $q\ge2$. We use the buffered simulation of Li, Li, and Liu~\cite[Lemma~A.1 and Appendix~E]{LLL}. To keep the schedule public, fix the scans and recursive calls from the dimensions and address digits, and give each local table operation fixed time. In $w$ steps each head stays within its starting block of $w$ symbols and the two neighboring blocks. Reading and writing back these public windows costs $O_\eps(1)$ probes per group of $w$ steps.

\begin{lemma}\label{lem:leaf}
Suppose $q=2^a$ satisfies $qk\le w$. Then $q$ records can be stably sorted on a fixed schedule using $O(S)$ private words and $O_\eps(q(1+a/\ell)^\theta)$ probes.
\end{lemma}
\begin{proof}
We implement the transpose--reorder--transpose pattern of \cref{fig:pieces}:
\begin{enumerate}
\item \textbf{Compute ranks locally.} Read all $q$ tags (augmented with original indices to break ties) into private memory. Since $qk\le w$, all tags occupy $O(w)$ bits. Compute each rank $r_i\in[q]$ locally, breaking ties between identical padding records by their position in the group, and retain the permutation $i\mapsto r_i$ in $O(1)$ words.
\item \textbf{Transpose payloads.} Split each $w$-bit payload into $q$ pieces of $b=\lceil w/q\rceil$ bits, padding on the right so $qb\le w+q\le 2w$. Apply \cref{lem:transpose}.
\item \textbf{Reorder and transpose back.} Scan each transposed row $j$, move piece~$i$ to column~$r_i$ privately, and write the row back ($O(q)$ probes). Apply \cref{lem:transpose} a second time, strip the padding, and write the sorted tags sequentially from private memory.
\end{enumerate}
After Step~3, every piece of payload~$i$ sits in row~$r_i$ and its original column~$j$, reassembling payload~$i$ at output position~$r_i$. Retaining the permutation during the two transposes takes $O(1)$ additional private words, all probe addresses are fixed, and the two transposes give the stated probe bound.
\end{proof}

\subsection{Polynomial Words via Columnsort}\label{sec:column}

We give a self-contained proof of Leighton's Columnsort~\cite{Lei} for the dimensions below. Li, Li, and Liu~\cite[Proposition~7.1]{LLL} use the special case $r=s^3$ with $s=2^t$ and $t\ge3$.

\begin{lemma}\label{lem:column}
Let $s\ge 2$, let $r$ be even and divisible by $s$, and suppose $r\ge 2s^2$. Sorting $rs$ records reduces to four rounds of sorting disjoint columns of $r$ records each (at most $s+1$ columns per round), plus $O(rs)$ fixed probes.
\end{lemma}
\begin{proof}
Arrange the $rs$ records in $s$ consecutive columns of height $r$ (column-major order, zero-indexed):
\begin{enumerate}
\item Sort each of the $s$ columns.
\item Permute position $j$ to $(j\bmod s)r+\lfloor j/s\rfloor$ (dealing each column cyclically across all $s$ columns), and sort each new column.
\item Apply the inverse permutation, and sort each column.
\item Prepend $r/2$ copies of $-\infty$ and append $r/2$ copies of $+\infty$ (encoded with extra tag bits), sort each of the resulting $s+1$ columns, and discard the first and last $r/2$ positions.
\end{enumerate}
Each fixed permutation and sentinel padding takes $O(rs)$ probes using a fresh array.

\emph{Correctness (0--1 principle).} Fix any threshold and replace keys at or below it by~$0$ and the rest by~$1$. Since every step commutes with thresholding, it suffices to verify that every binary input ends up sorted. After Step~1, each column consists of zeros followed by ones. Because $s$ divides $r$, Step~2 deals each old column cyclically starting at column~$0$; an old column with $z$ zeros contributes either $\lfloor z/s\rfloor$ or $\lceil z/s\rceil$ zeros to each new column. Thus the new column zero-counts differ by at most~$s$; let $u$ and $v$ be their minimum and maximum.

After sorting in Step~2 and undoing the permutation in Step~3, all positions before $su$ hold~$0$ and all positions from $sv$ onward hold~$1$. The remaining ``dirty'' interval has length at most $s(v-u)\le s^2\le r/2$. Sorting the original columns in Step~3 preserves the settled regions and sorts the array unless the dirty interval straddles one column boundary. In that case, shifting by $r/2$ in Step~4 places the entire dirty interval inside a single column, and the final column sort finishes the job.
\end{proof}

\begin{proof}[Proof of the upper bound in \cref{thm:main}]
Attach each record's original index to its key once at the start for stability (for permutation, use destination $\pi(i)$ as the key and discard it at the end).

\emph{Recursive algorithm.} On a subproblem of size $m$, let $q$ be the least power of two with $q\ge m$.
\begin{itemize}
\item If $qk\le w$, pad to $q$ records with large sentinel keys and invoke \cref{lem:leaf}.
\item Otherwise, let $s$ be the least power of two with $s^4\ge m$ (so $s\ge 2$ and $s^4<16m$), pad to $s^4$ records, and invoke \cref{lem:column} with $r=s^3$, recursing on each column of height~$r$.
\end{itemize}
All padding is removed upon returning from each call; sentinels at deeper levels are chosen outside the active key range with arbitrary payloads, adding only $O(1)$ tag bits per level (hence $O_\gamma(1)$ bits in total across the constant number of levels).

\emph{Depth and total volume.} Each recursive child has size $r=s^3\le 8m^{3/4}$, and the total size of all children across the four rounds is at most $4(s+1)s^3=O(m)$. After $j$ levels along any branch, the subproblem size $m_j$ satisfies $\log m_j\le (3/4)^j\log N+12$. Choose a constant $j=j(\gamma)$ with $(3/4)^j<\gamma/2$. For all sufficiently large $N$, we then have $2m_j k\le w$, so the recursion terminates in at most $j=O_\gamma(1)$ levels (bounded $N$ is handled directly). Since each level multiplies total volume by $O(1)$, the sum of padded sizes over all calls is $O_\gamma(N)$.

\emph{Probe complexity and obliviousness.} Every leaf call of \cref{lem:leaf} costs $O_\eps(R^\theta)$ probes per padded record (as $1+a/\ell\le O(R)$), and internal shuffles cost $O(1)$ probes per record per level. Summing over the $O_\gamma(N)$ total volume gives $O_{\gamma,\eps}(NR^\theta)$ probes. Every dimension, padding size, and access address depends solely on public parameters, and the algorithm is deterministic with zero error.
\end{proof}

\subsection{Polylogarithmic Words via Large Sorters}\label{sec:smallwords}

When a single key fills a word, the client can no longer hold all $q$ keys of a group in private memory. We first show how to sort $p\approx\sqrt w$ records between the two transposes using only $O(p^2)=O(w)$ bits of private comparison state.

\begin{lemma}[Sorting a group by comparing pieces]\label{lem:pieces}
Let $w\ge k$ and let $p$ be a power of two with $p^2\le w$. Given $p$ records with distinct $O(k)$-bit extended keys, a client with $O(1)$ private words can sort them on a fixed schedule using $O_\eps(p(1+\log p)^\theta)$ probes.
\end{lemma}
\begin{proof}
Encode all extended keys in a common fixed-width binary format of length $K=O(k)$, ordered lexicographically from most to least significant bit.

\emph{1. Packing and first transpose.} Pad each record's key and payload separately on the right to multiples of $p$ bits, and divide each into $p$ equal pieces. For record~$i$, let entry $(i,j)$ store both key piece $a_{ij}$ and payload piece $b_{ij}$. Each row has bit-length
\[
 p\big(\lceil K/p\rceil+\lceil w/p\rceil\big)
 \le K+w+2p=O(w),
\]
so it occupies $O(1)$ words. Transpose the $p\times p$ matrix via \cref{lem:transpose} (with $S=1$), placing $(a_{ij},b_{ij})$ for all $i\in[p]$ into row~$j$.

\emph{2. LSB-to-MSB comparison scan.} Initialize a private comparison table $C_{ii'}$ for every pair $i<i'$ to ``equal.'' Scan the transposed rows in reverse order $j=p-1,\ldots,0$ without modifying server memory: whenever $a_{ij}\ne a_{i'j}$, overwrite $C_{ii'}$ with the outcome of comparing $a_{ij}$ against $a_{i'j}$; otherwise keep $C_{ii'}$ unchanged. By induction from $p-1$ down to~$0$, after row~$j$ the entry $C_{ii'}$ records the exact lexicographic order of the key suffixes starting at piece~$j$. After row~$0$, the table holds all exact pairwise key comparisons.

\emph{3. Reordering and second transpose.} Locally compute each record's rank $r_i$ as the number of keys smaller than key~$i$; since all keys are distinct, $i\mapsto r_i$ is a permutation. In one scan over rows $j=0,\ldots,p-1$, move entry $(a_{ij},b_{ij})$ to column $r_i$ within row~$j$ privately and write the row back. Transpose once more via \cref{lem:transpose} and strip the padding. Output row~$r_i$ now holds the original key and payload of record~$i$.

\emph{Memory and probe complexity.} The comparison table, ranks, and one row require $O(p^2+p\log p+w)=O(w)$ private bits, i.e., $O(1)$ private words. The two scans cost $O(p)$ probes, and the two calls to \cref{lem:transpose} cost $O_\eps(p(1+\log p)^\theta)$ probes, all at fixed public addresses.
\end{proof}

To compose these $p$-sorters into an $N$-sorter without Columnsort's exponential-in-depth volume blowup, we use Chv\'atal's large-arity AKS network.

\begin{fact}[Chv\'atal {\cite[Theorem~1.2]{Chvatal}}]\label{fact:aks}
For $2\le q\le N$, there exists a sorting network on $N$ wires of depth $O(\log N/\log q)$ whose gates each sort at most $q$ inputs, with an absolute implicit constant independent of $q$ and $N$.
\end{fact}
The cited depth bound is $(48+o(1))\log_q N+115$ as $q\to\infty$; binary AKS networks~\cite{AKS} handle bounded~$q$.

\begin{proof}[Proof of \cref{thm:polylog}]
Attach each record's original index to its key \emph{once} before the first layer for stability (or use destination $\pi(i)$ as the key for permutation). Let $q$ be the largest power of two with $q\le\sqrt w$ (in the stated range $w\le N$ up to rounding; bounded $N$ with $q<2$ is handled directly).

\emph{Evaluating the network.} Execute the sorting network of Fact~\ref{fact:aks} layer by layer. Within each layer, process the gates one at a time using the same $O(1)$ private words: for a gate of arity $h\le q$, pad its inputs to the next power of two $p$ ($p\le q$, $p<2h$, $p^2\le w$) using distinct large sentinel keys, sort them via \cref{lem:pieces}, and discard the padding.

\emph{Probe complexity and obliviousness.} Because gates in a layer act on disjoint wires, their padded arities sum to at most $2N$. Gathering gate inputs, scattering outputs along the public wiring, and copying idle wires cost $O(N)$ probes per layer. Applying \cref{lem:pieces} to all gates in a layer costs $O_\eps(N(\log q)^{1/2+\eps})$ probes. Multiplying by the depth $O(\log N/\log q)$ gives
\begin{align*}
 O_\eps\!\left(\frac{\log N}{\log q}\cdot N(\log q)^{1/2+\eps}\right)
 &=O_\eps\!\left(\frac{N\log N}{(\log w)^{1/2-\eps}}\right)\\
 &=O_\eps\!\left(\frac{N\log N}{(c\log\log N)^{1/2-\eps}}\right)
\end{align*}
probes, using $\log q=\lfloor(\log w)/2\rfloor$ and $\log w=c\log\log N+O(1)$ uniformly over $1\le c\le\log N/\log\log N$. All wiring, padding, and probe addresses depend only on public parameters, giving a deterministic, zero-error, perfectly oblivious algorithm.
\end{proof}

\section{From an Adaptive Algorithm to a Fixed Network}\label{sec:trace}

We now turn to the lower bound in \cref{thm:main}. We work with oblivious permutation, grant the client free read-only access to $\pi$, and let $T$ be the worst-case number of probes. This section is purely combinatorial and uses no complexity assumption: we first isolate a single trace $\tau$ shared by at least half the permutations (\cref{lem:trace}), and then compile $\tau$ into one fixed wire network computing each permutation's execution along~$\tau$ (\cref{lem:network}).

\subsection{Choosing One Trace}

Before fixing the coins, we give the client a separate independent stream of fair bits for initialization and for each probe number. The stream for probe~$j$ supplies all fresh coins used after observing that cell and before issuing the next probe or stopping. Initialization supplies the coins up to the first probe. This preserves the joint law of the trace and output on each input, since the unread suffix of a sequential tape of independent fair bits is fresh and independent of the past at each such stopping time. The client retains the same private state and uses the same probe budget. We call the collection of streams a random tape. Once fixed, it lets us simulate any probe from its number, the incoming private state, and the observed cell value.

\begin{lemma}\label{lem:trace}
There exist an integer $h=O((T+N)k)$, a trace $\tau$, and a set $\mathcal P$ of at least $N!/2$ permutations such that for every $\pi\in\mathcal P$, there is a fixed random tape $r_\pi$ on which the algorithm follows $\tau$ and outputs the correct permutation on at least a $2^{-h}$ fraction of all payload arrays.
\end{lemma}
\begin{proof}
Each step of a trace specifies an address and operation type (or a stop symbol) in $O(k)$ bits, so there are at most $2^H$ possible traces for some integer $H=O((T+N)k)$. Set $h=H+4$.

Fix $\pi$ and sample uniform independent payloads together with independent private coins. Call a trace $t$ \emph{good for $\pi$} if
\[
 \Pr[\mathsf{Trace}=t\text{ and output is correct}]\ge 2^{-h}.
\]
The total success probability on non-good traces is at most $2^{H}\cdot 2^{-h}=1/16$, so the good traces have probability at least $2/3-1/16$ under the algorithm's trace distribution on~$\pi$. Averaging the $1/10$-statistical obliviousness bound over payloads shows this trace distribution lies within statistical distance $1/10$ of the common distribution~$\mathcal D$. Hence the good traces have $\mathcal D$-mass at least $2/3-1/16-1/10>1/2$.

Averaging over a uniform $\pi$ yields a single trace $\tau$ that is good for a set $\mathcal P$ of at least $N!/2$ permutations. For each $\pi\in\mathcal P$, averaging over the private random tape fixes a tape $r_\pi$ achieving correctness on at least a $2^{-h}$ fraction of payload arrays while following~$\tau$.
\end{proof}

\subsection{The Network of a Trace}

We represent an execution along the fixed trace $\tau$ as a \emph{tensor network}. Each edge (wire) of alphabet size $Q$ connects two vertices and carries a value in $[Q]$. Each vertex holds a local table on its incident wire values, and designated terminal vertices also carry external indices for the input and output payloads. For any assignment to the external indices, the \emph{tensor computed by the network} multiplies all vertex tables and sums over all assignments to internal wires. All tables we construct are $0/1$-valued, viewed over $\C$.

\begin{lemma}\label{lem:network}
There exists a single connected multigraph $G$ with $N$ input terminals $u_i$, $N$ output terminals $v_j$, $O(T+N)$ edges, and at most $O(S)$ distinct neighbors per vertex, where every edge has alphabet size at most $2^w$. For each $\pi\in\mathcal P$, one can assign $0/1$ vertex tables on $G$ computing the indicator tensor
\[
 F_\pi(x,y)=\ind[\,f_\pi(x)\text{ is defined and equals }y\,]
\]
of a partial function $f_\pi:[2^w]^N\rightharpoonup[2^w]^N$ that is correct ($y_{\pi(i)}=x_i$ for all $i$) on at least a $2^{-h}$ fraction of inputs~$x$.
\end{lemma}
\begin{proof}
\emph{Constructing the graph $G$.} Partition the probes of $\tau$ into consecutive \emph{epochs} of $S$ probes each (with a possibly shorter final epoch), and create one vertex per epoch. Connect successive epochs by $O(S)$ parallel word wires carrying the entire private state. For each server memory cell, connect successive epochs that access it by a single word wire carrying the cell's intervening contents (repeated touches to a cell within one epoch stay local to that vertex).

Add $N$ input terminals $u_i$ and $N$ output terminals $v_j$: each $u_i$ feeds its initial payload cell to the first epoch accessing it, each $v_j$ receives its final payload cell from the last epoch accessing it, and any untouched cell that is both an input and an output is wired directly from $u_i$ to $v_j$. Fixed initial constants (such as non-payload cells) are enforced locally. Finally, string a path of dummy wires of alphabet size~$1$ across all vertices to guarantee connectivity. Clearly $G$ depends only on $\tau$ and the public memory layout.

\emph{Edge count and degree.} There are at most $\lceil T/S\rceil$ epochs, each sending $O(S)$ state wires, contributing $O(T+S)$ state edges; the cell chains and terminals contribute $O(T+N)$ edges in total. Because $S\le N$, the total edge count is $O(T+N)$. Each epoch touches at most $S$ cells, so it has at most $S$ incoming and $S$ outgoing cell neighbors plus $O(1)$ state and path neighbors, giving $O(S)$ distinct neighbors per vertex.

\emph{Vertex tables and correctness.} Fix $\pi\in\mathcal P$ and the tape $r_\pi$ from \cref{lem:trace}. At each epoch vertex, define the $0/1$ table by simulating the client's deterministic transitions (given $\pi$ and $r_\pi$) on the incoming state and cell wires: the table outputs~$1$ precisely when every simulated probe address, operation type, and stopping decision agrees with $\tau$ and the outgoing wires match the simulated outputs. Terminal tables identify their incident wire with the external index (or, for untouched cells, ignore an unaccessed non-output input and enforce the fixed initial constant on an unaccessed non-input output).

By induction in chronological order, for each input $x$ there is at most one consistent assignment to all internal wires, and it exists precisely when the execution on $(x,\pi,r_\pi)$ follows~$\tau$. Thus the network computes the exact $0/1$ indicator $F_\pi(x,y)$ of the partial function $f_\pi$ (with no correctness test built into any vertex). By \cref{lem:trace}, $f_\pi$ is correct on at least a $2^{-h}$ fraction of inputs~$x$.
\end{proof}

\section{The Cost of Routing on a Fixed Network}\label{sec:price}

This section develops the geometric lower bound on the fixed network $G$ from \cref{sec:trace}. We organize it in three parts:
\begin{enumerate}
\item the \emph{tensor price} rules (\cref{sec:rules}), which bound the price of a network tensor by total wire length even for arbitrary nonlinear vertex tables;
\item the \emph{spectral placement} input imported from \W{} (\cref{sec:geom}); and
\item a minimax argument (\cref{sec:placement}) finding one placement that separates at least $N/2$ matched pairs by $\Omega(\sqrt R)$ while keeping wire length $O(E)$ and terminal diagonal rate $O(k)$.
\end{enumerate}

All tensors below are finite arrays over $\C$. Each index is assigned to a point called its \emph{site}; multiple indices at the same site are grouped as a single tuple.

\subsection{Tensor Prices}\label{sec:rules}

A \emph{local linear map} acts on the indices at a single site, replacing a tuple index $i$ by $j$ via matrix multiplication $T'_j=\sum_i L_{j,i}T_i$. A \emph{tensor product} multiplies two arrays on independent indices, grouping indices at each site. For a nonempty set of sites $A$, the \emph{diagonal tensor} $\Delta_A(q)$ has one index in $[q]$ at each site of $A$, taking value~$1$ when all indices agree and $0$ otherwise; for two sites $\{u,v\}$, $\Delta_{\{u,v\}}(q)$ represents a wire of alphabet size~$q$.

We use the price rules of~\cite[Section~2.1 and Lemma~2.1]{Prices}, dividing prices by $\ln 2$ to express them in bits. A \emph{spectral placement} embeds sites in a metric space $(X,d)$ equipped with compatible prices $\cost(\cdot)$ on tensors. For any nonempty set of sites $A$, write $\delta(A)=\cost(\Delta_A(2))$ for its \emph{diagonal rate}.
\begin{enumerate}
\item \textbf{Monotonicity and additivity.} Local linear maps cannot increase price, and tensor products add prices: $\cost(T_1\otimes T_2)=\cost(T_1)+\cost(T_2)$. Any nonzero tensor supported at a single site has price~$0$; set $\cost(0)=-\infty$.
\item \textbf{Diagonals and wires.} $\cost(\Delta_A(q))=\delta(A)\log q$, with $\delta(\{z\})=0$ and $\delta(\{u,v\})=d(u,v)$. Adding $1$-dimensional indices does not change price, and discarding sites from a diagonal cannot increase its price.
\item \textbf{Sum bound.} For any $J$ tensors of the same format supported on $A$,
\begin{equation}\label{eq:sum}
 \cost\!\Big(\sum_{j=1}^J T_j\Big)
 \le \max_{j}\cost(T_j)+\delta(A)\log J.
\end{equation}
\end{enumerate}

\para{Charging a network}
From Rules~1 and~2, any tensor network with edges $e=uv$ of alphabet sizes $Q_e$ computes a tensor of price at most
\begin{equation}\label{eq:budget}
 \sum_{e=uv} d(u,v)\log Q_e.
\end{equation}
When both ends of a wire share a site, the local maps $e_j\mapsto e_j\otimes e_j$ and $e_j\otimes e_l\mapsto\ind[j=l]e_j$ identify its equality tensor with the singleton diagonal at no cost. Start with the tensor product of all wire diagonals $\Delta_{\{u,v\}}(Q_e)$, whose price is \eqref{eq:budget}. Each vertex table (even for an arbitrary nonlinear function $y=g(x)$) acts as a local linear map $\ind[y=g(x)]$ on the tuple of indices at that site, summing out the internal wires and leaving the external indices. By Rule~1, these local maps never increase price.

\para{Copying a common label}
We say a tensor $F$ \emph{carries a common $q$-valued label} on a nonempty set of sites $A$ if designated $[q]$-valued indices at every site in $A$ are equal on every nonzero entry of $F$.

\begin{fact}[Copying a common label {\cite[Proposition~5.2]{Copy}}]\label{fact:copy}
If $F$ carries a common $q$-valued label on a nonempty set of sites $A$, then appending a copy of that label at site $z$ produces a tensor $F'$ with
\[
 \cost(F')\le\cost(F)+\big(\delta(A\cup\{z\})-\delta(A)\big)\log q.
\]
\end{fact}
When $z\in A$ the copy is local (zero added cost). Crucially, Fact~\ref{fact:copy} charges only the \emph{increment} $\delta(A\cup\{z\})-\delta(A)$, which will cancel cleanly in \cref{sec:errors} (paying for a separate wire to $z$ would lose the bound).

\subsection{The Geometric Input}\label{sec:geom}

Impagliazzo and Paturi~\cite{IP} formulated ETH for the decision problem. We use the variable-count version of the weak counting hypothesis~\cite[Section~2]{WeakCount}, with the running-time convention of Dong and Fan~\cite[equation~(1.2)]{DF}.

\begin{definition}[Variable-count \W]\label{def:weak-eth}
For every fixed $0<\eta<1$, no deterministic algorithm counts the satisfying assignments of a 3-CNF formula of length $s$ on $v$ variables in time $2^{O(v^{1-\eta})}\operatorname{poly}(s)$.
\end{definition}

For a distribution $\mu$ on ordered pairs of vertices $(X,Y)$, let $\ent_\mu(Y\mid X)$ denote the conditional Shannon entropy in bits and $\mathcal E_\mu(d)=\E_{(x,y)\sim\mu}[d(x,y)^2]$ the mean squared distance. The following fact packages all external spectral-geometry inputs and makes the dependence on graph degree explicit.

\begin{fact}[Spectral placements]\label{fact:geom}
Assume \W. There exists a class of placements on finite vertex sets, equipped with the price rules of \cref{sec:rules}, such that:
\begin{enumerate}
\item \textbf{Convex closure:} Squared distance tables are closed under positive scaling and finite convex combinations.
\item \textbf{Entropy--energy inequality:} There is an absolute constant $C$ such that for every $B\ge0$, symmetric pair law $\alpha$, and pair law $\mu$, the bound $\mathcal E_\mu(d)\le B\,\mathcal E_\alpha(d)$ for every placement in the class implies
\begin{equation}\label{eq:entropy}
 \ent_\mu(Y\mid X)\le C(1+B)\big(1+\ent_\alpha(Y\mid X)\big).
\end{equation}
\item \textbf{Diagonal rate in a ball:} For any chosen placement, compatible prices can be chosen so that every set $A$ of at most $m$ sites contained in a ball of radius $r$ satisfies $\delta(A)\le C'r\sqrt{\log(2m)}$.
\end{enumerate}
\end{fact}

\begin{proof}[Derivation from the cited results]
A class of metric spaces admits \emph{ports} if some family of regular multigraphs of fixed positive degree and unbounded order satisfies
\[
 \E_{x,y\text{ uniform, independent}}\big[d(x,y)^2\big]
 \le C_0\,\E_{(x,y)\text{ uniform oriented edge}}\big[d(x,y)^2\big]
\]
for every placement in every space of the class. Dong and Fan~\cite[Proposition~2.2]{DF} show that \W{} rules out ports in characteristic zero (this is our only use of the complexity assumption). Applying the product theorem~\cite[Theorem~6.1 and Section~2]{Prices} to the class of Hadamard ($\operatorname{CAT}(0)$) spaces admitting complex spectral prices yields a port-free subclass closed under rescaling, finite Euclidean products, closed convex subspaces, and pointed ultralimits.

Taking all finite placements in this subclass (note that \cref{lem:network} produces a single finite graph $G$, so this geometric input applies regardless of algorithm uniformity):
\begin{itemize}
\item \emph{Property~1:} For $0<t<1$, the Euclidean product of placements scaled by $\sqrt{t}$ and $\sqrt{1-t}$ realizes the convex combination of their squared distance tables. At either endpoint use the corresponding original placement.
\item \emph{Property~2:} The pair-law bound~\cite[Corollary~5.2]{Prices} gives \eqref{eq:entropy} directly for any symmetric $\alpha$, including graphs of unbounded degree.
\item \emph{Property~3:} By~\cite[Section~2.3]{Prices}, the subclass contains a Hilbert space $\ell_2$ (a nontrivial segment exists since a class of points admits ports; rescaled segments give a line in the limit, and products, limits, and closed convex restriction yield $\ell_2$). Because the subclass is closed under finite Euclidean products, $Y\times\ell_2$ remains in the subclass; embedding any placement in $Y$ at Hilbert coordinate~$0$ inside $Y\times\ell_2$ preserves all distances and yields $\delta(A)\le C'r\sqrt{\log(2m)}$ by~\cite[Lemma~2.2]{Prices}. \qedhere
\end{itemize}
\end{proof}

\subsection{Finding Many Far Pairs}\label{sec:placement}

We now adapt Dong and Fan's simultaneous placement argument~\cite[Lemma~2.3]{DF} to our network $G$. Rather than tracking distance ranks at each vertex, we test all dense sets of input--output pairs directly via minimax.

\begin{lemma}\label{lem:geom}
Assume \W. Let $G$ be as in \cref{lem:network} with $E$ edges, and let $\mathcal P$ contain at least $N!/2$ permutations. Whenever $R$ exceeds an absolute constant (depending only on the degree constant of $G$), there exist a placement, a permutation $\pi\in\mathcal P$, and a subset $I\subseteq[N]$ of size $|I|\ge N/2$ such that
\[
 \sum_{e=uv} d(u,v)=O(E),\qquad
 d(u_i,v_{\pi(i)})\ge c\sqrt R\quad (i\in I),\qquad
 \delta\big(\{u_i,v_{\pi(i)}:i\in I\}\big)=O(k)
\]
for an absolute constant $c>0$.
\end{lemma}
\begin{proof}
\emph{1. Defining the edge-and-hub law $\alpha$.} Fix an arbitrary hub vertex $o$ of $G$, and set $\rho=1/(4k)$. Define a symmetric pair law $\alpha$ as follows: with probability $1-\rho$, draw a uniform edge of $G$ (counting multiplicities) and orient it uniformly; with probability $\rho$, draw a uniform terminal, pair it with $o$, and orient the pair uniformly. (The rare hub component will control the radius of the terminals and hence their diagonal rate.)

Revealing which component was chosen takes at most $1$ bit. Given $X$, the first component has at most $C_1 S$ possible neighbors (by \cref{lem:network}), and the second has at most $2N+1$ possible destinations. Hence
\[
 \ent_\alpha(Y\mid X)\le 1+\log(C_1 S)+\rho\log(2N+1)=O(\ell).
\]

\emph{2. Separating every mixture of dense terminal sets.} Let $\mathcal B$ be the family of all subsets $B\subseteq[N]\times[N]$ of size $|B|\ge N^2/32$, and let $\mu_B$ be uniform on the ordered terminal pairs $\{(u_i,v_j):(i,j)\in B\}$. For any convex mixture $\mu$ of the laws $\{\mu_B\}_{B\in\mathcal B}$, every atom has probability at most $32/N^2$, so
\[
 \ent_\mu(Y\mid X)=\ent_\mu(X,Y)-\ent_\mu(X)\ge \log(N^2/32)-\log N=\log N-5.
\]
Choose a small constant $a>0$ so that for all sufficiently large $R$, the right-hand side of \eqref{eq:entropy} with $B=aR$ is strictly less than $\log N-5$ (since $\ell R=\ell+\log N$). Then by Fact~\ref{fact:geom}(2), every mixture $\mu$ admits a placement with $\mathcal E_\mu(d)>aR\,\mathcal E_\alpha(d)$. Because $G$ is connected, $\mathcal E_\alpha(d)=0$ would force $\mathcal E_\mu(d)=0$; we may therefore rescale each placement so that $\mathcal E_\alpha(d)=1$ and $\mathcal E_\mu(d)>aR$.

\emph{3. Simultaneous placement via minimax.} For each mixture $\mu$, the strict inequality $\mathcal E_\mu(d)>aR$ persists on an open neighborhood of $\mu$ in the probability simplex over $\mathcal B$. By compactness of the simplex, finitely many normalized placements cover it. Consider the finite two-player zero-sum game whose rows are these placements, whose columns are $B\in\mathcal B$, and whose payoff is $\mathcal E_{\mu_B}(d)$. Since every mixed column strategy has a row response of value at least $aR$, von Neumann's minimax theorem~\cite{VN} yields a single mixture of placements achieving $\mathcal E_{\mu_B}(d)\ge aR$ for \emph{every} $B\in\mathcal B$ simultaneously. By Fact~\ref{fact:geom}(1), this convex combination of squared distance tables is realized by a single placement with $\mathcal E_\alpha(d)=1$.

\emph{4. Extracting $\pi$ and bounding wire length and diagonal rate.} In this placement, fewer than $N^2/32$ terminal pairs $(u_i,v_j)$ can have $d(u_i,v_j)<\sqrt{aR}$, since otherwise their set $B$ would violate $\mathcal E_{\mu_B}(d)\ge aR$. A uniform permutation has fewer than $N/32$ such short pairs in expectation; since $|\mathcal P|\ge N!/2$, some $\pi\in\mathcal P$ has at most $N/16$ short pairs.

Finally, $\mathcal E_\alpha(d)=1$ gives two bounds:
\begin{itemize}
\item From the edge component, $\sum_{e=uv} d(u,v)^2\le E/(1-\rho)=O(E)$, so Cauchy--Schwarz gives $\sum_{e=uv} d(u,v)=O(E)$.
\item From the hub component, the average squared distance from a terminal to $o$ is at most $1/\rho=4k$. By Markov's inequality, at most $2N/64$ terminals lie outside the ball of radius $16\sqrt k$ around $o$.
\end{itemize}
Delete from $\pi$ all short pairs (at most $N/16$) and all pairs incident to exceptional terminals (at most $2N/64$ per side). At least $N/2$ pairs $I\subseteq[N]$ remain, each with $d(u_i,v_{\pi(i)})\ge \sqrt{aR}$, and all $2|I|\le 2N$ retained terminals lie inside a ball of radius $16\sqrt k$. By Fact~\ref{fact:geom}(3), their diagonal rate is $O(\sqrt k\sqrt{\log(4N)})=O(k)$.
\end{proof}

\section{A Trace with Incorrect Outputs}\label{sec:errors}

Combining \cref{lem:network,lem:geom} leaves a concrete finite question: we have a partial function on $n$ word pairs that agrees with the identity on a tiny $2^{-h}$ fraction of inputs, while possibly outputting wrong values on the rest. How large must the price of its indicator tensor be?

For notational convenience, we renumber each retained output index by its matched input (each index stays at its original site). Let $a_i,b_i$ be the sites of pair~$i$, let $d_i=d(a_i,b_i)$, and let $D=\delta(\{a_i,b_i:i\in[n]\})$ be the diagonal rate of the sites occupied by all $2n$ terminals. We lower-bound $\cost(F)$ in three finite steps, using only counting and the price rules of \cref{sec:rules}, and then assemble the proof of \cref{thm:main} in \cref{sec:finish}:
\begin{enumerate}
\item restrict each coordinate to a random sub-alphabet to eliminate inputs with many errors (\cref{lem:restrict});
\item cancel all remaining errors by inclusion--exclusion (\cref{lem:filter}); and
\item cover the full identity tensor using XOR translates of the surviving correct inputs, resolving overlaps via label copying (\cref{lem:cover}).
\end{enumerate}

\subsection{Reducing the Number of Errors}

When we restrict both endpoints of coordinate~$i$ to the same random subset $A_i\subseteq[Q]$ of size $q=pQ$, a correct coordinate ($x_i=y_i$) survives with probability~$p$, whereas a mismatched coordinate ($x_i\ne y_i$) must retain two distinct elements and survives with probability at most~$p^2$. Under the hypotheses below, some restriction removes every pair with more than $\lfloor n/2\rfloor$ mismatches while retaining at least half the guaranteed correct density.

\begin{lemma}[Restriction of a partial function]\label{lem:restrict}
Let $Q=2^w$ with $w\ge8$, $b=\lfloor w/4\rfloor$, and $q=2^b$. Let $f:[Q]^n\rightharpoonup[Q]^n$ be a partial function with $f(x)=x$ on at least a $2^{-h}$ fraction of $[Q]^n$. If
\[
 h+1\le nw/8,
\]
then there exist subsets $A_i\subseteq[Q]$ of size $q$ such that, upon restricting both input and output to $\prod_{i\in[n]} A_i$,
\begin{enumerate}
\item the correct inputs have density at least $2^{-h-1}$ in $\prod_{i\in[n]} A_i$, and
\item every surviving input--output pair $(x,f(x))$ differs in at most $\lfloor n/2\rfloor$ coordinates.
\end{enumerate}
\end{lemma}
\begin{proof}
Sample $A_0,\ldots,A_{n-1}\subseteq[Q]$ independently and uniformly among all $q$-element subsets. Set $p=q/Q$ and $t=\lfloor n/2\rfloor$. Every correct pair $(x,x)$ survives with probability $p^n$. For any mismatched coordinate $x_i\ne y_i$, the probability that both $x_i$ and $y_i$ land in $A_i$ is
\[
 \frac{q}{Q}\cdot\frac{q-1}{Q-1}\le p^2,
\]
so a pair with $j$ mismatches survives with probability at most $p^{n+j}$.

Let $Z$ be the fraction of surviving correct pairs (divided by $q^n$), and let $B$ be the number of surviving pairs with more than $t$ mismatches. Because $f$ is a partial function, there are at most $Q^n$ pairs $(x,f(x))$ in total. Therefore
\[
 \E[Z]\ge 2^{-h},
 \qquad
 \E[B]\le Q^n p^{n+t+1}
       = 2^{bn-(w-b)(t+1)}
       < 2^{-nw/8},
\]
where the strict inequality uses $b\le w/4$ and $t+1>n/2$. Since $h+1\le nw/8$, we get $\E[Z-B]>2^{-h-1}$. Fix an outcome achieving $Z-B>2^{-h-1}$. Because $Z\le 1$ and $B$ is a nonnegative integer, we must have $B=0$ and $Z>2^{-h-1}$, establishing both claims.
\end{proof}

Notice why $f$ being a \emph{partial function} is crucial: a general relation could have $Q^{2n}$ entries, defeating the union bound on $\E[B]$. Fixing the coins in \cref{lem:trace} and enforcing deterministic local transitions in \cref{lem:network} ensure at most $Q^n$ pairs.

\subsection{Testing the Remaining Pairs}

Once every surviving error has at most $t=\lfloor n/2\rfloor$ mismatches, we can isolate the diagonal (correct) part of the tensor by inclusion--exclusion over subsets of size at most~$t$.

\begin{lemma}[Finite inclusion--exclusion]\label{lem:filter}
Let $F(x,y)$ be a nonzero tensor on $n$ pairs of $q$-valued indices such that every nonzero entry has at most $t$ mismatches. Write $F_{\rm eq}(x,y)=F(x,y)\ind[x=y]$. Then
\[
 \cost(F_{\rm eq})\le \cost(F)
  +(\log q)\max_{|J|\le t}\sum_{i\in J} d_i
  +nD.
\]
\end{lemma}
\begin{proof}
For each subset $J\subseteq[n]$, define
\[
 F_J(x,y)=F(x,y)\prod_{i\in J}\ind[x_i\ne y_i].
\]
Testing $x_i\ne y_i$ costs at most $d_i\log q$: add an auxiliary $q$-valued wire $\Delta_{\{a_i,b_i\}}(q)$ between $a_i$ and $b_i$, enforce locally that its value equals $x_i$ at $a_i$ and differs from $y_i$ at $b_i$, and sum out the wire while keeping $(x_i,y_i)$. Using independent auxiliary wires for all $i\in J$ gives $\cost(F_J)\le \cost(F)+(\log q)\sum_{i\in J}d_i$.

Because every nonzero entry of $F$ has mismatch set $M=\{i:x_i\ne y_i\}$ of size $|M|\le t$, we have the exact entrywise identity
\[
 F_{\rm eq}=\sum_{\substack{J\subseteq[n]\\|J|\le t}}(-1)^{|J|}F_J.
\]
Indeed, at any nonzero entry the coefficient of $F(x,y)$ is $\sum_{J\subseteq M}(-1)^{|J|}$, which equals~$1$ if $M=\varnothing$ and~$0$ otherwise. The sum has at most $2^n$ terms; absorbing each sign into a local map and applying the sum bound~\eqref{eq:sum} completes the proof.
\end{proof}

\subsection{Paying for the Missing Inputs}

Let $A=\{a_i,b_i:i\in[n]\}$ be the sites occupied by the $2n$ terminals. Within each pair at a common site we identify the two equal indices with a single index as in \cref{sec:rules}. For a nonempty subset $U\subseteq[q]^n$, define the restricted identity tensor
\[
 M_U=\sum_{x\in U}\bigotimes_{i\in[n]}
       \big(e_{x_i}^{a_i}\otimes e_{x_i}^{b_i}\big),
\]
where $e_j$ denotes the $j$th standard basis vector. For the full domain $U=[q]^n$, additivity gives $\cost(M_{[q]^n})=(\log q)\sum_i d_i$. The next lemma shows that a sparse subset $U$ of density $2^{-g}$ loses at most $O(D(g+\log(bn)))$ in price.

\begin{lemma}[Covering a partial matching]\label{lem:cover}
Suppose $q=2^b$ with $b\ge 1$, and $|U|/q^n\ge 2^{-g}$ for a nonnegative integer $g$. Then
\[
 \cost(M_U)\ge b\sum_{i\in[n]} d_i - D\big(g+\log(bn+1)\big).
\]
\end{lemma}
\begin{proof}
\emph{Step 1: Covering $[q]^n$ by XOR translates.} Identify $[q]$ with $\bits^b$, and sample $J=2^g(bn+1)$ independent uniform translates $U\oplus s^{(1)},\ldots,U\oplus s^{(J)}$ under coordinatewise XOR. The expected number of uncovered points in $\bits^{bn}$ is at most
\[
 2^{bn}(1-2^{-g})^J \le 2^{bn}e^{-(bn+1)}<1,
\]
so some choice of shifts $s^{(1)},\ldots,s^{(J)}$ covers all of $[q]^n$. Translating $M_U$ by $s^{(j)}$ acts separately on each coordinate and is therefore a local map. However, simply summing the translates would overcount points covered more than once.

\emph{Step 2: Resolving overlaps via label copying.} Pick $z\in A$ and write $P_i=\{a_i,b_i\}$ and $P_i^+=P_i\cup\{z\}$. For each $i$ with $z\notin P_i$, apply Fact~\ref{fact:copy} to copy $x_i$ to $z$. If $z\in P_i$, use the existing index there, so $\delta(P_i^+)-d_i=0$. The resulting tensor $M_U^+$ satisfies
\begin{equation}\label{eq:copy}
 \cost(M_U^+)\le \cost(M_U)+b\sum_{i\in[n]}\big(\delta(P_i^+)-d_i\big).
\end{equation}
Now the entire tuple $x\in[q]^n$ is visible locally at site~$z$. For each translate~$j\in\{1,\ldots,J\}$, apply the local shift $s^{(j)}$ to $M_U^+$ (including the indices at $z$) and apply a diagonal local linear map at~$z$ that retains a tuple $x$ if and only if $j$ is the \emph{first} translate covering $x$. Summing these $J$ tensors produces the full identity tensor with all labels copied to~$z$, which is simply $\bigotimes_{i\in[n]}\Delta_{P_i^+}(q)$ and has exact price $b\sum_i \delta(P_i^+)$. Applying the sum bound~\eqref{eq:sum} yields
\[
 b\sum_{i\in[n]}\delta(P_i^+)\le \cost(M_U^+)+D\log J.
\]
Substituting \eqref{eq:copy} cancels the terms $b\sum_i\delta(P_i^+)$ on both sides, leaving the desired bound.
\end{proof}

\subsection{Completing the Lower Bound}\label{sec:finish}

We now combine \cref{lem:trace,lem:network,lem:geom,lem:restrict,lem:filter,lem:cover} to prove the conditional lower bound in \cref{thm:main}. Notably, the proof only requires $w=\Omega(k^2)=\Omega(\log^2 N)$.

\begin{proof}[Proof of the lower bound in \cref{thm:main}]
\emph{1. Trivial bound and reduction to far pairs.} Any correct permutation algorithm must change all $N$ output cells on some valid input (e.g., a cyclic shift of distinct payloads in place, or payloads differing from initial contents for separate output arrays), so $T\ge N$. This already proves the claim when $R=O(1)$. For sufficiently large $R$, we may assume $T\le N\sqrt R$ (otherwise we are done).

Apply \cref{lem:trace,lem:network,lem:geom} to obtain a trace $\tau$, a permutation $\pi\in\mathcal P$, a random tape $r_\pi$, a network $G$ with $E=O(T+N)$ edges, a placement, and a set $I\subseteq[N]$ of $n=|I|\ge N/2$ far pairs. Averaging the fraction of correct inputs over the payloads of the omitted pairs $[N]\setminus I$ fixes those inputs (and their matched outputs) locally while preserving a correct-input fraction of at least $2^{-h}$ on the $n$ retained pairs. Relabeling the retained output indices by their matched inputs gives the indicator tensor $F$ of a partial function on $[2^w]^n$ satisfying
\[
 \cost(F)\le O\big(w(T+N)\big),\qquad
 d_i\ge c\sqrt R\quad (i\in[n]),\qquad
 D=O(k),
\]
where the first bound combines \eqref{eq:budget} and \cref{lem:geom}.

\emph{2. Restriction, filtering, and covering.} Because $h=O((T+N)k)$, $R=O(k)$, $T\le N\sqrt R$, and $w=\Omega(k^2)$, we have $(h+1)/(nw)=O(1/\sqrt k)$, so $h+1\le nw/8$ for all sufficiently large $N$. Apply \cref{lem:restrict} and locally rename each restricted alphabet $A_i$ to $[2^b]$ with $b=\lfloor w/4\rfloor$ (using the same renaming at both endpoints of pair~$i$). The resulting tensor $F'$ satisfies $\cost(F')\le\cost(F)$, has at most $\lfloor n/2\rfloor$ mismatches on every nonzero entry, and has diagonal part $F'_{\rm eq}=M_U$ for a set $U$ of density at least $2^{-h-1}$.

Let $J\subseteq[n]$ maximize $\sum_{i\in J} d_i$ subject to $|J|\le\lfloor n/2\rfloor$. Combining \cref{lem:cover} (with $g=h+1$) and \cref{lem:filter} gives
\begin{align*}
 b\sum_{i\in[n]} d_i - D\big(h+1+\log(bn+1)\big)
 &\le \cost(M_U)\\
 &\le \cost(F) + b\sum_{i\in J} d_i + nD.
\end{align*}

\emph{3. Collecting the bounds.} Subtracting $b\sum_{i\in J} d_i$ from both sides leaves at least $\lceil n/2\rceil\ge N/4$ pairs, each of distance $d_i\ge c\sqrt R$, with $b\ge w/8$. Rearranging yields
\[
 \Omega(wN\sqrt R)
 \le O\big(w(T+N)\big) + O\big(k(h+n+1+\log(bn+1))\big).
\]
Using $h=O((T+N)k)$, $k^2=O(w)$, $\log w\le w$, and $k\le N$, the second term is $O((T+N)k^2+k\log w)=O(w(T+N))$ (note that no upper bound on $w$ is needed; when $w=c_0\log^2 N$, the implicit constant in the final lower bound depends on $c_0$). Since $T\ge N$, dividing by $w$ gives $T=\Omega(N\sqrt R)$. Finally, the reduction from permutation to stable sorting extends the same lower bound to stable sorting.
\end{proof}

\section{Sub-\texorpdfstring{$N\log N$}{N log N} Uniform Word-RAM Time}\label{sec:wordram}

This self-contained section proves \cref{thm:wordram} and \cref{cor:offline-oram}, establishing that a uniform deterministic client charging \emph{all} local operations and circuit generation still breaks the $N\log N$ barrier across all word sizes $w\ge k=\lceil\log_2 N\rceil$. Throughout this section, fix $0<\eps<1/2$ and set $\alpha=1/2-\eps$.

\para{Uniform Word-RAM model}
We work on a standard uniform deterministic Word-RAM with word size $w\ge k=\lceil\log_2 N\rceil$, $O(1)$ private words, and $O(N)$ server words. We charge unit time for every server read or write, bitwise Boolean operation, shift, addition, subtraction, and public loop-control step, \emph{including} all preprocessing and circuit generation from the public parameters $(N,w,\text{key length})$. We do \emph{not} use multiplication, secret-address table lookups, or unit-cost bit permutations. Input and output tags occupy $O(1)$ additional server words per record. To allow a $k$-bit index even at $w=k$, server memory is organized into a constant number of banks of $N$ cells (equivalently, addresses use $k+O(1)$ bits). As in \cref{def:priv}, the observer sees only addresses and operation types while cell contents are hidden, and no cryptographic assumption is used.

\para{Circuit input}
Our construction imports Tal's polynomially constructible stable sorting circuits~\cite{Tal} and simulates them in bit-parallel fashion following Boyle and Naor~\cite[Proposition~3.5]{BN}.

\begin{fact}[Tal {\cite[Theorem~1.3, Proposition~6.4, and p.~24]{Tal}}]\label{fact:tal}
Fix $0<\eps<1/2$ and set $\alpha=1/2-\eps$. For every power of two $n\ge 2$ and every integer $\beta\ge\log n$, there is a bounded-fan-in Boolean circuit that stably sorts $n$ items of $\beta$ bits with respect to a contiguous $\log n$-bit key field and has size
\[
 G(n,\beta)=O_\eps\!\left(\frac{n\beta\log n}{L_3(\min\{n,\beta\})^\alpha}\right).
\]
Moreover, a deterministic algorithm constructs the circuit, and converts it into an ordered fan-in-$2$ gate list specifying each gate's operation type, operand wire indices, input wire positions, and output wire indices, in time $O((n\beta)^C)$ for a fixed constant $C=C(\eps)\ge 1$.
\end{fact}

Notice how the width dependence in Fact~\ref{fact:tal} arises: the basic bound of~\cite[Theorem~1.3]{Tal} with $L_4(n)$ in the denominator already suffices for logarithmic and fixed polylogarithmic word sizes. The stronger width dependence $L_3(\min\{n,\beta\})^\alpha$ uses the discussion following~\cite[Proposition~6.4]{Tal} (p.~24), where the larger routing digit has width $\Theta(L_3(\min\{n,\beta\}))$. In that construction the rank computation retains its $O_\eps(n(\log n)^2/L_4(n)^\alpha)$ gate cost, which is absorbed into $G(n,\beta)$ because $x/L_3(x)^\alpha$ is eventually increasing and $\beta\ge\log n$ (so $\log n / L_4(n)^\alpha = \log n / L_3(\log n)^\alpha = O(\beta / L_3(\min\{n,\beta\})^\alpha)$). Because we fix the key-field width at exactly $\log n$ throughout, the polynomial degree $C=C(\eps)$ is fixed before choosing our Columnsort recursion depth.

\subsection{Amortizing the Compiler via Constant-Depth Columnsort}\label{sec:wordram-compile}

We use constant-depth Columnsort (\cref{lem:column}) to generate many independent sorting subproblems of the \emph{exact same} height $n=N^{\delta+o(1)}$, small enough that compiling the circuit once takes $o(N)$ total Word-RAM time.

\para{Parameter choices}
Let $C=C(\eps)\ge 1$ be the generator degree from Fact~\ref{fact:tal}, and fix a positive integer $D=D(\eps)$ such that
\[
 C\cdot\left(\frac{3}{4}\right)^D < \frac{1}{3}.
\]
Set $\delta=(3/4)^D>0$, and define the batch width
\[
 B = 2^{\lfloor\log_2\min\{w,\,2^{\lfloor\sqrt k\rfloor}\}\rfloor}.
\]
Because $w\ge k$ and $2^{\lfloor\sqrt k\rfloor}\ge k$ for all sufficiently large $N$, we have $B=\Omega(k)$ and $B\le 2^{\sqrt k}=N^{o(1)}$ (and $B$ is a power of two with $2\le B\le w$).

\begin{lemma}[Public Columnsort schedule and batching]\label{lem:wordram-schedule}
For fixed $D\ge 1$ and all sufficiently large $N$, applying $D$ levels of \cref{lem:column} reduces stable sorting of $N$ records to sorting $O_D(N/(nB))$ batches of $B$ independent columns, each of identical power-of-two height $n$ satisfying
\[
 \log n = \left(\frac{3}{4}\right)^D k + O(1),
 \qquad\text{so}\qquad n = \Theta(N^\delta).
\]
Executed depth-first on a Word-RAM, all outer permutations, padding, and recursion control run in $O_D(N)$ time using a fixed public schedule, $O(1)$ private words, and $O(N)$ server words, using only shifts, masks, and additions for index arithmetic.
\end{lemma}
\begin{proof}
At any recursive node of size $m\ge 2$, choose $s=2^{\lceil(\log_2 m)/4\rceil}\ge 2$ and $r=s^3$, and pad to $s^4=rs<16m$ positions with high sentinel keys. Since $r=s^3$ is even, divisible by $s$, and satisfies $r\ge 2s^2$, \cref{lem:column} applies and reduces sorting the $rs$ positions to four rounds of sorting $s$ (or $s+1$ in Step~4) disjoint columns of height~$r$, interleaved with the public permutations
\[
 j\longmapsto (j\bmod s)r + \lfloor j/s\rfloor,
 \qquad
 j'\longmapsto (j'\bmod r)s + \lfloor j'/r\rfloor,
\]
and a shift by $r/2$. Padded indices use $k+O(1)$ bits. Compute them in $O(1)$ words using masks, shifts and additions with carry, then select the bank by a bounded number of public subtractions of $N$. Since $r,s$ are powers of two, scattering into a fresh array takes $O(rs)=O(m)$ Word-RAM time. Sentinels at each deeper level are chosen strictly outside the parent's range, adding $O(1)$ reserved tag bits per level ($O_D(1)$ bits in total).

\emph{Identical leaf heights and batching.} At every depth, the child height $r=s^3$ is determined solely by the parent height $m$, including in Step~4 (which sorts $s+1$ columns of the same height~$r$). Since $\log r=3\lceil(\log m)/4\rceil\in[\frac34\log m,\frac34\log m+3)$, iterating $D$ times from $m_0=N$ yields a common power-of-two leaf height $n$ with $(3/4)^D\log N\le \log n<(3/4)^D\log N+12$, so $\log n=(3/4)^D k+O(1)$ and $n=\Theta(N^\delta)$. Across four rounds, total child volume is $(4s+1)r=O(m)$, so across fixed depth $D$ the total record volume over all leaves is $O_D(N)$.

At any node one level above the leaves (depth $D-1$), the child columns have height $r=n$ and there are $s=n^{1/3}=\Theta(N^{\delta/3})$ columns (or $s+1$ in Step~4). Since $B\le 2^{\sqrt k}=N^{o(1)}$, we have $s\ge B$ for all sufficiently large $N$. Partition each round's columns into consecutive batches of $B$, padding the last batch with fewer than $B$ independent dummy columns. This adds fewer than $B\le s$ dummy columns per round, less than doubling the volume, and dummies occupy unused columns that cannot affect real outputs.

\emph{Space.} Execute the recursion depth-first, reusing one scratch array per active level. At level $j\in\{0,\ldots,D-1\}$, the active node has size $m_j=O(N^{(3/4)^j})$, so the sum of active arrays across all $D$ levels is $O(N)+O(N^{3/4})+\cdots=O(N)$ server words (with constant independent of $D$). One active batch of $nB$ records occupies $O(nB)=o(N)$ server words. The recursion stack has fixed depth $D$ and purely public control; keeping its $O(D)$ loop indices in a fixed server scratch region keeps private memory at an absolute $O(1)$ words.
\end{proof}

\para{One-time compilation}
In \cref{sec:wordram-pack}, each item presented to the Boolean circuit has width $\beta=\Theta_D(B)$. Because $n=\Theta(N^\delta)$ and $B=N^{o(1)}$, compiling the circuit of Fact~\ref{fact:tal} once before reading the input takes
\[
 O\big((n\beta)^C\big)=N^{C\delta+o(1)}=o(N)
\]
Word-RAM steps (since $C\delta<1/3$). A deterministic multi-tape generator is simulated directly using one server array per tape and $O(1)$ private head positions; every head position and gate index is $o(N)<2^k\le 2^w$, fitting in a single word. All accesses during compilation depend solely on the public parameters $(N,w,\text{key length})$. Both the compiled gate list and the reusable array of gate-value words occupy $o(N)$ server words.

\para{Remark (Choosing $D$ without knowing $C$)}
One can also select the recursion depth uniformly without knowing an explicit upper bound on $C$. Try depths $d=1,2,\ldots$ in order, simulating the generator and gate-list conversion for at most $\lceil\sqrt N\rceil$ steps per trial, and stop at the first depth $d^*$ that succeeds and satisfies $s\ge B$ at depth $d^*-1$. Because the fixed depth $D$ above satisfies $(n\beta)^C=N^{C\delta+o(1)}=o(\sqrt N)$ and $s\ge B$ for all sufficiently large $N$, the search halts at some $d^*\le D$ after $O_D(\sqrt N)=o(N)$ steps, and the resulting gate list has size at most $\lceil\sqrt N\rceil$. Bounded exceptional inputs where no depth succeeds before the height stops decreasing are handled by a fixed Batcher sorting network~\cite{Batcher} in $O_\eps(1)$ time.

\para{Handling $O(k)$-bit keys via fixed-width radix passes}
To avoid any assumption that the compiler degree $C$ is uniform over different key-length constants, append each record's $k$-bit original index as the least-significant tie-breaker and reserve $O_D(1)$ bits for Columnsort sentinels. Pad this $O_D(k)$-bit extended tag with leading zeros to a multiple of $\log n$ bits, splitting it into $t=O_D(1)$ digits of width $\log n$ (possible since $\log n=\Theta_D(k)$), and then pad to a multiple $K=O_D(B)$ of $B$ bits (using $B=\Omega(k)$). Sorting a batch stably by the full extended tag reduces to $t$ passes of the \emph{same} compiled sorting circuit (whose key field has fixed width $\log n$), from least to most significant digit. Each pass selects its active $\log n$-bit key field by a fixed public reordering of the circuit's input wire indices and undoes that reordering on output.

\subsection{Packing One Word per Boolean Wire}\label{sec:wordram-pack}

Let $h=\lfloor w/B\rfloor\ge 1$. A $w$-bit word contains $B$ contiguous fields of $h$ bits (bits $[ih,(i+1)h)$ for $0\le i<B$), plus $w-Bh<B$ unused high bits. For a batch of $B$ columns of height $n$, we pack each position $r\in[n]$ into $\beta=2B+K$ words (one word per Boolean wire), where bit $ih+t$ ($0\le i<B$, $0\le t<h$) belongs to column~$i$ and copy~$t$ (\cref{fig:wordram-packing}). All $h$ copies of column~$i$ share column~$i$'s extended tag, while carrying distinct bit-slices of column~$i$'s payload.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,inner sep=0pt,>={Stealth[length=4pt,width=4pt]},
    heading/.style={font=\sffamily\bfseries\small,text=link},
    sub/.style={font=\sffamily\scriptsize,text=black!65},
    celltxt/.style={font=\scriptsize}]
  \definecolor{col0}{RGB}{215,232,250}
  \definecolor{col1}{RGB}{205,237,227}
  \definecolor{unused}{RGB}{236,238,240}

  \node[heading] at (99,32) {One $w$-bit word per Boolean wire ($B$ fields of $h$ bits)};

  \draw[link!70,line width=.6pt] (1,11) -- (1,14) -- (77,14) -- (77,11);
  \node[sub,text=link] at (39,19) {Column $0$ ($h$ copies)};
  \draw[result!80,line width=.6pt] (79,11) -- (79,14) -- (155,14) -- (155,11);
  \node[sub,text=result] at (117,19) {Column $1$ ($h$ copies)};
  \node[sub] at (179,19) {$<B$ unused};

  \node[sub,anchor=east] at (-4,-8) {Key wire};
  \foreach \t in {0,1,2}{
    \fill[col0] (26*\t,0) rectangle (26*\t+25,-16);
    \node[celltxt] at (26*\t+12.5,-8) {$k_0$};
  }
  \foreach \t in {0,1,2}{
    \fill[col1] (78+26*\t,0) rectangle (78+26*\t+25,-16);
    \node[celltxt] at (78+26*\t+12.5,-8) {$k_1$};
  }
  \fill[unused] (158,0) rectangle (200,-16);
  \node[sub] at (179,-8) {ignored};

  \node[sub,text=link] at (78,-23.5) {key bit broadcast across $h$ lanes via $(z\ll h)-z$};

  \node[sub,anchor=east] at (-4,-39) {Payload wire $j$};
  \foreach \t in {0,1,2}{
    \fill[col0] (26*\t,-31) rectangle (26*\t+25,-47);
    \node[celltxt] at (26*\t+12.5,-39) {$p_{0,j}^{(\t)}$};
  }
  \foreach \t in {0,1,2}{
    \fill[col1] (78+26*\t,-31) rectangle (78+26*\t+25,-47);
    \node[celltxt] at (78+26*\t+12.5,-39) {$p_{1,j}^{(\t)}$};
  }
  \fill[unused] (158,-31) rectangle (200,-47);
  \node[sub] at (179,-39) {ignored};

  \foreach \t in {0,1,2}{
    \node[sub] at (26*\t+12.5,-54) {$t=\t$};
    \node[sub] at (78+26*\t+12.5,-54) {$t=\t$};
  }

  \draw[->,result,line width=1pt] (206,-23) -- (231,-23);
  \node[sub,text=result,align=center] at (218.5,-11) {bitwise\\[-1pt]gates};

  \fill[wash,rounded corners=3pt] (236,16) rectangle (402,-56);
  \node[heading,text=result] at (319,5) {Bit-parallel circuit execution};
  \node[font=\footnotesize,align=left,anchor=west] at (245,-12)
    {Bit lane $ih+t$ runs Tal's stable};
  \node[font=\footnotesize,align=left,anchor=west] at (245,-23)
    {sorter on column $i$, slice $t$.};
  \node[font=\footnotesize,align=left,anchor=west,text=link] at (245,-38)
    {Same keys $\Rightarrow$ identical order};
  \node[font=\footnotesize,align=left,anchor=west,text=link] at (245,-49)
    {across $t\in[h]$ $\Rightarrow$ intact payloads.};
\end{tikzpicture}
\caption{\textbf{Word-RAM packing for a batch of $B$ columns ($B=2$, $h=\lfloor w/B\rfloor=3$).} Each Boolean wire of the sorting circuit occupies one $w$-bit word divided into $B$ fields of $h$ bits. Broadcasting column~$i$'s key bits across all $h$ lanes of field~$i$ sorts all $h$ slices in lockstep at $O(1)$ operations per gate. For fixed $B$, the width $\beta=\Theta_D(B)$ is independent of $h$.}\label{fig:wordram-packing}
\end{figure}

\begin{lemma}[Word packing and unpacking]\label{lem:wordram-pack}
Let $B\ge 1$ be a power of two with $B\le w$, let $h=\lfloor w/B\rfloor$, and let $K$ be a positive multiple of $B$. Assume $n\ge1$ and $n(B+K)=O(N)$. Given a batch of $B$ columns of height $n$, where each record has a $w$-bit payload and a $K$-bit extended tag (stored in $O(K/w+1)$ words), one can encode all $n$ positions into $\beta=2B+K$ Boolean-wire words per position, and decode the output back to standard record layout, in $O\big(n(B+K)L_1(B)\big)$ Word-RAM time (plus $O(BL_1(B))$ one-time mask precomputation), using $O(1)$ private words, $O(n(B+K))$ server words, a fixed public schedule, and only reads, writes, bitwise operations, shifts, addition, and subtraction.
\end{lemma}
\begin{proof}
We process each position independently. For $B=1$, the two payload wires hold the payload and zero. Broadcast each tag bit $z$ as $0-z\bmod 2^w$ and recover it from the low bit. This takes $O(1+K)$ time per position, as $L_1(1)=1$. Henceforth assume $B\ge2$ and fix one position containing $B$ records.

\emph{1. Payloads via $B\times B$ field transposition.}
Because $h=\lfloor w/B\rfloor\ge 1$, we have $Bh\le w<B(h+1)=Bh+B\le 2Bh$. Split each column's $w$-bit payload into two $Bh$-bit parts: the low $Bh$ bits (taken directly without shifting if $Bh=w$, or masked by $(1\ll Bh)-1$ if $Bh<w$) and the high $w-Bh$ bits shifted right by $Bh$ into the low bits with zero padding (or set to $0$ if $Bh=w$, avoiding any shift by~$w$).

For each of the two parts, view the $B$ words $W_0,\ldots,W_{B-1}$ as a $B\times B$ matrix of $h$-bit fields, where field~$j$ of $W_i$ occupies bit positions $[jh,(j+1)h)$. Transpose this matrix in $\log_2 B$ butterfly passes: at step $d=1,2,4,\ldots,B/2$, pair row $i$ with row $i+d$ for every $i\in[B]$ whose bit corresponding to $d$ is~$0$, and replace $(x,y)=(W_i,W_{i+d})$ by
\[
 x'=(x\ \&\ L_d)\mid\big((y\ \&\ L_d)\ll dh\big),
 \qquad
 y'=\big((x\ \&\ H_d)\gg dh\big)\mid(y\ \&\ H_d),
\]
where $L_d$ masks all fields $j\in[B]$ whose bit for $d$ is~$0$ and $H_d=L_d\ll dh$ masks those whose bit for $d$ is~$1$. Every shift satisfies $dh\le Bh/2<w$. By induction on $d=2^0,2^1,\ldots,B/2$, pass $d=2^\ell$ swaps bit~$\ell$ of the row index with bit~$\ell$ of the field index; after all $\log_2 B$ passes, field~$i$ of output word~$j$ holds field~$j$ of original column~$i$. In particular, bit $ih+t$ of output word~$j$ is the $t$-th bit of field~$j$ from column~$i$. Thus the two parts supply $2B$ Boolean payload wires per position in $O(B\log B)$ time. Running the identical transpose procedure undoes the layout and recombines the two parts into each column's $w$-bit payload.

\emph{2. Extended tags via bit transposition and broadcast.}
Split each record's $K$-bit extended tag into $K/B$ chunks of $B$ bits, each placed in the low $B$ bits of a word (with high bits zero). For each chunk:
\begin{enumerate}
\item Run the $B\times B$ transpose above with field size $h'=1$ on the $B$ chunk words ($O(B\log B)$ time). Now output word~$j$ holds bit~$j$ of the chunk from column~$i$ at bit position~$i$ ($0\le i<B$).
\item Spread these $B$ consecutive bits to positions $0,h,2h,\ldots,(B-1)h$ in $\log_2 B$ steps (skip if $h=1$): for $d=B/2,B/4,\ldots,1$, maintain the invariant that the $B/(2d)$ groups of $2d$ bits are contiguous, with group~$g$ starting at bit position $2gdh$. Mask out the high half of every group (positions $[2gdh+d,\,2gdh+2d)$) and shift it left by $d(h-1)$ bits to $[(2g+1)dh,\,(2g+1)dh+d)$, leaving the low half in place. Because $d-1<dh$ for all $d,h\ge 1$, the shifted high halves stay disjoint from both their own low halves and the next group, and stay strictly below $Bh\le w$ with shift $d(h-1)<Bh\le w$. After $d=1$, bit~$i$ sits at position~$ih$, yielding $z=\sum_{i=0}^{B-1} b_i 2^{ih}$.
\item Broadcast each bit across its $h$-bit field. Since $h<w$, compute
\[
 (z\ll h)-z \pmod{2^w}
 \equiv \sum_{i=0}^{B-1} b_i\big(2^{(i+1)h}-2^{ih}\big)
 = \sum_{i=0}^{B-1} b_i\sum_{t=0}^{h-1} 2^{ih+t} \pmod{2^w}.
\]
Because the exact sum lies in $[0,2^{Bh}-1]\subseteq[0,2^w-1]$, it suffers no unintended wraparound even when $Bh=w$ (in which case the top shifted bit $2^{Bh}$ drops modulo $2^w$ and $-2^{(B-1)h}\pmod{2^w}$ supplies the top run of $h$ ones).
\end{enumerate}
To decode a tag wire, mask with $\sum_{i=0}^{B-1}2^{ih}$ to recover $z$, run Step~2 in reverse ($d=1,2,\ldots,B/2$, shifting high halves right by $d(h-1)$), and run the $1$-bit transpose back. Each chunk takes $O(B\log B)$ time, so all $K/B$ chunks take $O(K\log B)$ time per position.

\emph{3. Precomputing public masks.}
All transpose masks $L_d,H_d$ (for field widths $h$ and~$1$) and all spreading/decoding masks depend only on $(B,h)$ and are computed once before processing any batch in $O(B\log B)$ time using repeated shifts, bitwise OR, and addition (starting from $1$ and building each periodic pattern). Storing these $O(\log B)$ masks takes $O(\log B)=o(N)$ server words.

Summing over all $n$ positions gives $O(n(B+K)\log B)$ Word-RAM time, using $O(1)$ private words, fixed public addresses, and no multiplication or secret table lookups.
\end{proof}

\subsection{Bit-Parallel Circuit Simulation and Proof of \texorpdfstring{\cref{thm:wordram}}{Theorem~\ref{thm:wordram}}}\label{sec:wordram-proof}

We now assemble the compiler, Columnsort schedule, packing lemma, and topological interpreter to prove \cref{thm:wordram}.

\begin{proof}[Proof of \cref{thm:wordram}]
For bounded $N\le N_0(\eps)$ where the asymptotic inequalities $B\ge 2$, $\beta\ge\log n$, or $s\ge B$ fail, run a fixed Batcher sorting network~\cite{Batcher} in $O_\eps(1)$ Word-RAM time. Assume now $N>N_0(\eps)$.

\emph{1. Initialization and compilation.}
Allow space for each record's $k$-bit original index as a least-significant tie-breaker and reserve $O_D(1)$ sentinel tag bits (for permutation, use the destination $\pi(i)$ as the key and discard it at the end). Compute the public parameters $D$, $n$, $B$, $h=\lfloor w/B\rfloor$, $K=O_D(B)$, and $\beta=2B+K=\Theta_D(B)$. Since $B=\Omega(k)$ and $\log n=(3/4)^D k+O(1)\le k$, we have $\beta\ge\log n$ and $\beta=N^{o(1)}<n$.

Before reading any input records, compile the stable sorting circuit of Fact~\ref{fact:tal} on $n$ items of $\beta$ bits (with key field $\log n$) into a flat fan-in-$2$ gate list, and precompute the packing masks of \cref{lem:wordram-pack}. By \cref{sec:wordram-compile}, compilation takes $O((n\beta)^C)=o(N)$ time and $o(N)$ server words, and mask generation takes $O(B\log B)=o(N)$ time.

\emph{2. Executing a batch.}
Append the indices during the first input scan. Execute the $D$-level Columnsort schedule of \cref{lem:wordram-schedule}. On each leaf batch of $B$ columns of height~$n$:
\begin{enumerate}
\item Pack the $nB$ records into $n\beta$ Boolean-wire words via \cref{lem:wordram-pack} and place them into the input entries of the reusable server gate-value array ($O_D(nB\log B)$ time).
\item Run $t=O_D(1)$ stable radix passes, least-significant $\log n$-bit digit first. In each pass, remap the circuit's input wire indices publicly so the active digit occupies the designated $\log n$-bit key field, then scan the gate list in topological order: for each gate, fetch its two operand words from the gate-value array, apply the gate's bitwise Boolean operation across the entire $w$-bit word in $O(1)$ operations (ignoring the $w-Bh$ unused high bits, which cannot interfere across bit positions), and write the result to the output wire's slot. Undo the public wire remapping on the output wires before the next pass. Both remappings use public lists and a scratch array in $O(n\beta)$ time per pass.
\item Unpack the $n\beta$ output words back into $B$ sorted columns via \cref{lem:wordram-pack} ($O_D(nB\log B)$ time).
\end{enumerate}

\emph{3. Correctness: why the payload pieces stay together.}
Fix any column $i\in[B]$ and any copy $\tau\in[h]$. Because every Boolean gate acts bitwise, the values observed at bit position $ih+\tau$ across all wires execute the ordinary Boolean sorting circuit on the $n$ records of column~$i$, carrying each record's full extended tag together with the $\tau$-th bit-slice of its payload. In every radix pass, all $h$ copies $\tau\in[h]$ of column~$i$ have the exact same digit sequence; because the circuit sorts \emph{stably} by that digit, every copy $\tau\in[h]$ applies the exact same permutation to the $n$ items, even though the payload slices differ. By induction across the radix passes, after the final pass every copy $\tau\in[h]$ of column~$i$ is permuted into the exact stable sorted order of column~$i$. Unpacking therefore reassembles every $w$-bit payload at its correct sorted position without corruption. Correctness of the outer $D$-level Columnsort (\cref{lem:column}) then yields the stably sorted output on all $N$ records with zero error.

\emph{4. Running time, space, and obliviousness.}
Each batch of $nB$ records takes $O_D(nB\log B)$ time for packing/unpacking plus $t\cdot O(G(n,\beta))$ time for interpreting the $t=O_D(1)$ circuit passes. Since $\beta=\Theta_D(B)$ and $\beta<n$, Fact~\ref{fact:tal} gives
\[
 t\cdot G(n,\beta)
 = O_\eps\!\left(\frac{nB\log n}{L_3(B)^\alpha}\right)
\]
operations per batch. By \cref{lem:wordram-schedule}, there are $O_D(N/(nB))$ batches, outer Columnsort work costs $O_D(N)$, and one-time compilation and mask generation cost $o(N)$. Summing all contributions gives
\[
 T(N,w)
 = O_\eps\!\left(N + N\log B + \frac{N\log n}{L_3(B)^\alpha}\right)
 = O_\eps\!\left(N\log B + \frac{N\log N}{L_3(B)^\alpha}\right),
\]
using $\log n\le\log N$ and $D=D(\eps)$.

Finally, relate $L_3(B)$ to $L_3(\min\{w,N\})$ and verify that the last term dominates $N\log B$:
\begin{itemize}
\item If $w\le 2^{\lfloor\sqrt k\rfloor}$, then $w<2N$ and $B\in(w/2,w]$, so $L_3(B)=L_3(w)+O(1)=L_3(\min\{w,N\})+O(1)$.
\item If $w>2^{\lfloor\sqrt k\rfloor}$, then $B=2^{\lfloor\sqrt k\rfloor}$, so $L_1(B)=\lfloor\sqrt k\rfloor$, $L_2(B)=\frac12 L_2(N)+O(1)$, and $L_3(B)=L_3(N)+O(1)$. Since $\min\{w,N\}\in(2^{\lfloor\sqrt k\rfloor},N]$, we also have $L_3(\min\{w,N\})=L_3(N)+O(1)=L_3(B)+O(1)$.
\end{itemize}
In both cases $L_3(B)=\Theta(L_3(\min\{w,N\}))$. Moreover, $\log B\le\sqrt k=O(\sqrt{\log N})$, whereas $\log N/L_3(B)^\alpha=\omega(\sqrt{\log N})$, so the last term absorbs $N\log B$. Hence
\[
 T(N,w)=O_\eps\!\left(\frac{N\log N}{L_3(\min\{w,N\})^\alpha}\right)=o(N\log N).
\]
Total server space is $O(N)$ words (\cref{lem:wordram-schedule} plus $o(N)$ for the gate list, gate values, and masks), private memory is $O(1)$ words, and every accessed address, operation type, and loop count depends solely on the public parameters $(N,w,\text{key length})$, giving a fixed schedule with zero error.
\end{proof}

\para{Remark (What a stronger sorting circuit would give)}
The simulation above is modular in the underlying circuit size. At logarithmic word size $w=\lceil\log N\rceil$, suppose a single polynomial-time generator as in Fact~\ref{fact:tal} achieves $O(n(\log n)^2/L_2(n)^\alpha)$ gates for every $\log n\le\beta=O(\log n)$, with stable sorting by a designated $\log n$-bit field. Choose $D$ using its fixed polynomial degree. Then $\beta=\Theta_D(\log n)$, giving $O(N\log N/L_2(N)^\alpha)$ uniform Word-RAM time.

\subsection{Application to Offline Oblivious RAM}\label{sec:wordram-oram}

In \emph{offline Oblivious RAM}, the input consists of $N$ initial $w$-bit memory cells together with a sequence of $N$ explicit read and write requests $(\mathrm{addr}_t,\mathrm{op}_t,\mathrm{val}_t)$ ($1\le t\le N$), and the output returns the correct value for every read request (reflecting all preceding writes to the same address). Boyle and Naor~\cite[Proposition~3.10 and Figure~4]{BN} state their reduction for $w\in\Omega(\log N)\cap N^{o(1)}$. We use their two sorts and scan for every $w\ge k$ by storing addresses and timestamps in separate tag words.

\begin{proof}[Proof of \cref{cor:offline-oram}]
Represent the $N$ initial memory cells as records $(a,0,\mathrm{write},v_a)$ for $a\in[N]$ (with timestamp~$0$) and the $N$ requests as records $(a_t,t,\mathrm{op}_t,v_t)$ for $t=1,\ldots,N$ ($\mathrm{op}_t\in\{\mathrm{read},\mathrm{write}\}$). Each record has an $O(k)$-bit tag and a $w$-bit payload.

Both sorts operate on $2N$ records. Use virtual words of width $w'=\max\{w,k+1\}$ so that $w'\ge\lceil\log(2N)\rceil$, padding payloads with zeros. When $w'=w+1$, store the extra bit in a second word. Boolean operations act componentwise, addition and subtraction propagate one carry or borrow, and shifts by public amounts combine the two parts with shifts and masks (handling shifts by $0$ or $w$ separately). Split each bank of $2N$ virtual cells into two banks of $N$ virtual cells using the public index. The test $t=0$ checks both parts of the timestamp. Thus each virtual operation takes $O(1)$ physical operations on a fixed schedule.
\begin{enumerate}
\item \textbf{Sort by address and time.} Use \cref{thm:wordram} to stably sort all $2N$ records by address and timestamp. For each address, its initial value (timestamp~$0$) appears first, followed by all requests to that address in chronological order.
\item \textbf{Linear scan to answer reads.} Make one linear pass over the $2N$ sorted records, maintaining the current address and value $(\mathrm{cur\_addr},\mathrm{cur\_val})$ in $O(1)$ private words, both initialized to zero. On each record $(a,t,\mathrm{op},v)$, test equality $a=\mathrm{cur\_addr}$ branchlessly in $O(1)$ Word-RAM steps: for $x=a\oplus\mathrm{cur\_addr}$, the bit $\mathrm{neq}=((x\mid(-x))\gg(w-1))\ \&\ 1$ equals~$1$ iff $x\ne 0$. Convert any $1$-bit flag $b\in\{0,1\}$ into a full-word mask $M=0-b\pmod{2^w}\in\{0,2^w-1\}$ and implement oblivious conditional selection via $\mathrm{sel}(b,u,u')=u'\oplus((u\oplus u')\ \&\ M)$. Set $\mathrm{update}=\mathrm{neq}\mid\ind[\mathrm{op}=\mathrm{write}]$, update $\mathrm{cur\_val}\leftarrow\mathrm{sel}(\mathrm{update},v,\mathrm{cur\_val})$ and $\mathrm{cur\_addr}\leftarrow a$, and write back $v\leftarrow\mathrm{sel}(\ind[\mathrm{op}=\mathrm{write}],v,\mathrm{cur\_val})$ (filling every read with the latest value for its address without altering writes).
\item \textbf{Sort back by time.} Run \cref{thm:wordram} a second time to stably sort the $2N$ records by $(\ind[t=0],t)$, placing all $N$ answered requests in positions $0,\ldots,N-1$ in chronological order and the $N$ initial cells in the tail.
\end{enumerate}
Since $L_3(\min\{w',2N\})\ge L_3(\min\{w,N\})$, the two sorts and the linear scan satisfy the claimed time and space bounds. The schedule is independent of the requests.
\end{proof}

The same reduction transfers both probe upper bounds, since a virtual probe costs $O(1)$ physical probes. For \cref{thm:main}, $w'\ge N^\gamma\ge(2N)^{\gamma/2}$ and replacing $N$ by $2N$ changes $R$ by at most one. For \cref{thm:polylog}, $\lceil\log(2N)\rceil\le w'\le 2N$, so we may take $c'=\log w'/\log\log(2N)$ at size $2N$. Then $c'\log\log(2N)=\log w'\ge c\log\log N$.

\section{Discussion}\label{sec:discussion}

We conclude with two direct corollaries of our lower bound and four open problems.

\para{Exact fixed schedules at logarithmic word size}
\begin{corollary}[Fixed-schedule lower bound down to $w=\lceil\log N\rceil$]\label{cor:fixed-lb}
Assume variable-count \W{} (Definition~\ref{def:weak-eth}). For every $w\ge\lceil\log N\rceil$ and $1\le S\le N$, every fixed-schedule, zero-error oblivious permutation or stable sorting algorithm with $O(S)$ private words makes $\Omega(N\sqrt R)$ probes in the worst case.
\end{corollary}
\begin{proof}
As in \cref{sec:finish}, $T\ge N$ suffices for bounded $R$. For larger $R$, fix the public schedule. At fixed $N,w,S$ there are finitely many valid inputs, so the intersection of their probability-one success events has probability one. Choose a tape from this intersection as in \cref{sec:trace}. The conclusion of \cref{lem:trace} then holds with $h=0$ and all $N!$ permutations. Applying \cref{lem:network,lem:geom} and fixing the omitted pairs yields the exact tensor product of the $n=|I|\ge N/2$ matching diagonals of alphabet size $2^w$. By the price rules of \cref{sec:rules} and the wire bound~\eqref{eq:budget},
\[
 \Omega(wN\sqrt R)\le w\sum_{i\in I} d_i = \cost(F) \le O\big(w(T+N)\big),
\]
giving $T=\Omega(N\sqrt R)$ without any trace-description or error-removal loss.
\end{proof}

\para{The cost of a public transpose}
Take $w=N\log N$ with $N$ a power of two, and consider the public transpose map on an $N\times N$ matrix of arbitrary private $\log N$-bit entries stored one row per word. Under \W, even an exact fixed-schedule transpose requires $\Omega(N\sqrt{\log N})$ probes with $O(1)$ private words. Scan the $N$ destination tags into one private word. Transpose the payload matrix, permute each row privately in a fixed scan, and transpose back. This permutes the payloads in $2T_{\rm tr}+O(N)$ probes for transpose cost $T_{\rm tr}$, so \cref{cor:fixed-lb} gives the claim.

\para{Open problems}
\begin{enumerate}
\item \textbf{Optimal exponent for polylogarithmic words.} For polynomial words, \cref{thm:main} pins down the overhead exponent under \W. For $w=\lceil(\log N)^c\rceil$ with fixed $c\ge 1$, \cref{thm:polylog} saves a factor of nearly $\sqrt{\log\log N}$ over $N\log N$, leaving the true exponent open even for fixed schedules. For exact routing by signed bit permutations with at most $w^{O(1)}$ possible destination words per source word in each step, \cref{sec:persistent} gives a conditional $\Omega(N\log N/\sqrt{\log w})$ bound with constant private memory and bijective endpoint encodings. Can an unrestricted algorithm achieve $N(\log N)^{1/2+o(1)}$ probes at $w=\lceil\log N\rceil$?
\item \textbf{Closing the gap between probes and Word-RAM time.} \Cref{thm:wordram} proves that uniform deterministic Word-RAM running time also breaks $N\log N$ for all $w\ge\lceil\log N\rceil$, saving $L_3(\min\{w,N\})^{1/2-\eps}$. Can one achieve a matching Word-RAM \emph{time} bound for our Walsh-based algorithms, such as $O_{\gamma,\eps}(N(\log N)^{1/2+\eps})$ time for polynomial words or $O_\eps(N\log N/(\log\log N)^{1/2-\eps})$ time at $w=\lceil\log N\rceil$? As noted in \cref{sec:wordram-proof}, at $w=\lceil\log N\rceil$, improving the uniform stable sorting circuits specified there to $O(n(\log n)^2/L_2(n)^\alpha)$ gates would immediately lift \cref{thm:wordram} to $O(N\log N/L_2(N)^\alpha)$ time.
\item \textbf{Adaptive lower bounds at logarithmic word size.} The adaptive, constant-error proof in \cref{sec:finish} extends down to $w=\Omega(\log^2 N)$ (including $c=2$). At $c=1$, however, describing a single trace can already cost more bits than all $N$ payloads combined. Extending the adaptive lower bound to $w=\lceil\log N\rceil$ requires controlling this loss.
\item \textbf{Computational obliviousness.} Our averaging step in \cref{lem:trace} relies on statistical distance. Extending the lower bound to computationally oblivious algorithms (against polynomial-time servers) remains open.
\end{enumerate}

\section*{Acknowledgments}
GPT-6.3 Astra and Gemini-Neon made substantial contributions to this paper. I helped connect several ideas from the literature and pointed out an unexpected link between work on sumcheck and the problems studied here.

\clearpage
\appendix
\section{Dependencies of the Proof}\label{sec:dep}

To make the proof architecture transparent, the table below records every external ingredient used in our upper and lower bounds. All imported results from the fast Fourier construction, Boolean sorting circuits, and spectral tensor theory are isolated in Facts~\ref{fact:fft}, \ref{fact:aks}, \ref{fact:tal}, \ref{fact:copy}, and~\ref{fact:geom}, together with the price rules of \cref{sec:rules}. Notably, the probe upper bounds use arithmetic over $\F_3$, the Word-RAM upper bound simulates Boolean circuits bitwise, and the lower bound uses complex tensors; no field transfer is needed.

\begin{center}
\small
\begin{tabular}{@{}p{.30\linewidth}p{.62\linewidth}@{}}
\toprule
Statement & Ingredients\\
\midrule
Packed transform & Radix-two recursion (Fact~\ref{fact:fft}) and a finite geometric sum.\\[3pt]
Polynomial words & \Cref{lem:fft,lem:transpose,lem:leaf,lem:column}.\\[3pt]
Polylogarithmic words & \Cref{lem:transpose,lem:pieces} and Fact~\ref{fact:aks}.\\[3pt]
Trace and network & Averaging and deterministic transitions (\cref{lem:trace,lem:network}).\\[3pt]
Far pairs & Fact~\ref{fact:geom}, compactness of a finite simplex, and finite minimax~\cite{VN}.\\[3pt]
Alphabet restriction & Counting for a partial function (\cref{lem:restrict}).\\[3pt]
Error removal & Price rules and finite inclusion--exclusion (\cref{lem:filter}).\\[3pt]
Sparse matching & Price rules, Fact~\ref{fact:copy}, and a finite covering (\cref{lem:cover}).\\[3pt]
Lower bound & The preceding five rows and the estimates in \cref{sec:finish}.\\[3pt]
Uniform Word-RAM time & Fact~\ref{fact:tal}, \cref{lem:column,lem:wordram-schedule,lem:wordram-pack}, and parallel circuit simulation~\cite{BN}.\\[3pt]
Offline ORAM & \Cref{thm:wordram} (or \cref{thm:main,thm:polylog}) and Boyle--Naor's two-sort reduction~\cite{BN}.\\[3pt]
Persistent encodings & \Cref{lem:network}, the price rules, Fact~\ref{fact:geom}, minimax~\cite{VN}, simplicity of $A_N$ for $N\ge5$, and Mar\'oti's bound~\cite{Maroti} for \cref{lem:local-group}.\\
\bottomrule
\end{tabular}
\end{center}

\para{A finite summary of the error argument}
The geometry-free core of \cref{sec:errors} can be stated as a single finite inequality. Let $n\ge 1$, $w\ge 8$, $b=\lfloor w/4\rfloor$, and let $h\ge 0$ be an integer satisfying $8(h+1)\le nw$. Let $F$ be the indicator tensor of a partial function $[2^w]^n\rightharpoonup[2^w]^n$ that agrees with the identity on at least $2^{nw-h}$ inputs (with outputs numbered by their matched inputs). If the matched pairs have distances $d_i$ and the $2n$ terminals have diagonal rate at most~$D$, then
\[
 b\min_{\substack{K\subseteq[n]\\ 2|K|\ge n}}\ \,\sum_{i\in K} d_i
 \ \le\ \cost(F)+D\big(n+h+1+\log(bn+1)\big).
\]
This follows directly by restricting via \cref{lem:restrict} and combining \cref{lem:filter,lem:cover} (the complement of any set of at most $\lfloor n/2\rfloor$ tested pairs has size at least $\lceil n/2\rceil$). It uses only finite sets, the price rules, and label copying, with no asymptotic parameters or tensor-power amplification.

\clearpage
\section{Hiding Cell Contents from a Passive Server}\label{sec:enc}

\para{Security goal}
For \cref{thm:main,thm:polylog,thm:wordram,cor:offline-oram}, we simulate a passive server's view from the public parameters and fixed schedule alone. The view includes the encrypted input and output, all addresses and operation types, and every ciphertext read or written. The client keeps the key and plaintext output private. Integrity against active tampering is outside this model.

\para{Cryptographic assumption}
Let $\lambda$ be the security parameter, and assume an efficiently computable PRF family $F_K:\bits^\lambda\to\bits^\lambda$ with a uniform $\lambda$-bit key $K$, evaluable in $O(\lambda)$ working bits. For every probabilistic polynomial-time distinguisher $D$ with polynomial advice (used to hardwire any fixed input's plaintext writes and public schedule) and standard non-adaptive oracle access, the advantage
\[
 \operatorname{Adv}^{\rm prf}_F(D)
 =\left|\Pr_K[D^{F_K}=1]-\Pr_f[D^f=1]\right|
\]
is negligible in $\lambda$, where $f$ is a uniformly random function. In the PRP variant, each $F_K$ is a permutation and the ideal oracle is a uniformly random permutation (still with standard forward oracle access; no inverse queries are needed). We consider executions whose total bit length (public schedule plus transferred data) is polynomial in $\lambda$.

\para{Counter-mode encryption}
Sample a fresh key $K$ per execution and number all logical word writes sequentially starting at $t=0$ (covering the initial upload, tags, intermediate writes, and outputs). Set $r=\lceil w/\lambda\rceil$. On write~$t$ of a $w$-bit word $m_t$, store
\[
 C_t = m_t \oplus \operatorname{prefix}_w\!\left(
 F_K(rt)\,\|\,F_K(rt+1)\,\|\,\cdots\,\|\,F_K(rt+r-1)\right),
\]
encoding each counter in $\lambda$ bits. For $U$ total writes, require $Q=rU\le 2^\lambda$ so counters never repeat under~$K$. The PRP construction uses counter mode with distinct public counters~\cite[Section~6.5 and Appendix~B]{CTR}. The PRF variant uses the same counter sequence. Because the probe schedule is fixed, the public program records, the base counter $rt$ for each write and for each read of the resulting ciphertext. The client increments this counter locally to generate the pad and XORs it with the word. Untouched scratch cells retain their public initial values.

\para{Security proof}
The simulator initializes scratch cells to their public values, outputs a fresh uniform $w$-bit string on every write, and replays the stored string on every read. Under an ideal random function $f$, distinct counter inputs produce independent uniform pads, so the simulated view is identical to the real view. Any distinguisher between real and simulated views yields an oracle distinguisher $D$ that takes the key-independent plaintext writes (for a fixed input) as polynomial advice, encrypts them using its oracle, and replays reads; its advantage is at most $\operatorname{Adv}^{\rm prf}_F(D)$. In the PRP variant, coupling a random permutation with a random function until the first output collision across $Q$ distinct counters adds at most the birthday loss, giving total distinguishing advantage
\[
 \operatorname{Adv}^{\rm prp}_F(D)+\frac{Q(Q-1)}{2^{\lambda+1}}.
\]

\para{Cost}
Ciphertexts occupy one $w$-bit cell, so the initial upload costs $O(N)$ probes and each subsequent probe touches one cell. If a PRF/PRP evaluation takes $t_F(\lambda)$ bit operations, the local encryption or decryption cost per word is $O(w+r(t_F(\lambda)+\lambda))$, including counter arithmetic. Private storage is $O(Sw)$ data bits plus $O(\lambda)$ bits for the key and evaluation workspace, totaling $O(S)$ words when $\lambda=O(Sw)$. At $w=\Theta(\log N)$ the key alone occupies $\lceil\lambda/w\rceil$ words.

\clearpage
\section{Routing with a Persistent Encoding}\label{sec:persistent}

Can the algorithm of \cref{thm:polylog} save probes by keeping records split across successive layers? Suppose that each step permutes encoded bits and each source word has at most $w^{O(1)}$ possible destinations. Under variable-count \W{}, \cref{thm:packing-cost} gives a lower bound of $\Omega(N\log N/\sqrt{\log w})$ for exact fixed schedules with constant private memory in the model below. The bound holds even if we give the algorithm any fixed bijective change of representation for free.

One extra bit of storage changes the cost of updating the representation when encoding and decoding are free (\cref{thm:one-extra}). We also analyze two other restrictions separately, independent updates of coded blocks and updates that read few Walsh rows per output.

\subsection{Changing the Packing of Encoded Bits}

\para{Model}
Let $N\ge5$, $k=\lceil\log N\rceil\le w\le\sqrt N$ and $S=O(1)$. Choose any two fixed bijections $E,F$ of $\bits^{Nw}$, independent of the requested permutation $\pi$. An exact algorithm takes $E(x)$ to $F(P_\pi x)$, where $P_\pi$ sends record $i$ to $\pi(i)$. Even the costs of applying $E$ and undoing $F$ may be omitted. At each public checkpoint the only live payload information is in $N$ public word cells. At interior checkpoints we may interpret each word through an arbitrary bijection of its alphabet, fixed for the request. Use the same interpretation on the two sides of a checkpoint. At the outer endpoints the interpretations are the identity. Routing data such as $\pi$ may be used freely.

For fixed $\pi$ each step must send its interpreted array of $Nw$ bits to the next interpreted array by a permutation of bit positions, optionally complementing individual bits. We call such maps signed bit permutations. They may depend arbitrarily on $\pi$. Inside a step allow arbitrary nonlinear coding on a fixed probe schedule. A fixed public renaming of whole words is free. Actual regrouping of bits must be charged. This permits a bit-plane layout persisting across all steps. It does not require a permutation of whole records at any interior checkpoint.

Choose $\Pi$ uniformly and follow an independent uniform input bit position $B_0$ of the encoded array through successive bit permutations, ignoring signs. Let $W_j$ be its word at checkpoint $j$. Define
\[
 I_j=I(\Pi;W_j\mid W_{j-1}),\qquad
 p_{i v}^{(j)}=\Pr[W_j=v\mid W_{j-1}=i].
\]
These are properties of the mathematical routing, separate from what a server observes. For fixed $\pi$, $W_{j-1}$ is uniform and the bit is uniform within that word. Thus the conditional law for a fixed source word is the row of bit counts divided by $w$.

\begin{theorem}[Cost of changing a packing]\label{thm:packing-cost}
Assume variable-count \W. With $T$ total probes in the steps,
\begin{equation}\label{eq:flow-entropy}
 \log(N/w)
 \ \le\ \sum_j\ent(W_j\mid W_{j-1})
 \ \le\ O\!\left(\frac{T}{N}\sqrt{\log(2w)}\right)+\sum_j I_j .
\end{equation}
In particular $T=\Omega(N\log N/\sqrt{\log w})$ if the bit counts between words in each step are independent of $\pi$. For this conclusion it also suffices that each source word have at most $w^{O(1)}$ possible destination words per step, with no restriction on how the counts vary.
\end{theorem}

\subsection{Why an Arbitrary Global Bijection Still Forces Movement}

\begin{lemma}\label{lem:star}
Let $U_\pi$ denote the composite signed bit permutation. The $Nw$ bit positions at each endpoint admit fixed labels in $[N]$, each used $w$ times, so that $U_\pi$ sends every bit labeled $i$ to a bit labeled $\pi(i)$.
\end{lemma}
\begin{proof}
The maps $G_\pi=U_{\rm id}^{-1}U_\pi=EP_\pi E^{-1}$ form a group action. They fix $E(0)$, so translating all bit strings by XOR with $E(0)$ makes this an action by ordinary bit permutations with the same position maps. For a transposition $\tau$, the number of fixed strings is $2^{(N-1)w}$ by conjugacy. An involution of $Nw$ positions swapping $r$ disjoint pairs fixes $2^{Nw-r}$ strings. Thus $G_\tau$ moves exactly $2w$ positions.

For disjoint transpositions $\tau,\rho$, the product is an involution fixing $2^{(N-2)w}$ strings. It therefore moves $4w$ positions, forcing the two supports to be disjoint. For each bit position the transpositions moving it consequently form an intersecting family of edges on $[N]$. Such a family is contained in a star or triangle. Indeed, given edges $ab,ac$, an edge avoiding $a$ must be $bc$, after which only triangle edges are possible. Thus the maximum is $N-1$, attained only by a full star for $N\ge5$.

The mean family size is $\binom N2\,2w/(Nw)=N-1$. Every family is therefore a full star. Label its position by the center. Conjugation sends transposition $(i\,j)$ to $(\pi(i)\,\pi(j))$, so the labels transform as asserted and all classes have equal cardinality. In fact the stabilizer of $i$ is generated by transpositions avoiding $i$, so it fixes every position labeled $i$. Transporting an ordering of the $w$ positions of one label to every other label gives $w$ parallel copies of the natural action. Transfer the labels through $U_{\rm id}$ to label the output.
\end{proof}

For fixed $B_0$, the final label is uniform on $[N]$ by \cref{lem:star}. A final word contains at most $w$ labels. Consequently
\[
 \log N\le \ent(W_D\mid B_0)+\log w
 \le\sum_{j=1}^D\ent(W_j\mid W_{j-1})+\log w ,
\]
where $D$ is the number of steps. The last inequality uses the entropy chain rule and the fact that $W_0$ is determined by $B_0$. It requires no Markov property.

\subsection{A Tensor Charge for Bit Transfers}

\begin{lemma}\label{lem:bit-charge}
Consider a step of $t$ probes. Under variable-count \W, for any distribution of its requests, suppose that for each input word at most $q$ output words receive any of its bits across the support of the distribution. Then
\[
 \ent(W_{\rm out}\mid W_{\rm in})
 \le O\!\left(\frac{t}{N}\sqrt{\log(2q)}\right).
\]
Here the input bit is uniform independently of the request. The assertion applies also to a point mass, for which one can always take $q\le w$.
\end{lemma}
\begin{proof}
Delete untouched input cells, whose interpreted bits must stay in their respective fixed output words since all input words are independent and the step is bijective. Similarly an untouched output cell must be such an input. There are $n\le t$ active words on each side. If $n=0$ the result follows immediately. Apply the construction of \cref{lem:network} to this fixed schedule with just the $2n$ active terminals. Its connected graph has $O(t+n)=O(t)$ edges and bounded degree. For each request the initial non-payload data are constants, and every array of input words is possible by bijectivity. The graph is common to all requests.

\emph{One placement for all destinations.}
We use the distance ranks of Dong and Fan~\cite[Lemma~2.3]{DF}. Let $\alpha$ be the uniform edge law with random orientation. It has $\ent_\alpha(Y\mid X)=O(1)$. Normalize placements by $\mathcal E_\alpha(d)=1$. For every pair law $\mu$, Fact~\ref{fact:geom}(2) gives
\[
 \ent_\mu(Y\mid X)\le K\left(1+\sup_{d:\,\mathcal E_\alpha(d)=1}\mathcal E_\mu(d)\right)
\]
for a constant $K$. Indeed, connectivity bounds all distances for normalized placements and forces all distances to vanish at zero edge energy. Scaling gives the required energy domination on the entire class.

For each active source $i$ with terminal $u_i$, let $A_i$ be its list of possible output terminals. For each nonempty $B\subseteq A_i$ consider the law fixing $X=u_i$ and drawing $Y$ uniformly in $B$. A mixture $\mu$ with weights $\lambda_{i,B}$ satisfies $\ent_\mu(Y\mid X)\ge\sum_{i,B}\lambda_{i,B}\log |B|$ by conditioning on the choice of $(i,B)$. Thus for every mixture some normalized placement gives strictly positive average payoff for
\[
  2+\frac{1}{|B|}\sum_{v\in B}d(u_i,v)^2-\frac{\log|B|}{K}.
\]
As in \cref{lem:geom}, compactness of the mixture simplex gives finitely many such responses. Finite minimax~\cite{VN} and convexity of squared distance tables give a single normalized placement with nonnegative payoff for every $(i,B)$. Its total edge length is $O(t)$ by Cauchy--Schwarz.

Order each $A_i$ by distance from $u_i$, breaking ties by terminal index. Let $r_{iv}$ be the rank of $v$ starting at one and $d_{iv}=d(u_i,v)$. Taking the first $r_{iv}$ terminals as $B$ gives
\[
 \log r_{iv}\le\min\{\log(2q),C(1+d_{iv}^2)\}
 \le C+O\big(\sqrt{\log(2q)}\big)d_{iv}.
\]
This placement depends only on the graph and the lists. The rank argument uses no matching assumption.

\emph{Charging for transferred bits.}
For fixed request $\pi$, write $m_{iv}(\pi)$ for the number of bits sent from $i$ to $v$. Apply the word interpretations by invertible local maps, split the indices into binary legs and undo the complements at the output. The indicator tensor is now a product of binary equality tensors. Splitting and regrouping are inverse local maps, so its price is exactly $\sum_{iv}m_{iv}(\pi)d_{iv}$. The wire budget~\eqref{eq:budget} gives
\[
 \sum_{iv}m_{iv}(\pi)d_{iv}\le O(wt).
\]
For each active source, encode the destination rank $r=r_{iv}$ by $\lfloor\log r\rfloor$ zeros followed by the binary expansion of $r$. This prefix code has length $1+2\lfloor\log r\rfloor$, so its mean length bounds the destination entropy. Average over requests and the uniform bit, using $\Pr[i,v\mid\pi]=m_{iv}(\pi)/(Nw)$. Untouched sources need zero bits. This gives the claim.
\end{proof}

\begin{proof}[Conclusion of the proof of \cref{thm:packing-cost}]
For each $\pi$ apply \cref{lem:bit-charge} with $q=w$ and average. This bounds $\ent(W_j\mid W_{j-1},\Pi)$, and adding $I_j$ gives the asserted inequality. Request-independent counts give $I_j=0$. For polynomial-size destination lists apply the lemma directly to the full distribution. In both cases $\log(N/w)\ge(\log N)/2$.
\end{proof}

\subsection{A Necessary Condition on Almost Every Bit Path}

One might hope that a few bits taking exceptional routes suffice to evade the counting argument. We give a quantitative obstruction. Put $P_j=p^{(j)}_{W_{j-1},W_j}$ and $Z_j=\log(1/P_j)$ along the sampled path. These are marginal transition probabilities averaged over requests, even if the path depends on the whole request.

\begin{corollary}\label{cor:rare-hops}
In the model of \cref{thm:packing-cost}, under variable-count \W, for any real $b\ge1$,
\[
 \Pr[\max_j Z_j\le b]\le
 \sqrt{w/N}+O\!\left(\frac{T\sqrt b}{N\log(N/w)}\right).
\]
In particular, if $T=o(N\log N/\sqrt{\log w})$, then for each fixed $a\ge1$, a $1-o(1)$ fraction of pairs of a request and an initial bit position encounter some $P_j<w^{-a}$.
\end{corollary}
\begin{proof}
First, we claim
\begin{equation}\label{eq:root-surprise}
 \sum_j\E\sqrt{Z_j}=O(T/N).
\end{equation}
For a step with $t$ probes use the simultaneous placement of \cref{lem:bit-charge} for the full lists. For an active source $i$, abbreviate its transition probabilities by $p_v$ and distance ranks by $r_v$. Define $Y=(\log(1/p_v)-2\log r_v)_+$ for $v$ drawn from this row. For $z\ge0$,
\[
 \Pr[Y>z]\le 2^{-z}\sum_{r\ge1}r^{-2}\le 2^{1-z}.
\]
Thus $\E\sqrt Y=O(1)$. Since $\sqrt{\log r_v}=O(1+d_{iv})$, the conditional mean of $\sqrt{Z_j}$ is $O(1+\sum_v p_v d_{iv})$. Average over the uniform source. The wire budget bounds the averaged distance by $O(t/N)$, and at most $t$ sources are active. The others have $Z_j=0$. Summing proves \eqref{eq:root-surprise}.

Next fix $B_0$. Assign each candidate word path from its initial word the product of the transition probabilities along the path. These auxiliary weights sum to one because each transition matrix is stochastic. We make no independence assumption about the actual path. Put $h=\tfrac12\log(N/w)$. Fewer than $2^h$ paths have auxiliary weight above $2^{-h}$, and they have at most that many final words. By \cref{lem:star}, each such word has actual probability at most $w/N$ given $B_0$. Therefore
\[
 \Pr\!\left[\sum_j Z_j<h\right]\le 2^h w/N=\sqrt{w/N}.
\]
Outside that exceptional event, if every $Z_j\le b$, then
$\sum_j\sqrt{Z_j}\ge\sum_j Z_j/\sqrt b\ge h/\sqrt b$.
Markov's inequality and \eqref{eq:root-surprise} finish the proof.
\end{proof}

\para{Application to bit planes}
Suppose a program repeatedly permutes lanes inside words according to secret tags, then performs a fixed regrouping of lanes to expose another digit. Include each local permutation with its following regrouping. The number of lanes each word sends to each destination is public. All intermediate bit-plane layouts can persist, and each regrouping can itself use arbitrary coding. The lower bound applies without charging for any return to the record layout between rounds. This includes fusing successive transposes whenever the resulting steps still have these public counts.

\para{Allowing exceptional destinations}
Even a strict bound on all destination lists can be relaxed. For each active source in each step suppose some fixed list of at most $w^a$ words receives at least a $1-C/w$ fraction of its bits on average over requests, for fixed $a,C$. Outside these lists destinations are unrestricted. Set $b=(a+2)\log w$. Inside each list the total probability of destinations with $Z_j>b$ is at most $w^a 2^{-b}=w^{-2}$. Thus, with $t_j$ probes, the probability of such a transfer in step $j$ is at most $(t_j/N)(C/w+w^{-2})$, since untouched sources are deterministic. The union bound and \cref{cor:rare-hops} give
\[
 1\le\sqrt{w/N}
    +O_a\!\left(\frac{T\sqrt{\log w}}{N\log(N/w)}\right)
    +\frac{T}{N}\left(\frac Cw+\frac{1}{w^2}\right).
\]
As $w\ge\log N$ and $w\le\sqrt N$, this still implies $T=\Omega_{a,C}(N\log N/\sqrt{\log w})$.

\para{Limits}
A nonlinear mixture across multiple words may persist into the following step without any local choice of word coordinates that makes the step a signed bit permutation. Arbitrary mixtures inside a step are allowed. Grouping the entire computation as a single step is always possible with identity endpoint encodings, but then $P_1=1/N$ for a uniform permutation, so \eqref{eq:root-surprise} gives only $\Omega(N\sqrt{\log N})$. Also, the conjugacy proof uses exactly $Nw$ bits at the two external endpoints and surjectivity there. It does not extend automatically to redundant codewords.

\para{Why the checkpoint interpretation matters}
Split two words as $A=(a,b)$ and $B=(c,d)$, with equal halves. First transpose to $(a,c),(b,d)$. Next apply $(u,v)\mapsto(u\oplus v,v)$ inside each word and transpose again. Each step separately is a bit permutation in suitable word coordinates. Their composite is $(A\oplus B,B)$. No fixed bijections on individual input and output words make this a bit permutation, even allowing complements. With either input fixed, the first output ranges over its entire alphabet as the other input varies. Hence none of its interpreted bits can come from the fixed input. This holds for both inputs. The two steps therefore admit no common interpretation at the middle checkpoint. The example only demonstrates a limitation of the model.

\subsection{What Changes with Redundant Storage?}\label{sec:redundant}

Allow fixed injective endpoint encodings $E,F$ into $m$ bits packed in $m/w$ words, with $m$ a multiple of $w$. Keep the other assumptions of \cref{thm:packing-cost}. In particular, each step must implement its signed bit permutation on \emph{every} physical input, even outside the code. Only the composite identity $U_\pi E(x)=F(P_\pi x)$ is restricted to codewords. Charge just the routing steps and give their controls for free.

\begin{lemma}\label{lem:redundant}
Let $M$ count the bit coordinates of $E$ whose value as a function of the payloads is changed by some even permutation of the records. Then $M\ge\log(N!/2)$. If each source word has at most $q$ possible destinations per step, variable-count \W{} implies
\[
 T=\Omega\!\left(\frac{M}{w}\frac{\log(N/w)}{\sqrt{\log(2q)}}\right).
\]
For $w=\Theta(\log N)$ and $q=w^{O(1)}$ this recovers the full lower bound even with arbitrary redundancy.
\end{lemma}
\begin{proof}
Fix an array of distinct records, possible since $2^w\ge N$. On its orbit under the alternating group $A_N$, only the $M$ indicated bits can distinguish the $N!/2$ arrays. Now fix one such bit, represented by a Boolean function $f$. Its orbit under $S_N$ has size at least $N$. Otherwise $A_N$ acts on fewer than $N$ objects, so its action has nontrivial kernel by order and is trivial by simplicity of $A_N$ for $N\ge5$. This contradicts the choice of $f$.

Follow a uniform one of the $M$ bits for a uniform request. For fixed starting bit, $f\circ P_\Pi^{-1}$ is uniform on its orbit. At the final position it agrees with the corresponding coordinate of $F$ up to complementation. Thus each final word has probability at most $2w/N$. By the same entropy chain rule as before, the sum of the conditional word entropies is at least $\log(N/(2w))$.

Use the placement and prefix codes of \cref{lem:bit-charge}. At an active source the code length is $O(1+\sqrt{\log(2q)}\,d_{iv})$. For each request at most $wt$ selected bits are in active sources, and their total distance is at most the total for all physical bits, $O(wt)$. This is where correctness on the full physical alphabet is used. Divide by $M$, average over requests, and sum over steps. Since $w\le\sqrt N$, this gives the stated bound.
\end{proof}

\para{A counterexample with only $O(N)$ extra bits}
For powers of two $N$, let $k=\log N$. Store the sorted multiset of payloads by its index among all such multisets. For each record store the $k$-bit position of the first occurrence of its value in the sorted list, counting from zero. Ties have identical positions. The code is injective and a request merely permutes these short positions. The multiset index is invariant. Including word padding, this uses
\[
 \left\lceil\log\binom{2^w+N-1}{N}\right\rceil+Nk+O(w)
 \le Nw+O(N)
\]
bits by $\binom{u}{N}\le(eu/N)^N$ and $2^w\ge N$. Here $M=Nk$, as seen on distinct inputs.

\para{Updating the short positions}
Use a binary Bene\v{s} network on the positions. Its $2k-1$ layers pair indices differing in one public binary digit. For completeness, pair inputs and outputs along the first digit. Each request edge connects its input pair to its output pair. The resulting bipartite multigraph is 2-regular, so color each cycle alternately to send one edge per pair to each of two half-size networks. Recurse on the other digits, using a single switch at size two.

Let $p$ be the largest power of two at most $w/k$. Pack the positions contiguously without internal padding. Each aligned group of $p$ consecutive positions lies in at most two words. A layer acts within each group or pairs whole groups. Read and rewrite the one or two groups together, preserving unrelated bits of the boundary words. A source word meets $O(1)$ groups since $pk>w/2$, so it has $O(1)$ possible destinations per layer. All operations are bit permutations on arbitrary physical inputs. The fixed schedule uses
\[
 O((N/p)k)=O(Nk^2/w)
\]
probes. For every fixed $c>1$ and $w=\lceil k^c\rceil$ this is $o(N\log N/\sqrt{\log w})$. This example concerns the cost of updating a code. We omitted the costs of constructing the multiset index and recovering the raw payloads. It gives no such upper bound for the original problem.

\begin{theorem}[One extra bit suffices]\label{thm:one-extra}
For $N=2^k$ and $2k\le w\le\sqrt N$, there is an injective encoding into $Nw+1$ bits supporting every permutation by an exact fixed schedule of $O(Nk^2/w)$ probes with constant private words and free routing controls. Each step permutes bits and each source word has $O(1)$ possible destination words per step. The bound excludes encoding and decoding.
\end{theorem}
\begin{proof}
Store one label of $2k$ bits per record and an invariant index of $N(w-2k)+1$ bits. This needs only one additional physical word after padding. The key is to use the \emph{multiset of labels} to carry part of the invariant information too.

Put $Q=2^{2k}=N^2$ and $U=2^w$. Fix a multiplicity profile, with $m_j$ distinct values appearing exactly $j$ times, and $d=\sum_j m_j$. The number of multisets of this profile over $u$ symbols is $(u)_d/\prod_j m_j!$, where $(u)_d=u(u-1)\cdots(u-d+1)$. The ratio of the two counts satisfies
\[
 \frac{(U)_d}{(Q)_d}\le 2(U/Q)^d\le 2^{N(w-2k)+1}.
\]
Indeed $(Q)_d/Q^d$ is the probability that $d$ independent uniform labels are distinct, at least $1-\binom d2/Q>1/2$.

For each profile fix an injection from payload multisets to pairs consisting of an invariant index and a label multiset of the same profile. Match values to labels in increasing order within each multiplicity class. Replace each record by its matched label. The decoder sees the profile from the labels, recovers the payload multiset from the pair, and reverses the matching. The encoding commutes with every permutation because the matching depends only on the multiset.

Run the same network with $2k$ in place of $k$ for the label width. Its depth is unchanged and the number of probes increases by at most a constant factor. Even if an update must work on the entire physical alphabet, it simply permutes the label fields and fixes all remaining bits.
\end{proof}

With no extra bit, injectivity on $Nw$ bits forces bijectivity and \cref{thm:packing-cost} applies. Thus the distinction between zero and one extra bit is substantive when endpoint transformations are uncharged.

\subsection{Independent Updates on an Arbitrary Global Code}

Here is a different obstruction that allows arbitrary nonlinear local operations and redundant storage. It uses only finite group actions. Let $A$ be a payload alphabet of size at least two. Let $C:A^N\to\prod_i Y_i$ be injective with $|Y_i|\le 2^b$, $b\ge1$. Think of $Y_i$ as a physical block of $b$ bits. Say that $\sigma$ acts separately on the blocks if
\[
 C(P_\sigma x)_i=f_{i,\sigma}(C(x)_i)\quad\text{for all }x,i.
\]
The functions may be chosen jointly. Even the coordinates of $C$ may depend on every input record.

\begin{lemma}\label{lem:local-group}
For any such code the set $H$ of separately acting permutations satisfies
$|H|\le(16b)^{N-1}$. If $H$ contains the alternating group and $N\ge5$, then
\[
 b\ge\log\binom{N}{\lfloor(N-1)/2\rfloor}=N-O(\log N).
\]
\end{lemma}
\begin{proof}
Restrict each alphabet to its used values. Each $f_{i,\sigma}$ is then surjective by bijectivity of $P_\sigma$, and hence bijective. These permutations are unique on the used alphabets. Composition and inversion show that $H$ is a group.

For the alternating-group assertion put $r=\lfloor(N-1)/2\rfloor$ and consider arrays with one symbol on an $r$-subset and a second symbol elsewhere. The alternating group acts primitively on these subsets. To see this, suppose two different subsets $B,B'$ are equivalent under an invariant equivalence relation. If the subsets already differ by one exchange we have an equivalent neighboring pair. Otherwise pick one point in $B'\setminus B$ and one outside $B'\cup B$, swap them, and also swap two points inside $B$ having the same membership in $B'$. This even permutation fixes $B$ and sends $B'$ to a neighbor differing in one exchange. For $N\ge7$ the two points inside $B$ always exist. For $N=5,6$ with $r=2$, the disjoint case uses the pair inside $B$, and when the sets meet in one point they are already neighbors. The alternating group is transitive on ordered neighboring pairs, since parity can be adjusted on two points outside their union. The neighbor graph is connected. Thus any such equivalence is universal.

Equality of the value of any single code coordinate is an invariant equivalence relation. Injectivity of the entire code requires a nonconstant coordinate on the $r$-subsets, which by primitivity must distinguish all of them. This proves the bit bound.

For the order estimate we induct on the degree, working with any subgroup having such a code. The property passes to the action on an invariant subset by fixing all outside entries to a common symbol. It passes to an action on a system of blocks by restricting to arrays constant on each block. In each case elements in the kernel act trivially on all used coordinate values of the restricted code, so the action descends to the image.

Degree one is immediate. For intransitive groups multiply the bounds on the orbits. For a transitive imprimitive group with $m$ blocks of size $d$, the quotient contributes at most $(16b)^{m-1}$, and the kernel embeds in the product of its $m$ actions on the blocks, contributing at most $(16b)^{m(d-1)}$. If the group is primitive and does not contain the alternating group, its order is less than $3^N$ by Mar\'oti's bound~\cite[Corollary~1.2]{Maroti}, sufficient for the claim. In the remaining case $N\le16b$ by the bit bound above and $\binom Nr\ge2^{N-1}/(N+1)$ for $N\ge5$ (smaller degrees are immediate). Thus $N!\le N^{N-1}\le(16b)^{N-1}$.
\end{proof}

\para{Two different codes}
The same order estimate holds for a family of updates from $C$ to a fixed code $C'$ on corresponding blocks if the two used alphabet sizes agree block by block. Compose every update with the inverse of one reference update to obtain an action on $C$. In particular this applies to two bijective changes of representation on a full array. For one update realizing \emph{all} permutations, even unequal sizes pose no problem. On the $r$-subsets, take a nonconstant output coordinate. Equality of all its translates defines an invariant equivalence and so distinguishes all subsets. Its one input block must determine every translate. More generally, if this output is computed from a fixed set of input words, those words together need at least $\log\binom Nr$ bits.

\para{Why counting one layer stops short}
When $b$ divides $N$, with $b$ records per group and $b$ bits per word, transpose each group into bit planes. Each plane is one $b$-bit block. All $(b!)^{N/b}$ within-group permutations act separately on these blocks by synchronizing the same permutation across planes of a group. Thus a layer can actually make $\Theta(N\log b)$ bits of choices. With $b=w$ the group estimate alone allows $O(\log N/\log w)$ such layers. The charge in \cref{thm:packing-cost} accounts for the cost of moving between different packings.

\subsection{How Many Rows Must a Walsh Update Read?}

For $N=2^d$, store each binary payload lane in the Walsh basis over $\F_3$. A step maps $H_dx$ to $H_dP_\sigma x$ for every binary array $x$. Each output row $u$ may be any function of the request and the encoded input rows in a fixed public set $B_u$. These sets may overlap. For example, take all input ancestors of each output in a fixed circuit.

\begin{lemma}\label{lem:walsh-row}
If $\mathcal F$ is the family of permutations for one such step, then
\[
 \log|\mathcal F|\le
 \frac{d\log 3}{N-1}\sum_{u\ne0}|B_u|.
\]
Consequently if $D$ such steps in sequence realize every permutation and $b_j$ is the average of $|B_u|$ over the nonzero rows in step $j$, then $\sum_{j=1}^D b_j=\Omega(N)$.
\end{lemma}
\begin{proof}
Vary only one payload lane. Write $\chi_u(z)=(-1)^{\langle u,z\rangle}$ and let $M$ have rows $\chi_v$ for $v\in B_u$. The desired answer for this lane is the linear form with coefficients $a_z=\chi_u(\sigma(z))$. It is determined by $Mx$ on binary $x$. Every vector $h\in\ker M$ over $\F_3$ can be written $x-x'$ with binary $x,x'$, since $\{0,1\}-\{0,1\}=\F_3$. Thus $Mx=Mx'$ forces $a h=0$. Consequently $a$ is in the row span of $M$, restricting it to at most $3^{|B_u|}$ values. This reasoning imposes no linearity on the algorithm itself.

Choose a basis of the binary index space $\F_2^d$. The coefficient rows corresponding to these $d$ indices determine $\sigma$, since their signs at each $z$ determine all basis inner products with $\sigma(z)$. In a uniform ordered basis each element is marginally uniform over nonzero indices. Some basis thus has total list size at most $d\sum_{u\ne0}|B_u|/(N-1)$. Counting the choices of its rows proves the first assertion. The second follows by multiplying the family sizes and using $\log(N!)=\Omega(Nd)$.
\end{proof}

\para{Probe cost}
If every $|B_u|\le b$, the counting argument requires $\Omega(N/b)$ steps supporting more than one permutation. Each such step admits some $\sigma$ moving a point $z$. Then $\chi_u(z)\ne\chi_u(\sigma(z))$ for half the rows $u$. On input supported at $z$ these rows change, so a fixed schedule with rows stored in disjoint, fixed cells must touch $\Omega(N)$ cells. This gives $\Omega(N^2/b)$ probes, which exceeds $N\log N$ for polylogarithmic $w$ and $b=\operatorname{poly}(w)$.

\para{Limits}
Many outputs may reuse one intermediate value, so a large set of input ancestors alone does not force many probes. Dense updates, changes of basis and steps that do not implement a logical permutation remain open.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{alpha}
\bibliography{references}
\end{document}